\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,needspace,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem*{openproblem}{Question}
\newtheorem*{originalquestion}{Question~12.4~of~\cite{VI}}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{The sonic singularity in a flowing rubidium gas}
\author{ChatGPT 6.3 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 4.5pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 4.5pt minus 3pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 3pt minus 2pt}
\begin{abstract}
For an impenetrable gas flowing over an explicit barrier we prove that reversing a traveling potential at the sonic point multiplies the upstream power by $e^{-2\pi\omega/G}$ in the acoustic limit, at each prescribed frequency $\omega>0$. Here $G$ is the slope of the vanishing sound characteristic. We compute the density and current spectra of the same scattering state. At finite coupling the response question remains open. We prove the acoustic covariance and a stress estimate in the uniform gas, and give criteria for the flowing rubidium gas using a density variance at the crossing and $2$ exterior probes.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{2.45pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

A rubidium gas flows to the left over a barrier. With $X$ the position along the guide and $v<0$ the velocity, suppose the speed of sound $c$ satisfies
$$v+c=GX+O(X^2),\qquad G>0.$$
A pulse sent to the right from a small $X>0$ reaches an upstream detector after a delay of order $G^{-1}\log(1/X)$. On the left both waves are swept downstream.

Question~12.4~of~\cite{VI} asks what happens when we reverse a weak traveling potential across this sonic point. Does the power at the upstream detector fall by the factor $e^{-2\pi\omega/G}$, leaving $4.32\%$ at $\omega=G/2$? Weinfurtner et al. \cite{Water} measured a related thermal ratio in water, comparing 2 converted waves of opposite norm. Here we compare 2 drives at the same detector.

\vfill
\noindent\begin{minipage}[b]{\textwidth}
\footnotesize
\raggedright
\setlength{\parskip}{0pt}
\rule{.28\textwidth}{.4pt}\par
\smallskip
\textit{2020 Mathematics Subject Classification.} 82B23, 35Q35, 82C10, 35P25.\\
\textit{Key words and phrases.} Rubidium, Lieb-Liniger gas, sonic point, density response, resonance.
\end{minipage}
\newpage
\setlength{\topsep}{7pt plus 3pt minus 3pt}
\setlength{\parskip}{1.5pt plus 2pt minus .8pt}
\setlength{\abovedisplayskip}{8pt plus 4.5pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 4.5pt minus 3pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 3pt minus 2pt}

In one dimension take the repulsive gas of Lieb and Liniger \cite{LL} at fixed coupling $0<g<\infty$ in a specified stationary incoming state. We are interested in rubidium because transverse confinement changes its sound law appreciably \cite{I}. Stretch the guide by a factor $\ell$ and use position $X=x/\ell$ and time $t=s/\ell$. For $\omega,k>0$ the $2$ perturbations are
$$a_0\chi(X)\cos(\sigma kX-\omega t),\qquad
 F_\sigma(X)=\chi(X)e^{i\sigma kX},\qquad \sigma=\pm1,$$
where $\chi$ is real, smooth and supported near zero, with $\chi(0)\ne0$. At the same detector upstream measure the density oscillation linear in $a_0$. Write $\mathcal A_\ell(F_\sigma)$ for its complex amplitude per unit drive and $P_{\ell,\sigma}=|\mathcal A_\ell(F_\sigma)|^2/2$. Question~12.4~of~\cite{VI} asks whether
$$\lim_{k\to\infty}\lim_{\ell\to\infty}
       \frac{P_{\ell,-}}{P_{\ell,+}}=e^{-2\pi\omega/G}.$$
The retarded response is taken at the real frequency for each $\ell$, before either limit. The wavelength $2\pi\ell/k$ is therefore long compared with the interparticle distance in the first limit. The drive is on throughout the measurement. Spontaneous emission is a different question.

Suppose we do find exactly this fraction. Can we infer that the detector hears only the right side? The local conservation laws allow a second possibility. In suitable units the exterior contributes $1,r$ to the $2$ amplitudes, where $r=e^{-\pi\omega/G}$. The interior can contribute $-r u,-u$. Taking $u=2r/(1+r^2)$ gives
$$\frac{r-u}{1-ru}=-r.$$
The power ratio is unchanged and the relative phase has shifted by $\pi$. We want to derive the coefficients and determine when $u=0$.

The unbounded travel time makes it difficult to use a fluid approximation proved on bounded time intervals. Even a very small spectral line can survive in the undamped response. Starting with the positive stress tests of \cite{VII}, we ask how much additional information at real frequency is needed.

Keep the detector fixed and move the source. Write $\mathcal A_\ell(F)$ for the complex response and $\mathcal D_\ell$ for the response with the source density replaced by the difference between the exact momentum flux and its acoustic linearization. We obtain the following result on any bounded source interval containing the simple crossing and disjoint from the detector.

\begin{samepage}
\begin{introthm}
There are $3$ smooth drives $F_R,F_L,F_0$ supported away from the crossing, $3$ independent functionals $L_R,L_L,L_0$ and a linear map $F\mapsto f_F$ into smooth compactly supported tests such that
$$\mathcal A_\ell(F)=\sum_{j=R,L,0} L_j(F)\mathcal A_\ell(F_j)+\mathcal D_\ell'(f_F)$$
whenever the retarded pairings exist with the local conservation laws at $\omega>0$. This number is minimal for this identity using the local equations alone.
\end{introthm}
\end{samepage}

The drives and the map are computed from the stationary profile. They need no microscopic scattering data. It is enough that the $3$ readings converge and that the stress derivative converge in distributions to a locally integrable function $d$. Subtract the response forced by $d$ with zero traces at the crossing. Denote the corrected right and left readings by $C_R,C_L$.

\begin{samepage}
\begin{introthm}
Under these hypotheses, with $q_h=\sqrt{n(0)/c(0)}$ and $\nu=\omega/G$, we have
$$\lim_{\ell\to\infty}\mathcal A_\ell(F_\sigma)=
-\frac{q_h\chi(0)\Gamma(1-i\nu)}{i\omega}\,k^{i\nu}
 \left(C_R e^{\sigma\pi\nu/2}-C_L e^{-\sigma\pi\nu/2}\right)+o(1)$$
as $k\to\infty$. If $C_R\ne r C_L$, the limiting power ratio is $|rC_R-C_L|^2/|C_R-rC_L|^2$. The limiting complex ratio equals $r$ precisely when $C_L=0$.
\end{introthm}
\end{samepage}

There is no assumption of uniformity in $k$. A spatially regular stress error can affect the answer through its contribution to the calibration. For a measure as stress derivative the same formula holds unless there is an atom at the crossing. Such an atom gives an additional term independent of $k$ at leading order. The third reading is needed for the response to an arbitrary drive, but drops out at large $k$.

For a smooth stress derivative the ambiguity in the power ratio persists to every algebraic order in $1/k$. The first correction to the complex ratio nevertheless measures $2$ local quantities. One is the curvature of $v+c$ at the crossing. The other gives the logarithmic derivative of the sound speed with respect to the density. With $2$ envelopes the power curves in one direction determine $G$ and all Taylor coefficients of the sound law in relative density, assuming the sound speed at the crossing is known and the leading amplitude is nonzero.

We next ask what has to be proved for the stationary incoming state. A difficulty is a possible concentration of the stress at the crossing. It can be excluded by an equal time estimate. Write $N_\ell(f)$ and $J_\ell(f)$ for the centered integrals of density and current against $f(x/\ell)$. Write $Q_\ell(f')$ for the squared fluctuation norm of the excess momentum flux tested against $f'(x/\ell)$, with spectral weight $(1+\ell |E|)^{-2}$ in laboratory frequency $E$.

\begin{samepage}
\begin{introthm}
Suppose the upper limits of the density and current fluctuation norms are bounded locally at zero by $C\|f\|_{H^{1/2}}$. If $Q_\ell(f')\to0$ for every smooth compact test supported away from zero, the same holds through zero. There is no uniformity requirement as the support approaches the sonic point.
\end{introthm}
\end{samepage}

There is also a version using only density measurements. On a real frequency band the projected stress comparison on the open sides, together with a growth bound in the leads, determines the response at positive damping. Going back to the real axis is delicate. On a uniform ring we find spectral lines of weight $O(L^{-2})$ displaced by $O(L^{-2})$ in scaled frequency. Their contribution survives at zero damping.

Assume now convergence of the density and current means to $n,nv$, convergence of the equal time fluctuation covariances on tests, the half derivative bound on the line and the stress estimate off zero. In the limiting fluctuation space write $N$ for the density and $T_\pm$ for the components moving at velocities $v\pm c$, normalized by $N(a)=(T_+(qa)+T_-(qa))/\sqrt2$, where $q=\sqrt{n/c}$. Put $a_d(X)=a(X/d)$.

\begin{samepage}
\begin{introthm}
For $\varphi(X)=1/(1+iX)$ we have
$$\liminf_{d\downarrow0}\|N(\varphi_d)\|^2\ge\frac{\pi q_h^2}4.$$
Equality implies $\lim_{d\downarrow0}\|T_+(a_d)\|^2=\int_{\xi>0}\xi|\widehat a(\xi)|^2\,d\xi/(2\pi)$ for every smooth compact test $a$.
\end{introthm}
\end{samepage}

The variance is the sum of those for the real and imaginary parts of $\varphi_d$. It takes the threshold value in a uniform cold gas with the density at the crossing.

In the uniform gas we can make the cold comparison at every finite coupling. We obtain the density and current covariance and $Q_\ell(f')\to0$ on rings of length $L$ as $\ell,L/\ell\to\infty$ at arbitrary relative rates. The sound line has a simple shape. At growing Fourier index the energy weighted law of $(E-ck)/k^2$ tends to a uniform distribution, with $E$ the excitation energy in the rest frame and $k>0$ the microscopic momentum.

Which states carry this line? De Nardis and Panfil \cite{DNP} discuss the leading role of one particle-hole pair at small momentum in a thermodynamic state of finite entropy. They recover the ground state static coefficient \cite{DNPstatic} but caution that this does not establish saturation in the ground state. On the finite ring we can count the single moves themselves. Their fraction of the first moment tends to zero if $k\to0$ with $k^2\log L\to\infty$. Extra moves close to both ends of the occupied interval restore the sound line. The logarithm matters chiefly for the order of limits. For example, with $10^4$ atoms and the parameters of our rubidium tube at scaled wave number $16$, this term alone would cost about $0.13\%$ of the weight.

\begin{samepage}
\begin{introthm}
Under the hypotheses of Theorem D with equality for $\varphi$, choose $2$ suitable density probes in one exterior cell. If their matrix of undriven spectra is relatively compact in total variation near a compact positive frequency band and its reflection, all fixed local drives have the acoustic limit in measure on the band. The iterated power ratio is then $e^{-2\pi\omega/G}$ in measure.
\end{introthm}
\end{samepage}

Completeness of the limiting density vectors can replace equality for $\varphi$. Even at the level of a band, these hypotheses still require proof from the incoming data.

Question~12.4~of~\cite{VI} remains open at finite coupling. We can prove the prescribed frequency limit for an explicit scattering state of the impenetrable gas.

\begin{samepage}
\begin{introthm}
At $g=\infty$ take the barrier $V(X)=-\tfrac12\tanh^2 X$ and fill the incident channel from the right up to energy $2$, leaving the other channel empty. For a real smooth envelope supported in $[-0.8,0.8]$ with $\chi(0)\ne0$ and a smooth detector $h$ supported in $[3.6,6]$ we have
$$\lim_{k\to\infty}\lim_{\ell\to\infty}
 \frac{\mathcal A_\ell(F_-)}{\mathcal A_\ell(F_+)}=e^{-\pi\omega}$$
at each real $\omega>0$ for which $\int h(X)(\sinh X)^{i\omega}/\tanh X\,dX\ne0$.
\end{introthm}
\end{samepage}

Here $v+c=\tanh X$ and $G=1$. The damping is removed before either limit. The calculation uses cancellation between the 2 orders of the density commutator.

What happens without the drive? Balbinot, Fabbri, Fagnocchi, Recati and Carusotto \cite{BFFRC} obtained a density correlation across a sonic horizon by taking the outgoing modes to be cold in an exponential coordinate. Tettamanti, Cacciatori and Parola \cite{Tettamanti} found the same shape far out on opposite sides of the barrier in Theorem F. Here we allow both probes to meet the sonic point.

\begin{samepage}
\begin{introthm}
In the state of Theorem F the undriven density and current spectra on smooth compact tests converge in total variation on the whole frequency line. With
$$S(X)=\sinh X,\qquad U(X)=\int_0^X\frac{dY}{\sqrt{4+\tanh^2 Y}}.$$
the slow fluctuation is cold in $S$ and the fast fluctuation is cold in $U$. For a density test $f$ the limiting variance is
$$\|N(f)\|^2=\frac1{8\pi^2}\sum_{Y=S,U}
 \iint\frac{|f(x)-f(y)|^2Y'(x)Y'(y)}{(Y(x)-Y(y))^2}\,dx\,dy.$$
The stress estimate holds through zero and the lower bound $1/4$ in Theorem~D is attained.
\end{introthm}
\end{samepage}

There are 2 practical cautions. Cold incident waves can produce a density signal where the cold uniform gas in the supersonic lead would give none. Also, a good power ratio can coexist with a poor measurement of the sound law. In our rubidium tube at $k=16$ the acoustic power ratio is already within $3\%$ of its limit, yet the inferred logarithmic derivative of the sound speed has the wrong sign.

The paper is organized as follows. Sections \ref{sec:source}-\ref{sec:stress} introduce the 3 drives. Sections \ref{sec:phase}-\ref{sec:interior} deal with power, phase and the 2 sides of the crossing. Sections \ref{sec:spectrum}-\ref{sec:sonic} treat frequency limits and removal of the sonic point. Sections \ref{sec:resonance}-\ref{sec:exterior} concern the uniform gas and the exterior tests. We conclude with the rubidium tube and the impenetrable gas in Sections \ref{sec:signal}-\ref{sec:infinite}.

\medskip
\noindent\textit{Acknowledgments.} We thank Claude for 3 detailed reports and the references on density correlations. Claude proposed and first computed the driven experiment at infinite coupling, suggested the variance formula and checked the undriven spectra and the loss of weight from single moves.

\setlength{\parskip}{1.2pt plus 2pt minus .8pt}
\setlength{\abovedisplayskip}{6.5pt plus 4.5pt minus 3pt}
\setlength{\belowdisplayskip}{6.5pt plus 4.5pt minus 3pt}
\setlength{\abovedisplayshortskip}{2.44pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{4.06pt plus 3pt minus 1.5pt}
\section{Moving the source}\label{sec:source}

Use units $\hbar=m=1$. In laboratory coordinates the Hamiltonian is
$$\widehat H_\ell=\sum_i\left(-\tfrac12\partial_{x_i}^2+V(x_i/\ell)\right)
       +g\sum_{i<j}\delta(x_i-x_j),\qquad 0<g<\infty.$$
Set $X=x/\ell$, $t=s/\ell$ for laboratory time $s$. We take stationary states for which the indicated local fields and response pairings exist, with the thermodynamic limit taken before long times. A cold incoming state would have boosted ground seas on the incident branches. This description of the reservoirs leaves a scattering problem to solve.

Let $\mu(n)$ be the ground state chemical potential at the given $g$. Consider a smooth target with $n>0$, $v<0$ and
$$nv=\text{constant},\qquad \tfrac12v^2+\mu(n)+V=\text{constant},\qquad c^2=n\mu'(n).$$
Take the ends constant and suppose $w=v+c$ has exactly one zero, at $0$, with $w'(0)=G>0$. Put
$$z=v-c,\qquad A=c^2-v^2=-wz,\qquad q=\sqrt{n/c},\qquad l=q'/q.$$
Thus $z<0$ everywhere. Differentiating gives
$$V'=-A n'/n,\qquad ww'+V'=-2cwl,\qquad zz'+V'=2czl.$$
The target uses a single occupied rapidity interval in the zero temperature fluid description of Doyon, Dubail, Konik and Yoshimura \cite{DDKY}. These identities concern the target. For the microscopic stationary density $n_\ell$ we impose convergence only when needed.

Denote by $N_\ell(f),J_\ell(f),\Pi_\ell(f)$ the density, current and momentum flux integrated against $f(x/\ell)\,dx$. With $\widehat C=\Psi^{\dagger\,2}\Psi^2/2$ and $\widehat E=\partial_x\Psi^\dagger\partial_x\Psi/2+g\widehat C$, the momentum flux is
$$\widehat\Pi=2\widehat E-g\widehat C-\partial_x^2\widehat n/4.$$
The kinetic part follows by differentiating the symmetrized current and integrating by parts. The contact term is the interaction energy density since the delta potential has degree $-1$. We use the smeared form identities of \cite{VII}, with dots denoting scaled time derivatives,
$$\dot N_\ell(b)=J_\ell(b'),\qquad \dot J_\ell(f)=\Pi_\ell(f')-N_\ell(V'f).$$
The field testing the accuracy of the sound law is
$$B_\ell(f)=\Pi_\ell(f)-2J_\ell(vf)-N_\ell(Af).$$
Indeed $2v$ and $A$ are the derivatives of the fluid flux $j^2/n+p(n)$ with respect to current and density when $p'=c^2$.

Let $I=(-a,b_*)$ be a bounded open interval containing $0$ and let $h$ be a smooth detector compactly supported to its right. For the outgoing measurement of \cite{VII} we take
$$h(X)=\frac{w_R}{q_R}\psi(X)e^{-i\omega X/w_R},\qquad \int\psi=1,$$
with $\psi$ smooth, real and compactly supported in the right constant lead, denoted by $R$. Unless indicated otherwise $\omega>0$ is fixed. With $\zeta=\omega+i\eta$, $\eta>0$, use the bilinear convention for the response of Kubo \cite{Kubo},
$$\mathcal R_{\ell,\zeta}(O)=-i\int_0^\infty e^{i\zeta t}
       \langle[N_\ell(h,\ell t),O]\rangle\,dt.$$
We write $\mathcal A,\mathcal J,\mathcal D$ for this transform on $N_\ell,J_\ell,B_\ell$ respectively, with subscripts as needed. For a perturbation $a_0\,{\rm Re}(F(X)e^{-i\omega t})$ the coefficient of $a_0$ in the complex density reading is $\mathcal A_{\ell,\omega+i0}(F)$. The power convention is $|\mathcal A_{\ell,\omega+i0}(F)|^2/2$. Centering fields has no effect on a commutator.

Write $\mathcal A_\ell(F)$ for the limit as $\eta\downarrow0$, when it exists. We recall explicitly the problem motivating these conventions. Let $\chi$ be a real smooth function compactly supported in $I$ and nonzero at the sonic point. A potential $a_0\chi(x/\ell)\cos((\sigma kx-\omega s)/\ell)$ moves to the right for $\sigma=+1$ and to the left for $\sigma=-1$. Both trials use the same incoming state and the same detector to the right, upstream of the flow.

\begin{samepage}
\begin{originalquestion}
For the inhomogeneous microscopic Lieb-Liniger gas with a specified stationary incoming state, put $F_\pm=\chi e^{\pm ikX}$. Does the retarded density response satisfy
$$\lim_{k\to\infty}\lim_{\ell\to\infty}
 \frac{|\mathcal A_\ell(F_-)|^2}{|\mathcal A_\ell(F_+)|^2}
      =\exp(-2\pi\omega/G)$$
at fixed $\omega>0$, with $k$ fixed in the inner limit?
\end{originalquestion}
\end{samepage}

In this question the limit at zero damping is taken separately at each scale. Taking the large guide limit at positive damping would suppress late signals. A statement in measure on a frequency interval also leaves open what happens at a particular frequency. We distinguish these conclusions throughout.

\begin{samepage}
\begin{lem}
For $b,f\in C_c^\infty(I)$ put
$$\mathcal P_\omega(b,f)=(Af'-V'f-i\omega b,\ b'+2vf'-i\omega f)=(F,H).$$
Then with all responses at $\ell,\zeta$ we have
$$\mathcal A(F)+\mathcal J(H)=\mathcal D'(f)
       +i(\zeta-\omega)(\mathcal A(b)+\mathcal J(f))$$
where $\mathcal D'(f)=-\mathcal D(f')$. If $f$ extends into the detector region add $\int n_\ell h'f$ to the right hand side.
\end{lem}
\end{samepage}

\begin{proof}
Stationarity moves the derivative on the second observable to the first with the opposite sign. Integration by parts gives
$$\mathcal R(\dot O)=i\zeta\mathcal R(O)-i\langle[N_\ell(h),O]\rangle.$$
The equal time density commutator vanishes. The current commutator is $iN_\ell(fh')/\ell$ with the density uncentered, by $[h(x/\ell),-i\partial_x]=ih'(x/\ell)/\ell$. Substitution of the $2$ conservation laws now gives the identity, with the density in the equal time term evaluated at the microscopic scale.
\end{proof}

At real frequency we drop the last term containing $\zeta-\omega$ when taking the boundary value. This is automatic for finite limits of the $2$ pairings. A weaker assumption will be useful.

\begin{samepage}
\begin{lem}
Fix $\ell$. Suppose the centered density and current tests have finite fluctuation norms and the positive fluctuation measures of $N_\ell(h),N_\ell(\bar h)$ in scaled frequency have no atoms at $\pm\omega$. Then the term containing $\zeta-\omega$ tends to zero, even if the $2$ individual boundary values in this term are unknown.
\end{lem}
\end{samepage}

\begin{proof}
Use the spectral resolution of time translations in the stationary representation. In each ordering of the commutator the relevant multiplier, up to a constant of modulus one, is $\eta/(\omega+i\eta\pm\lambda)$. It is bounded by one and tends to zero except at the indicated point. Apply dominated convergence on the detector vector and then Cauchy-Schwarz.
\end{proof}

This argument is made at fixed $\ell$. No estimate uniform in the size of the cloud is implicit in dropping the term.

\subsection*{Tests for the real frequency limit}

The following table concerns Question~12.4~of~\cite{VI} at finite coupling. In a detector reading, $C_L$ denotes the coefficient of the singular acoustic solution on the interior side, $X<0$. A cell is a fixed interval away from zero. The tests in the middle column supplement the hypotheses on conservation, stress and fluctuations in the indicated statements. A conclusion on a frequency band is in measure. A bound on the upper limit of the error need not give a limit at fixed carrier.

\begin{samepage}
\begingroup\small\renewcommand{\arraystretch}{1.17}\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
Result & Additional test & Conclusion\\[2pt]\hline
\noalign{\vskip2pt}
\ref{packetcost}, \ref{packetadvance} & Interior packets, frequency regularity & $C_L=0$ at one $\omega$\\
\ref{leadtraces} & Left and right cells, transfer errors & Traces at one $\omega$\\
\ref{pointtest} & 3 drives, damped limits and regular spectra & Power ratio at one $\omega$\\
\ref{speccompact} & 3 readings, compactness and damped limits & All drives on a band\\
\ref{canceltest} & 2 left readings, compactness and damping & Ratios on a band\\
\ref{twoleft} & 2 left readings, compactness and stress & Power ratio on a band\\
\ref{wardratio} & 1 exterior spectrum, sharp variance & Band error bound\\
\ref{twocell}, \ref{outsidecompact} & 2 exterior spectra, bound or completeness & All drives on a band\\
\ref{onepoint} & Exterior and residual spectra near $\omega$ & Left reading at $\omega$\\
\noalign{\vskip2pt}\hline
\end{tabular*}\endgroup\par\smallskip
\end{samepage}

\section{The 3 drives}\label{sec:drives}

We compute the obstruction to solving $\mathcal P_\omega(b,f)=(F,0)$ with compact support. There are $2$ ends and one simple sonic point. On either side of $0$ set
$$\begin{aligned}
 E_s(X)&=|X|^{-i\nu}\exp\left(-i\omega\int_0^X
            \left(\frac1{w(t)}-\frac1{Gt}\right)dt\right),\qquad \nu=\omega/G,\\
 E_f(X)&=\exp\left(-i\omega\int_0^X\frac{dt}{z(t)}\right),\qquad
 K=l\begin{pmatrix}0&E_f/E_s\\E_s/E_f&0\end{pmatrix}.
\end{aligned}$$
The $2$ subscripts refer to the slow and fast characteristics at the crossing. The integrands are smooth through $0$.

\begin{samepage}
\begin{defn}
For constants $C_R,C_L,B$ solve $Y'=KY$ separately on each side with
$$Y(0+)=(C_R,B)^t,\qquad Y(0-)=(C_L,B)^t.$$
Set $U_+=E_sY_+$, $U_-=E_fY_-$ and define
$$j=q(U_+-U_-),\quad \rho=-j'/(i\omega),\quad \tau=q(wU_+-zU_-).$$
The functionals $L_R,L_L,L_0$ are the respective values of
$$\rho(F)=\frac{1}{i\omega}\int_I j F'$$
for the $3$ coordinate vectors of $(C_R,C_L,B)$.
\end{defn}
\end{samepage}

Indeed $K$ has integrable norm and integration from $0$ gives a unique absolutely continuous $Y$ on each closed half interval. The distributional derivative in the definition fixes the meaning of the density at the origin. Integrating a function of size $1/|X|$ across the crossing without this prescription would be ambiguous.

\begin{samepage}
\begin{lem}
These $3$ solutions satisfy
$$j'+i\omega\rho=0,\qquad \tau=2vj+A\rho,\qquad
       \tau'+V'\rho+i\omega j=0$$
on the entire interval. For every $b,f\in C_c^\infty(I)$ and $(F,H)=\mathcal P_\omega(b,f)$ one has $\rho(F)+\int jH=0$.
\end{lem}
\end{samepage}

\begin{proof}
Off $0$ the $2$ equations are $U_\pm'=-i\omega U_\pm/(v\pm c)+lU_\mp$. Thus
$$\rho=q(U_+/w-U_-/z).$$
Substitution and the identities for $ww',zz'$ give both remaining equations there. At zero $U_-$ is continuous, $wU_+$ tends to zero and $\tau$ is continuous. The products $Aj,V'j$ also tend to zero. All $3$ of $\tau,Aj,V'j$ have integrable piecewise derivatives by the equations and $A(0)=V'(0)=0$. Consequently no boundary distribution occurs when forming $\tau',A j',V'j'$. Integration by parts gives the last assertion.
\end{proof}

The right and regular columns give independent density functions on every open right subinterval. Indeed a combination with zero density would have constant $j$ there. The second equation of motion gives $(2v'+i\omega)j=0$, so $j=0$. Invertibility of the change of variables off $0$ and uniqueness back to $0+$ give zero coefficients. The same holds for the left and regular columns on the left. The right column vanishes on the left and the left column on the right.

It follows that in prescribed open cells on the right and left we can choose $3$ real smooth bumps $G_1,G_2,G_3$ such that
$$M_{ij}=L_i(G_j),\qquad i=R,L,0,\quad j=1,2,3$$
is invertible. For instance approximate point masses at $2$ right points giving independent columns of values and at a left point where the left density is nonzero. Put $F_i=\sum_j G_j(M^{-1})_{ji}$. Then $L_i(F_j)=\delta_{ij}$. If one wants $F_L$ supported wholly on the left, use $2$ left bumps there to cancel the regular column separately. The number of calibrated drives is still $3$.

\begin{samepage}
\begin{thm}
The space of $F\in C_c^\infty(I)$ for which $\mathcal P_\omega(b,f)=(F,0)$ has a compactly supported smooth solution is exactly
$$\ker L_R\cap\ker L_L\cap\ker L_0.$$
The solution is unique and depends continuously on $F$ in the test function topology.
\end{thm}
\end{samepage}

\begin{proof}
First solve through the crossing without endpoint conditions. Set
$$u_\pm=q\left(b+(v\pm c)f+\frac{F}{i\omega}\right).$$
The transformation is invertible since $2c>0$. Using $Af'=F+V'f+i\omega b$ and $b'=-2vf'+i\omega f$ we get
$$u_\pm'=\frac{i\omega}{v\pm c}u_\pm+l u_\mp+\frac{qF'}{i\omega}.$$
Conversely these equations give the required pair by substitution away from zero and then by continuity for a smooth pair.

Near $0$ write the equation as $u'={\rm diag}(i\nu,0)u/X+Cu+p$, with $C,p$ smooth. Smoothness forces $u_+(0)=0$. For any $u_-(0)=t_0$ the integral equation
$$u(X)=\binom{0}{t_0}+X\int_0^1{\rm diag}(t^{-i\nu},1)
       \big(C(tX)u(tX)+p(tX)\big)\,dt$$
has a unique continuous solution near zero by contraction. Every smooth solution satisfies this equation by integration on the $2$ rays. For the iterates the highest derivative of order $m$ on the right occurs with the same factor $X$ and an extra $t^m$. Contraction for that term and convergence of the lower derivatives give convergence in $C^m$ by induction. This proves smoothness on a common interval and continuous dependence. Away from the crossing use the ordinary initial value problem.

Now let $T(F)\in\mathbb C^4$ record the $2$ endpoint values of $(b,f)$ at each end for $t_0=0$. The corresponding vector $e$ for $F=0,t_0=1$ is nonzero by uniqueness on either half. The endpoints can all be made zero precisely when $T(F)$ belongs to $\mathbb C e$. Since $F$ vanishes near each end, zero endpoint values give compact support. Thus the codimension is at most $3$. The $3$ independent necessary conditions already proved give equality.

The correcting $t_0$ is obtained by one fixed linear functional on the endpoint vector. The construction is continuous on each space of tests of fixed compact support. The solution vanishes outside the closed interval spanned by that support and the origin, by uniqueness from both ends. This proves continuity as asserted.
\end{proof}

For every $F$ let $(b_F,f_F)$ be the compact solution for $F^\circ=F-\sum_i L_i(F)F_i$. This choice is independent of the quantum state.

\begin{samepage}
\begin{cor}
Suppose the $3$ detector readings and $\mathcal D_{\ell,\omega+i0}'(f_F)$ exist and the term proportional to $\eta$ in the conservation identity tends to zero. Then the real reading for $F$ exists and satisfies
$$\mathcal A_\ell(F)=\sum_i L_i(F)\mathcal A_\ell(F_i)+\mathcal D_\ell'(f_F).$$
Even at zero stress no smaller family determines all the readings from the local identities alone.
\end{cor}
\end{samepage}

\begin{proof}
Apply the identity at positive damping to $(b_F,f_F)$ and take the boundary value. Minimality follows by using the $3$ linearly independent homogeneous solutions as local responses. This counts solutions of the local equations, without claiming physical realizability of each solution.
\end{proof}

The bumps can be kept fixed as the frequency varies. Choose them at one positive frequency. The matrix entries are real analytic for $\omega>0$. Indeed on a small complex neighborhood the entries of $K$ are bounded by $C|X|^{-\varepsilon}$ near zero with $\varepsilon<1$, and the iterated integrals converge normally. The same argument applies to the endpoint factors on the supports of the bumps. Thus only finitely many frequencies on any compact positive band can be exceptional. Away from them $F_i$ and $(b_F,f_F)$ are smooth in $\omega$ with locally uniform compact support. For the latter assertion differentiate the contraction, using the integrability of powers of $\log t$, and use any nonzero component of $e$ locally to determine $t_0$.

\section{A stress correction}\label{sec:stress}

Fix the frequency again. A spatially constant response of the stress disappears from all the identities. Even a variable stress can be allowed provided its derivative has a sufficiently regular limit.

\begin{samepage}
\begin{defn}
For $d\in L^1_{\rm loc}(I)$ let $L_d$ be the density functional formed with zero traces on both sides and
$$Y'=KY-\frac{q}{2n}\binom{E_s^{-1}}{E_f^{-1}}d.$$
We keep the same formulas for $U_\pm,j,\rho,\tau$ as in the homogeneous problem.
\end{defn}
\end{samepage}

The additional terms in $U_+'$ and $U_-'$ are equal and hence cancel in $j'$. In $\tau'$ they contribute $-q^2(w-z)d/(2n)=-d$. The continuity argument at the crossing still applies. In particular
$$L_d(F^\circ)=\int_I d f_F$$
by integration by parts. The zero traces specify a particular solution, including its normalization on both sides.

\begin{samepage}
\begin{thm}
Suppose the real conservation identity applies to the compact solutions above. Assume
$$\mathcal A_\ell(F_i)\longrightarrow a_i,\qquad
     \mathcal D_\ell'\longrightarrow d\quad\text{in distributions on }I,\qquad d\in L^1_{\rm loc}(I).$$
Then the limiting response exists for every $F$ and is
$$\mathcal A(F)=L_d(F)+C_R L_R(F)+C_L L_L(F)+B L_0(F)$$
where $(C_R,C_L,B)=(a_i-L_d(F_i))_{i=R,L,0}$ in this order.
\end{thm}
\end{samepage}

\begin{proof}
Pass to the limit for the one fixed test $f_F$ and insert the formula for $L_d(F^\circ)$. This also proves continuity of the limiting functional.
\end{proof}

There is an alternative interpretation if the limiting current is known. A solution of the $2$ distributional conservation laws with source $-d$ in the momentum equation has precisely the form just obtained. Indeed on a half interval ordinary variation of constants in the gauged variables gives absolutely continuous $Y$ up to the crossing. To see the matching directly use
$$U_\pm=\frac12\left(\frac{q}{n}(v j+A\rho)\pm j/q\right).$$
In distributions the equations become
$$wU_+'=-i\omega U_++w(lU_- -q d/(2n)),\qquad
 U_-'=-i\omega U_-/z+lU_+-q d/(2n).$$
These follow by the product rule without dividing a distribution by $w$. Subtract the bounded representatives on each side. Possible residual distributions are finite sums of derivatives of $\delta_0$. The second equation forces the order of a point term in $U_-$ to be strictly smaller than that of one in $U_+$, since a jump contributes at most $\delta_0$. At the highest order $j_0$ in the first equation the coefficient is multiplied by $i\omega-(j_0+1)G\ne0$. Thus both point terms vanish and the second equation forces continuity of $U_-$. This explains the single regular trace.

For the purely acoustic response the $3$ traces are explicit. Use the regular homogeneous column $R_\pm$ solving
$$R_\pm'=\frac{i\omega}{v\pm c}R_\pm+lR_\mp,\qquad (R_+(0),R_-(0))=(0,1).$$
The current belonging to the right singular column on $X>0$ is
$$j_R=q E_s E_f (R_- -R_+).$$
Indeed $U_+=E_s E_f R_-$ and $U_-=E_s E_f R_+$ solve the negative frequency equations and have the correct traces. In the detector lead put $E_s E_f R_-=\beta e^{-i\omega X/w_R}$. Conservation of $|R_-|^2-|R_+|^2=1$ gives $|\beta|\ge1$. The outgoing formula of \cite{VII} gives
$$\mathcal A_E(F)=-\frac{1}{2\beta}\int_0^\infty j_R F'
               =-\frac{i\omega}{2\beta}L_R(F).$$
One can obtain it by differentiating $E_s E_f(U_+R_- -U_-R_+)$ for the positive frequency driven solution, whose common forcing in the $2$ equations is $-qF'/2$. The determinant vanishes at the crossing for the regular solution, and $U_-=0$ in the right lead. Hence the acoustic answer has $C_R=-i\omega/(2\beta)$ and $C_L=B=0$. Determining the power ratio can require less than recovering this entire amplitude.

\setlength{\parskip}{1.5pt plus 2pt minus .8pt}
\setlength{\abovedisplayskip}{8pt plus 4.5pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 4.5pt minus 3pt}
\setlength{\abovedisplayshortskip}{3.0pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{5.0pt plus 3pt minus 1.5pt}
\section{Power and phase}\label{sec:phase}

Take a real $\chi\in C_c^\infty(I)$ with $\chi(0)\ne0$, and write
$$F_\sigma=\chi e^{i\sigma kX},\qquad A_\sigma(k)=\mathcal A(F_\sigma),\qquad
      P_\sigma(k)=|A_\sigma(k)|^2/2,\qquad \sigma=\pm1.$$
Here $\mathcal A$ is the limit at fixed $k$ under the stress and calibration hypotheses above. We first keep only local integrability of $d$.

\begin{samepage}
\begin{lem}
For an absolutely continuous $a$ on $[0,b]$ vanishing near $b$, and $\lambda=1-i\nu$, one has
$$k\int_0^b x^{-i\nu}a(x)e^{i\sigma kx}\,dx
 =k^{i\nu}\Gamma(\lambda)e^{i\sigma\pi\lambda/2}a(0)+o(1).$$
For smooth $a$ the full expansion replaces $\Gamma(\lambda)e^{i\sigma\pi\lambda/2}a(0)$ by
$$\sum_{m\ge0}\frac{\Gamma(\lambda+m)}{m!}
        e^{i\sigma\pi(\lambda+m)/2}a^{(m)}(0)k^{-m}$$
with error $O(k^{-M})$ after $M$ terms.
\end{lem}
\end{samepage}

\begin{proof}
For smooth data subtract $e^{-x}$ times a polynomial matching the Taylor expansion to order $M+1$, extending $a$ by zero. The difference multiplied by $x^{-i\nu}$ admits $M+1$ integrations by parts with integrable last derivative and vanishing boundary terms. For $x^j e^{-x}$ the integral before multiplying by $k$ is $\Gamma(\lambda+j)(1-i\sigma k)^{-\lambda-j}$. Its binomial expansion gives the coefficients displayed above.

For the first assertion the primitives $\int_0^u t^{-i\nu}e^{i\sigma t}\,dt$ are bounded uniformly in $u$, by $2$ integrations by parts above $1$. Scaling and integrating against $a'$ bound the entire left hand side by a constant times $\|a'\|_1$. Smooth approximation in $W^{1,1}$ now suffices. This avoids any assumption on the integrability of $(a(x)-a(0))/x$.
\end{proof}

The limiting current has a slow part of the form $|X|^{-i\nu}$ times an absolutely continuous function on each half interval, with traces $q_hC_R,q_hC_L$. Its fast part is absolutely continuous through zero. Only the slow part has to be retained.

\begin{samepage}
\begin{thm}
Set $r=e^{-\pi\nu}$ and $S_\sigma=C_R e^{\sigma\pi\nu/2}-C_L e^{-\sigma\pi\nu/2}$. Then
$$A_\sigma(k)=-\frac{q_h\chi(0)}{i\omega}\Gamma(1-i\nu) k^{i\nu}S_\sigma+o(1).$$
If $S_+\ne0$, the limiting amplitude ratio $Z$ and power ratio are
$$Z=\lim_{k\to\infty}\frac{A_-(k)}{A_+(k)}
  =\frac{r C_R-C_L}{C_R-r C_L},\qquad
 \lim_{k\to\infty}\frac{P_-(k)}{P_+(k)}=|Z|^2.$$
The power ratio equals $r^2$ precisely when $(1+r^2)|C_L|^2=2r\,{\rm Re}(C_R\overline{C_L})$.
\end{thm}
\end{samepage}

\begin{proof}
Use $\mathcal A(F)=\int j F'/(i\omega)$. The fast contribution tends to zero by integration by parts and the Riemann-Lebesgue lemma. The remaining terms with the derivative of the envelope tend to zero as well, since the current is locally bounded. Apply the lemma to the remaining $i\sigma k\chi$ term. On changing $X$ to $-X$ the exponential changes sign in its phase while the coefficient $i\sigma k$ stays fixed. This gives the relative minus sign. Taking the quotient and expanding the squared moduli finishes the proof.
\end{proof}

If $S_+=0$ and $S_-\ne0$, the reciprocal ratio tends to zero. If both vanish, the leading term supplies no ratio. For $C_R\ne0$ and $S_+\ne0$ one has
$$\frac{C_L}{C_R}=\frac{r-Z}{1-rZ}.$$
In particular $|Z-r|\le\varepsilon$ gives $|C_L/C_R|\le\varepsilon/(1-r^2-r\varepsilon)$ when the denominator is positive. The bound deteriorates at very low frequency.

The division by $1-rZ$ also explains why $2$ accurate power measurements may carry little information about the interior. An entire circle of values of $Z$ gives the same positive power ratio. One can measure the complex ratio with powers alone. In addition to $P_+,P_-$ take the readings $P_c,P_s$ for $F_++F_-$ and $F_++iF_-$ using the same potential normalization. By polarization,
$$\frac{A_-}{A_+}=\frac{P_c-P_+-P_-+i(P_++P_- -P_s)}{2P_+}.$$
This identity already holds at finite scale when the linear readings exist and $P_+>0$. It requires phase control of the $2$ applied potentials, without an absolute phase reference at the detector.

\subsection*{Smooth errors}

Suppose now that $d$ is smooth on $I$. Use the homogeneous column $R$ regular at zero on both sides, and put
$$b_s=\frac1w-\frac1{GX},\qquad
 f=q\exp\left(-i\omega\int_0^X(b_s+1/z)\right)(R_- -R_+).$$
Here and below the variable of integration in expressions of this form is the position. The function $f$ is smooth with $f(0)=q_h$. The exact current on $I$ is
$$j(X)=|X|^{-i\nu}f(X)\big(C_R{\bf1}_{X>0}+C_L{\bf1}_{X<0}\big)+j_0(X)$$
where $j_0$ is smooth. Indeed the formula for $j_R$ holds also for the left column on the negative half with the very same $f$. After removing both columns the equations have zero slow traces, the same regular trace and smooth forcing. The integral contraction at the crossing, with the sign of $\omega$ reversed, gives the smooth solution. Uniqueness for the gauged integral equation identifies it with the remainder.

\begin{samepage}
\begin{thm}
For every positive integer $M$,
$$L_L(F_\sigma)=-e^{-\sigma\pi\nu} L_R(F_\sigma)+O_M(k^{-M}).$$
If $C_R=1$ and $C_L=2r/(1+r^2)$, the power ratio therefore agrees with that for $(C_R,C_L)=(1,0)$ to every algebraic order in $1/k$. The complex ratios are opposite to the same accuracy.
\end{thm}
\end{samepage}

\begin{proof}
Apply the smooth expansion to $f\chi$ and $f\chi'$ separately. The term of degree $m$ on the left has relative multiplier
$$(-1)^m e^{-i\sigma\pi(\lambda+m)}=-e^{-\sigma\pi\nu}.$$
The integrals from $j_0$ decay faster than every power after integration by parts. Thus the amplitudes for the second choice of traces are multiplied, on inserting the indicated nonzero $C_L$, by $1-rC_L$ and $1-C_L/r$, respectively, up to arbitrary order. These $2$ numbers are nonzero and opposite.
\end{proof}

This ambiguity concerns the ratio. If the absolute gain and exterior amplitude are known, the common change in magnitude is additional information. The $2$ sets of traces used here are allowed by the local equations. Their occurrence in a microscopic state is a separate issue.

\subsection*{The first correction}

There is information about the rubidium gas in the approach to the limit. The derivatives below are evaluated at $0$ unless indicated otherwise.

\begin{samepage}
\begin{prop}
Suppose $S_+S_-\ne0$ and $d$ is smooth. Then
$$\frac{A_-(k)}{A_+(k)}=Z\left(1-\frac{2D}{k}+O(k^{-2})\right),\qquad
 D=\nu\left(l+\frac{\chi'}{\chi}\right)-\nu(1-i\nu)\frac{w''}{2G}.$$
For a known $\nu$ these data determine
$$\frac{w''}{G}=\frac{2\,{\rm Im}\,D}{\nu^2},\qquad
 l=\frac{{\rm Re}\,D}{\nu}+\frac{{\rm Im}\,D}{\nu^2}-\frac{\chi'}{\chi}.$$
In particular if $c_h=c(0)$ and $G$ are known, the local sound exponent $\alpha_h=(n c_n/c)(0)$ is determined.
\end{prop}
\end{samepage}

\begin{proof}
The coefficient of $\sigma/k$ relative to the leading amplitude is $i\lambda(f\chi)'/(f\chi)-i\chi'/\chi$. Since $R_+'(0)=l(0)/\lambda$ and $R_-'(0)=i\omega/z(0)$, we get
$$f'/f=l-i\omega b_s-l/\lambda,\qquad b_s(0)=-w''(0)/(2G^2).$$
Substitution gives $D$. Taking the quotient yields the assertion. Finally $G=c_h(1+\alpha_h)n'/n$ and $2l=(1-\alpha_h)n'/n$, so
$$\alpha_h=\frac{1-2c_h l/G}{1+2c_h l/G}.$$
The denominator is nonzero for the strictly increasing finite coupling sound law.
\end{proof}

\subsection*{Local reconstruction}

With a phase reference as $k$ varies we can go further. The power ratio alone does not provide the following data.

\begin{samepage}
\begin{thm}
Assume $d$ is smooth, $\omega,G,c_h$ and $\chi$ are known and $S_\sigma\ne0$ for one sign. The full complex expansion of $k^{-i\nu}A_\sigma(k)$, up to a constant nonzero multiplier, determines all derivatives of $w$ and $q/q_h$ at zero. It determines the Taylor coefficients of $c/c_h$ as a function of $n/n(0)$ there.
\end{thm}
\end{samepage}

\begin{proof}
Normalize by the leading coefficient. At order $m\ge1$ the term with $f^{(m)}(0)/q_h$ has coefficient $(i\sigma)^m\Gamma(\lambda+m)/(m!\Gamma(\lambda))\ne0$. All other terms involve lower derivatives of $f/q_h$, since the term with $\chi'$ starts one order later. Thus all derivatives of $f/q_h$ are known.

Suppose inductively that $l$ and $b_s$ are known through order $m-2$, with no initial data needed for $m=1$. The equations
$$\frac{q}{q_h}=\exp\int_0^X l,\qquad
 w=\frac{GX}{1+GX b_s},\qquad
 z=-\sqrt{w^2+4c_h^2(q_h/q)^2}$$
give the needed derivatives of $z$ through order $m-1$, by constancy of $nv$. In the equation for $R_+$, extracting the coefficient of $X^{m-1}$ gives
$$R_+^{(m)}(0)=\frac{m}{m-i\nu}l^{(m-1)}(0)+\text{known terms}.$$
Indeed $R_+(0)=0$ and $R_-(0)=1$. In the equation for $R_-$ all terms to this order are known. Differentiating $f$ now gives
$$\frac{f^{(m)}(0)}{q_h}
 =\frac{-i\nu}{m-i\nu}l^{(m-1)}(0)-i\omega b_s^{(m-1)}(0)+\text{known terms}.$$
The real part of the first coefficient is $\nu^2/(m^2+\nu^2)>0$. Both unknowns are real, so the real and imaginary parts determine them successively. This proves the induction. Finally $c=(w-z)/2$ and $n/n(0)=(q/q_h)^2c/c_h$. The last function has nonzero first derivative by $G>0$ and the smooth sound law. Inversion of its Taylor series gives the conclusion.
\end{proof}

This is a uniqueness result for local derivatives. It gives neither global reconstruction from a smooth germ nor stability of high derivatives under measurement error.

We can dispense with a phase reference altogether if powers are available as functions of $k$. A second, real envelope suffices.

\begin{samepage}
\begin{cor}
Under the same smoothness and nonvanishing assumptions, suppose $\omega,c_h,\chi$ are known. The powers $P_\sigma(k),Q_\sigma(k)$ for the $2$ drives
$$F_\sigma,\qquad (1+X)F_\sigma$$
at all large $k$ determine $G$ and all the derivatives in the theorem.
\end{cor}
\end{samepage}

\begin{proof}
Put
$$T_\sigma(k)=\frac{\mathcal A(XF_\sigma)}{\mathcal A(F_\sigma)}
              =-i\sigma\frac{A_\sigma'(k)}{A_\sigma(k)}.$$
This derivative is exact by continuity on tests. Write $A_\sigma(k)\sim a k^{i\nu}\sum_{m\ge0}b_m k^{-m}$ with $b_0=1$, $a\ne0$. Applying the endpoint lemma also with envelope $X\chi$ gives the termwise differentiated expansion. Thus
$$T_\sigma(k)\sim\frac{\sigma\nu}{k}
  +\frac{i\sigma}{k}\frac{\sum_{m\ge1}m b_m k^{-m}}{\sum_{m\ge0}b_m k^{-m}}.$$
On the other hand $Q_\sigma/P_\sigma=|1+T_\sigma|^2$. Since $T_\sigma\to0$, for all sufficiently large $k$ we have
$$\operatorname{Im}T_\sigma=-\frac{\sigma}2(\log P_\sigma)',\qquad
 \operatorname{Re}T_\sigma=\sqrt{Q_\sigma/P_\sigma-(\operatorname{Im}T_\sigma)^2}-1.$$
This gives $\nu=\lim_{k\to\infty}\sigma k\operatorname{Re} T_\sigma$ and $G=\omega/\nu$. At order $k^{-m-1}$ the coefficient of $T_\sigma$ is $i\sigma m b_m$ plus terms involving only previous $b_j$. We have recovered the normalized expansion required in the theorem.
\end{proof}

In particular one can read the first correction from $2$ power curves with the same gain, using just one direction of travel. Indeed, with $P_\infty=|a|^2/2$,
$$\frac{P_\sigma}{P_\infty}=1+\frac{2\sigma\operatorname{Re}D}{k}+O(k^{-2}),\qquad
\frac{Q_\sigma}{P_\sigma}=1+\frac{2\sigma\nu}{k}
 +\frac{\nu^2-2\operatorname{Im}D}{k^2}+O(k^{-3}).$$
Here we used $T_\sigma=\sigma\nu/k+iD/k^2+O(k^{-3})$. Alternatively the polarization formula applied to $F_\sigma,XF_\sigma$ gives $T_\sigma$ directly with $4$ readings at each $k$.

\subsection*{Concentration at the crossing}

An estimate proved away from zero could miss a concentrated stress. There is a precise extension which allows arbitrary complex locally finite measures for the limiting stress derivative. A point mass in that derivative has a different signature from either slow trace.

\begin{samepage}
\begin{thm}
Keep the $3$ calibration limits of Section \ref{sec:stress}, and replace $d$ by a complex Radon measure $\mu$ on $I$, with distributional convergence of $\mathcal D_\ell'$ as before. Put $a=\mu(\{0\})$. There exist corrected slow traces $C_R,C_L$ such that
$$A_\sigma(k)=t_\sigma k^{i\nu}+T+o(1),\qquad
 t_\sigma=-\frac{q_h\chi(0)\Gamma(1-i\nu)}{i\omega} S_\sigma,\qquad
 T=-\frac{a\chi(0)}{2i\omega c_h}.$$
Only the mass at the crossing enters $T$. In particular the power ratio formula for $S_+\ne0$ remains valid for any such measure without an atom at zero.
\end{thm}
\end{samepage}

\begin{proof}
Use the gauged integral equation on each open half, with forcing $-q\Phi\,d\mu/(2n)$ where $\Phi=(E_s^{-1},E_f^{-1})^t$. Integrate from $0$ excluding its atom. For prescribed one sided traces this gives functions of locally bounded variation up to zero by iteration of the integral with coefficient $K$. At an atom off zero the $2$ $U$ variables have the same jump. In fact their singular measure derivatives cancel identically in $j'$ there, and $\tau'+V'\rho+i\omega j=-\mu$ off zero.

For a particular solution take both slow traces zero, $Y_-(0-)=0$ and $Y_-(0+)=-q_h a/(2n(0))$. The jump in $\tau$ is $-a$ since $z(0)=-2c_h$. The jump in $j$ is $a/(2c_h)$. The products $Aj,V'j$ have zero trace on both sides. Hence the equations hold through zero with $\rho=-j'/(i\omega)$. As in Section \ref{sec:stress}, subtract this particular density from the $3$ calibration limits to obtain the coefficients of the homogeneous columns.

We verify that the particular solution contributes only $T+o(1)$. Subtract from its current the step $a{\bf1}_{X>0}/(2c_h)$ multiplied by a smooth cutoff equal to one near zero. The step contributes $T+o(1)$ by differentiation. Away from the crossing the remaining current is locally absolutely continuous since the measure terms cancel from $j'$. Its pairing with the derivative of a drive cut off away from zero tends to zero by the Riemann-Lebesgue lemma.

Near zero the remaining current is a sum on each side of a bounded variation amplitude times $|X|^{-i\nu}$ and a bounded variation function, both with zero trace. Their suprema and total variations on the open half intervals of radius $\delta$ tend to zero with $\delta$. Split the drive with smooth cutoffs at this radius of uniformly bounded variation. The bounded primitive estimate of the endpoint lemma, now integrated against the derivative measures of the amplitudes, bounds the near part uniformly in $k$ by a constant times these suprema and variations. Terms differentiating the cutoffs obey the same bound. Letting $\delta$ tend to zero proves the expansion.
\end{proof}

The order of the argument is important. Taking Fourier transforms of the separate measure derivatives away from zero would require decay which a measure need not have. It is the cancellation imposed by the current equation that permits this conclusion.

\begin{samepage}
\begin{cor}
If $a\ne0$, the power ratio tends to $r^2$ precisely when
$$t_-=r^2 t_+,\qquad |T|=r|t_+|.$$
In that case the complex ratio has no limit. In particular convergence of the complex ratio to $r$ forces $a=0$.
\end{cor}
\end{samepage}

\begin{proof}
For each $|u|=1$ take $k$ tending to infinity with $k^{i\nu}=u$. The power condition forces
$$|T+t_-u|^2=r^2|T+t_+u|^2$$
where the right hand side is positive, hence everywhere by continuity. Comparing the first harmonics gives $t_-=r^2t_+$ since $T\ne0$. Comparing constants gives the second equality. Conversely these conditions keep the limiting denominator bounded away from zero and give the power identity. The quotient $(T+t_-u)/(T+t_+u)$ varies with $u$ since $0<r<1$.
\end{proof}

A phase reference across carriers permits direct subtraction of the atom. Take $k'=k\exp(\pi/\nu)$. Then $A_\sigma(k)+A_\sigma(k')\to2T$. The separation factor is large at small $\nu$. One can instead take any fixed factor $\lambda_0>1$ with $\lambda_0^{i\nu}\ne1$ and form
$$\frac{A_\sigma(\lambda_0 k)-\lambda_0^{i\nu} A_\sigma(k)}
        {1-\lambda_0^{i\nu}}\longrightarrow T.$$
The denominator quantifies the loss of accuracy when the $2$ phases are close.

\section{Listening to the interior}\label{sec:interior}

At a fixed real frequency the logarithmic travel time sets a threshold for tests of the interior trace. Keep the hypotheses of Section \ref{sec:stress} with locally integrable stress derivative. Take real $\phi\in C_c^\infty(1,2)$ with $M=\int y^{-i\nu}\phi'(y)\,dy\ne0$, possible by integration by parts. Put $d_j=d_0 2^{-j}$ for small $d_0>0$, $p_j(X)=\phi(-X/d_j)$ and $H_N=\sum_{j=1}^N d_j^{i\nu}p_j$.

\begin{samepage}
\begin{lem}\label{packetlimit}
We have $\lim_{N\to\infty}N^{-1}\lim_{\ell\to\infty}\mathcal A_\ell(H_N)=-q_hMC_L/(i\omega)$. Reflection of the packets replaces $-C_L$ by $C_R$.
\end{lem}
\end{samepage}

\begin{proof}
Set $X=-d_m y$ in $\int j(X)p_m'(X)\,dX$. The slow current is $(d_m y)^{-i\nu}(q_h C_L+o(1))$ uniformly on the packet. The regular term gives $o(1)$ since $\int\phi'=0$. Multiply by $d_m^{i\nu}$ and average. Reflection reverses the sign of the derivative.
\end{proof}

Let $\sigma_{\ell,F}$ have Fourier transform $\langle[N_\ell(h,\ell t),N_\ell(F)]\rangle$ with kernel $e^{-it\lambda}$. Let $\mu_{\ell,F}$ be the sum of the positive fluctuation measures of centered $N_\ell(F),N_\ell(\bar F)$ in scaled frequency and their reflections. Assume uniformly in $N$ and small $\delta>0$, for $0\le\beta\le1$,
$$\begin{aligned}
\limsup_\ell\sup_{|a_j|\le1}\mu_{\ell,\sum_{j=1}^N a_j p_j}(\mathbb R)&\le CN,\\
\limsup_\ell\mu_{\ell,h}(\mathbb R)\le C,\qquad
\limsup_\ell\mu_{\ell,h}([\omega-\delta,\omega+\delta])&\le C\delta^\beta .
\end{aligned}$$
The first follows from a limiting local variance bound by $C\|F\|_{H^{1/2}}^2$. At most $2$ packets contribute to each difference. Their homogeneous seminorms are scale invariant and the squared $L^2$ norms are summable. At fixed $N$ bounded covariance matrices give uniformity over the coefficient disk.

\begin{samepage}
\begin{thm}\label{packetcost}
Suppose $\sigma_{\ell,p_j}$ has density $s_{\ell,j}$ on $|\lambda-\omega|<b$ and for some $0<\alpha\le1$,
$$L_j=\limsup_\ell\sup_{0<|x|<b}
 \frac{|s_{\ell,j}(\omega+x)-s_{\ell,j}(\omega)|}{|x|^\alpha}<\infty.$$
If $C_L\ne0$, then $\liminf_N N^{-1-\alpha/(2-\beta)}\sum_{j\le N} L_j>0$. Thus $L_j=o(j)$ excludes this trace for $\alpha=\beta=1$.
\end{thm}
\end{samepage}

\begin{proof}
For $F=\sum_{j\le N}a_jp_j$ as above, spectral Cauchy-Schwarz bounds $|\int m\,d\sigma_{\ell,F}|$ by $2\mu_{\ell,F}(\mathbb R)^{1/2}\|m\|_{L^2(\mu_{\ell,h})}$. For $m=(i0-x)^{-1}$ restricted to $|x|\ge\delta$, $x=\lambda-\omega$, the limiting upper bound is $C\sqrt N\delta^{\beta/2-1}$ by dyadic summation to a fixed radius and the total mass bound beyond. The same estimate holds for averaging on $|x|<\delta$. On this interval subtract the central density value, which enters with factor $-i\pi$. Replacing it by the average and integrating the remainder both cost $O(\delta^\alpha)$ times the sum of the H\"older bounds. Thus
$$|\mathcal A(H_N)|\le C\sqrt N\delta^{\beta/2-1}+C\delta^\alpha\sum_{j\le N} L_j.$$
For $\delta=D N^{-1/(2-\beta)}$ the first term divided by $N$ is arbitrarily small at large fixed $D$. Apply Lemma \ref{packetlimit}.
\end{proof}

\begin{samepage}
\begin{prop}\label{packetadvance}
Let $\beta=1$, $\tau_j=j\log(2)/G$. Replace $s_{\ell,j}(\omega+x)$ by $e^{i\tau_jx}s_{\ell,j}(\omega+x)$ in the definition of $L_j$, obtaining $L_j^*$. Then $\sum_{j\le N}L_j^*=o(N^{1+\alpha})$ implies $C_L=0$.
\end{prop}
\end{samepage}

\begin{proof}
Subtract $s_{\ell,j}(\omega)e^{-i\tau_jx}$ instead. Average first on $|x|<c_0/N$, with $c_0$ so small that every exponential for $j\le N$ averages to at least $1/2$. Choosing the packet phases to align the central values gives $\limsup_\ell\sum_{j\le N}|s_{\ell,j}(\omega)|\le CN+CN^{-\alpha}\sum_{j\le N}L_j^*=O(N)$. Now take $\delta=D/N$, $D\ge2$. The inner multiplier integral against the exponential is
$$-i\left(\pi-2\int_0^{\tau_j\delta}\frac{\sin t}{t}\,dt\right)=O(\min(1,1/(j\delta)))$$
by the Dirichlet integral. Sum up to $N/D$ then on doubling blocks using the partial sum bound. After division by $N$ the cost is $O((1+\log D)/D)$, the outer part costs $O(D^{-1/2})$ and the remainder tends to zero at fixed $D$. Let $D\to\infty$.
\end{proof}

For a spectral density with phase $e^{i\tau_j\lambda}$ in place of $e^{-i\tau_j\lambda}$ the sign of the sine integral changes. Its contribution then adds to the term $-i\pi$. Here is a stationary example for the spectral estimates alone, without the gas equations. Set $P=2\pi/\tau_1$ and take smooth $b_0\ge0$ compactly supported in positive energies and positive at $\omega$ and on an interval longer than $P$. Put $a(\lambda)=b_0(\lambda)/(P\sum_{m\in\mathbb Z}b_0(\lambda+mP))$. Its periodization is $1/P$, so $v_j=e^{i\tau_j\lambda}\sqrt a$ for $j\ge0$ are orthonormal in $L^2(\mathbb R_+)$. Use energy multiplication there and adjoin a vacuum $\Omega$ at zero. A unitary carrying the constant and independent symmetric signs on a product probability space to $\Omega,v_j$ transports multiplication by the signs to commuting observables. Both orthogonal complements are infinite dimensional.

Taking $j=0$ for detection gives commutator density $e^{i\tau_j\lambda}(a(\lambda)-a(-\lambda))$. The fluctuation bounds hold with $\beta=1$ by orthogonality and smoothness. Here $L_j$ has order $j^\alpha$ by $|e^{i\tau_jx}-1|\le\min(2,\tau_j|x|)$ and evaluation at $\pi/\tau_j$. The time commutator is a Schwartz function delayed by $\tau_j$, so Fourier inversion gives the reading $-2\pi i a(\omega)e^{i\omega\tau_j}+o(1)$. The average corrected by $d_j^{i\nu}$ has a nonzero limit.

\subsection*{Tests in the leads}

Assume the real frequency conservation laws and distributional limits of the density and current responses from a left constant cell to a right one beyond the normalized detector. Take $n_\ell\to n$ and $\mathcal D_\ell'\to d\in L^1_{\rm loc}$ throughout in distributions. The detector commutator adds $-nh'$ to the momentum equation, so in the gauge of Section \ref{sec:stress}
$$Y'=KY-\Psi_0(nh'+d),\qquad \Psi_0=\frac{q}{2n}(E_s^{-1},E_f^{-1})^t.$$
Write $T(X,s)$ for homogeneous transfer on either half. Since the off diagonal entries of $K$ are conjugate, it preserves $|Y_+|^2-|Y_-|^2$ and has norm at most $\exp\int |l|$ along the segment.

Take smooth tests $g_L,g_R\ge0$ of integral one in the $2$ cells. Write $L_*,R_*$ for their outer endpoints, $G_L(X)=\int_{L_*}^X g_L$, $G_R(X)=\int_X^{R_*} g_R$ and
$$Y_L=\int g_LY,\quad y_R=\int g_RY_+,\quad
 (a,b)=e_1^tT(R_*,0+),\quad e_1=(1,0)^t.$$

\begin{samepage}
\begin{prop}\label{leadtraces}
With $E_s^{-1}=e^{i\omega(X/w_R+\theta_R)}$ in the right lead we have
$$\begin{aligned}
 (C_L,B)^t&=T(0-,L_*)Y_L-\int_{L_*}^0 G_L(X)T(0-,X)\Psi_0(X)d(X)\,dX,\\
 a C_R&=-\tfrac{i\omega}2e^{i\omega\theta_R}-bB+y_R+
 \int_0^{R_*} G_R(X)e_1^t T(R_*,X)\Psi_0(X)d(X)\,dX.
\end{aligned}$$
Thus $C_R\ne0$ if $|bB|+|y_R|+\exp(\int_0^{R_*}|l|)\int_0^{R_*}(q/n)|d|<\omega/2$.
\end{prop}
\end{samepage}

\begin{proof}
Integrate from the left cell to $0-$ and from $0+$ to the right cell. Averaging the endpoints gives $G_L,G_R$ since transfer within each cell is the identity. The detector contributes $-(q_R/2)\int E_s^{-1}h'=(i\omega/2)e^{i\omega\theta_R}$ to $y_R$ by parts. Use $|a|^2-|b|^2=1$ and $|\Psi_0|\le q/n$.
\end{proof}

When $C_L=0$, a smooth $g_0\ge0$ of integral one in $(-\delta,0)$ also gives
$$|B|\le\frac{|\int g_0 j/q|+C\int_{-\delta}^0|d|}{1-C\delta}$$
for small $\delta$, since $Y(0-)=(0,B)^t$, $T(X,0-)=1+O(\delta)$ and $E_f=1+O(\delta)$. If $d=0$ throughout, $Y_L=0$ and $|y_R|<\omega/2$ suffice for the complex ratio $e^{-\pi\omega/G}$. Otherwise the projected left error must be included to test exact cancellation. In any such cell where $d=0$, $2$ suitable density averages determine $Y$, since $\rho=q(E_sY_+/w-E_fY_-/z)$ is a sum of $2$ distinct exponentials with constant coefficients.

\section{The stress spectrum}\label{sec:spectrum}

In the calibration formula the detector occurs first in the stress commutator. Its size can be estimated from the fluctuations of the $2$ observables separately. At a single frequency we need information on how the mixed spectrum varies near that frequency. On a band this extra assumption can be dropped.

Denote the detector of Section \ref{sec:source} by $h_\omega$. Write $\lambda=\ell E$ for scaled frequency. For $f\in C_c^\infty(I)$ use the complex measure $\sigma_\ell(h,f)$ given in distributions by
$$\langle[N_\ell(h,\ell t),-B_\ell(f')]\rangle
  =\int e^{-it\lambda}\,d\sigma_\ell(h,f)(\lambda).$$
The minus sign comes from the spatial derivative of $\mathcal D_\ell$. At $\zeta=\omega+i\eta$, $\eta>0$, the retarded pairing is
$$\int\frac{d\sigma_\ell(h,f)(\lambda)}{\zeta-\lambda}.$$
When taking the limit $\eta\downarrow0$ we hold $h=h_\omega$ and $f$ fixed.

For real $b$ let $\mu^B_{\ell,b}$ be the positive fluctuation measure of the centered $B_\ell(b)$ in laboratory frequency. Recall from \cite{VII} the quantity
$$Q_\ell(b)=\int\frac{d\mu^B_{\ell,b}(E)}{(1+\ell|E|)^2}.$$
For complex $b$ add the $2$ values for the real and imaginary parts. Write $V_\ell(h)$ for the sum of the centered density variances for the real and imaginary parts of $h$. Then
$$\|\sigma_\ell(h,f)\|_{-1}:=\int\frac{|d\sigma_\ell(h,f)(\lambda)|}{1+|\lambda|}
 \le 4 V_\ell(h)^{1/2} Q_\ell(f')^{1/2}.$$
Indeed, for each ordering of $2$ real observables use spectral Cauchy-Schwarz, placing the entire weight on the stress vector. Reflection of frequency in the second ordering preserves the weight. Summing over the real and imaginary parts gives the bound. For a stress defined as a form we use spectral truncations giving the stated retarded pairings, with the full weighted vector in the estimate. We assume continuity of the smeared fluctuation vectors, with this weight for the stress, on tests of fixed compact support.

\begin{samepage}
\begin{prop}\label{specpoint}
Fix $\omega>0$ and write $\sigma=\sigma_\ell(h_\omega,f)$, $\varepsilon=\|\sigma\|_{-1}$. On $|x|<r$ suppose that $d\sigma(\omega+x)=s(\omega+x)\,dx$ with
$$|s(\omega+x)-s(\omega)|\le M|x|^\alpha,\qquad 0<\alpha\le1.$$
For fixed $r,\alpha$ the boundary value exists and satisfies
$$|\mathcal D_\ell'(f)|\le C\left(\varepsilon+
       (\varepsilon^\alpha M)^{1/(1+\alpha)}\right).$$
Thus the error tends to zero if $\varepsilon\to0$ and $\varepsilon^\alpha M\to0$.
\end{prop}
\end{samepage}

\begin{proof}
For $0<\delta\le r/2$ the part with $|\lambda-\omega|\ge\delta$ costs at most $C\varepsilon/\delta$. On the remaining interval the constant $s(\omega)$ gives $-i\pi s(\omega)$ in the limit. The difference costs at most $2M\delta^\alpha/\alpha$ by absolute integration. Averaging $s$ over this interval gives
$$|s(\omega)|\le C\varepsilon/\delta+M\delta^\alpha.$$
Take $\delta=\min(r/2,(\varepsilon/M)^{1/(1+\alpha)})$ when $\varepsilon,M>0$. If $M=0$ take $r/2$, and if $\varepsilon=0$ the measure vanishes.
\end{proof}

The product in Proposition \ref{specpoint} cannot in general be replaced by a boundedness condition. Take $s(\omega+x)=b(x/d)$ for a smooth even bump with $b(0)=1$. As $d\downarrow0$ the weighted mass is of order $d$, the least $M$ of order $d^{-\alpha}$, and the reading is $-i\pi$. This example concerns the spectral estimate alone.

For comparison there is a direct sufficient condition for the prescribed order of limits at one frequency. It separates the spectral regularity needed for density measurements from that needed for stress.

\begin{samepage}
\begin{cor}\label{pointtest}
Fix $\omega>0$. Assume the boundary conservation identity of Section \ref{sec:drives}, and the vanishing stress criterion of Proposition \ref{specpoint} for every fixed $f$. Suppose the readings for the $3$ calibrated drives with detector $h_\omega$ converge at each positive damping to acoustic readings with boundary values $\mathcal A_E(F_i)$. For these $3$ density commutators assume uniformly bounded spectral variation and uniformly bounded, uniformly H\"older continuous densities on a fixed neighborhood of $\omega$. Then the iterated power ratio is $e^{-2\pi\omega/G}$.
\end{cor}
\end{samepage}

\begin{proof}
On $|\lambda-\omega|<\delta$ subtract the central value of each density. The remainder costs $O(\delta^\alpha)$ both at the boundary and at damping $\eta$, for a common exponent $\alpha>0$. On this interval the constant term changes by $O(\eta/\delta)$, by the arctangent integral. Outside it the kernels differ by at most $\eta/\delta^2$. Taking $\eta\downarrow0$ and then $\delta\downarrow0$ permits the passage to the boundary uniformly for the $3$ drives. The calibration formula gives $\mathcal A_E(F)$ for every fixed $F$ since the stress term tends to zero. The nonzero acoustic coefficient of Section \ref{sec:stress} and the power formula of Section \ref{sec:phase} give the assertion.
\end{proof}

\subsection*{A band of frequencies}

Both $h_\omega$ and the stress test $f_F$ vary with $\omega$. Applying a weak type bound for a different measure at each frequency would give no estimate on the set of bad frequencies. The following argument uses one measure for the entire band.

\begin{samepage}
\begin{lem}\label{specband}
Let $K$ be a closed interval in the interior of a bounded interval $J$. Suppose $\omega\mapsto\sigma_\omega$ is $3$ times continuously differentiable in the weighted measure norm on $J$, with
$$D=\max_{0\le j\le3}\sup_{\omega\in J}\|\partial_\omega^j\sigma_\omega\|_{-1}<\infty.$$
Then $T(\omega)=\lim_{\eta\downarrow0}\int(\omega+i\eta-\lambda)^{-1}d\sigma_\omega(\lambda)$ exists almost everywhere on $K$, and
$$|\{\omega\in K:|T(\omega)|>t\}|\le C_{K,J}D/t\qquad(t>0)$$
where the constant is independent of the family.
\end{lem}
\end{samepage}

\begin{proof}
Multiply the family by a smooth cutoff supported inside $J$ and equal to one on $K$. Extend periodically with period $|J|$. Put $u=2\pi/|J|$ and write
$$\sigma_\omega=\sum_{m\in\mathbb Z} e^{imu\omega}\sigma_m,\qquad
 \sum_m(1+|m|)\|\sigma_m\|_{-1}\le C D$$
on $K$, by $3$ integrations by parts for the nonzero Fourier coefficients. On $J$ form the finite measure
$$d\tau(\lambda)=\sum_m e^{imu\lambda}\,d\sigma_m(\lambda).$$
Its total variation is at most $CD$. Replacing $\sigma_\omega$ on $J$ by $\tau$ costs at most $CD$, uniformly in $\eta$, since
$$\left|\frac{e^{imu\omega}-e^{imu\lambda}}{\omega+i\eta-\lambda}\right|\le |m|u.$$
The error has a limit by dominated convergence. The part outside $J$ also has a limit bounded by $CD$ by separation from $K$ and the weight at infinity.

For the Cauchy transform of $\tau$ use the almost everywhere boundary limit and Loomis's weak type $(1,1)$ estimate for the Hilbert transform of a measure, as recalled in \cite{PSZ}. For positive measures the imaginary part has $L^1$ norm at most $\pi$ times the mass by the Poisson kernel bound and Fatou's lemma. Splitting into $4$ positive measures gives the assertion for complex $\tau$. The bounded errors obey the same weak estimate on the finite interval $K$.
\end{proof}

\begin{samepage}
\begin{cor}\label{specfamily}
Suppose $V_\ell(h)$ stays bounded for each fixed smooth detector test and
$$Q_\ell(f')\longrightarrow0\qquad(f\in C_c^\infty(I)).$$
For any smooth family $f(\omega)$ with common compact support in $I$ on a neighborhood of $K$, the boundary values $\mathcal D_\ell'(f(\omega))$ tend to zero in measure on $K$.
\end{cor}
\end{samepage}

\begin{proof}
Take any sequence $\ell\to\infty$. On tests of fixed compact support the uniform boundedness principle bounds the fluctuation norms by a common finite order test norm. For the weighted stress vectors apply it to the map from $f$ to the vector for $f'$. Pointwise convergence of its norm to zero is then uniform on compact sets of tests by finite approximation. Apply this to $f(\omega)$ and its first $3$ frequency derivatives on a slightly larger closed interval. The corresponding detector norms stay bounded. By bilinearity and the spectral estimate, $D$ in Lemma \ref{specband} tends to zero.
\end{proof}

The support in this corollary can cross $0$. The hypothesis on $Q_\ell$ includes such tests. Small stress on compact subsets of the open exterior alone does not give the estimate used here.

\section{A frequency band}\label{sec:band}

Take a compact band $K\subset(0,\infty)$ of positive length. We show how to use compactness of $3$ measured responses to pass from positive damping to the real axis on $K$. The responses may be unbounded near spectral lines. We use convergence in Lebesgue measure throughout.

We use the Khinchin-Ostrowski theorem for functions of bounded characteristic. For background and related majorant conditions see Malman \cite{Mal}. We include the argument for the Cauchy transforms needed here. A star denotes a nontangential boundary value.

\begin{samepage}
\begin{lem}\label{specanalytic}
Let $U$ be an open upper half disk with $K$ inside its diameter. Suppose on $U$ that
$$H_\ell(\zeta)=\int\frac{d\tau_\ell(\lambda)}{\zeta-\lambda}+R_\ell(\zeta),$$
where the complex measures have uniformly bounded total variation and the analytic remainders are uniformly bounded. Suppose $H_\ell\to H$ in $U$. If $H_\ell^*$ converges in measure to a finite function $g$ on a measurable subset of $K$, then $g=H^*$ almost everywhere on that subset.
\end{lem}
\end{samepage}

\begin{proof}
Write $\tau_\ell$ as a combination of $4$ positive measures $\mu_{\ell j}$ with coefficients $1,-1,i,-i$. Put
$$P_{\ell j}(\zeta)=i\int\frac{d\mu_{\ell j}(\lambda)}{\zeta-\lambda},\qquad
 a_\ell=\prod_{j=1}^4(1+P_{\ell j})^{-1},\qquad b_\ell=a_\ell H_\ell.$$
We have $\operatorname{Re}P_{\ell j}\ge0$. Thus $|a_\ell|\le1$, $|b_\ell|\le4+\|R_\ell\|_\infty$, and $|a_\ell|$ is bounded below at any one fixed interior point by the mass bound. Pass to locally uniform limits $a,b$ along a subsequence. Then $a\ne0$ as an analytic function and $b=aH$.

By the boundary theorem for bounded analytic functions and Jensen's formula, $a,b$ have boundary values almost everywhere and $a^*\ne0$ almost everywhere. The same holds for $a_\ell,b_\ell$ with nonvanishing required only of $a_\ell^*$. Here one can map the half disk to the disk, using the smooth boundary correspondence along $K$ \cite{Duren}. Thus the quotients have boundary values as well.

The boundary values of $a_\ell,b_\ell$ converge weak-$*$ in $L^\infty(K)$ to those of $a,b$. Indeed, for either bounded analytic function $p_\ell$ and a smooth test $\phi$ supported inside $K$,
$$\left|\int_K(p_\ell^*(x)-p_\ell(x+i\eta))\phi(x)\,dx\right|
 \le \eta\|p_\ell\|_\infty\|\phi'\|_1$$
for small $\eta$, by the Cauchy-Riemann equations and integration by parts. Use interior convergence and then density in $L^1(K)$.

On the part of the given set where $|g|\le M$, the functions $b_\ell^*-g a_\ell^*$ are uniformly bounded and tend to zero in measure. Their weak-$*$ limit vanishes there. Let $M\to\infty$ and divide by $a^*$ to obtain the conclusion.
\end{proof}

The detector itself contains the frequency. For a fixed drive $P$ let $H_{\ell,P}(\zeta)$ denote the retarded density transform with the analytic choice
$$h_\zeta(X)=\frac{w_R}{q_R}\psi(X)e^{-i\zeta X/w_R}.$$
The experimental boundary value $\mathcal A_\ell(P)$ uses $h_\omega$ even at damping $\eta>0$. We check that the difference disappears on the band.

\begin{samepage}
\begin{prop}\label{specdetector}
Suppose $V_\ell(P)$ and $V_\ell(h)$ for every fixed smooth detector test $h$ stay bounded. Then $H_{\ell,P}$ has the representation of Lemma \ref{specanalytic} on every bounded upper half disk centered at $0$. Its boundary value agrees almost everywhere on $K$ with $\mathcal A_\ell(P)$.
\end{prop}
\end{samepage}

\begin{proof}
Write $h_\zeta=\sum_{j\ge0}\zeta^j h_j$ and let $\nu_{\ell j}$ be the commutator measure with detector $h_j$ and density source $P$. The density variance bound and uniform boundedness on the compact detector support give
$$\sup_\ell\sum_{j\ge0} A^j\|\nu_{\ell j}\|_{\rm TV}<\infty\qquad(A>0).$$
Indeed, the detector vectors are bounded by a fixed finite order norm and the coefficients contain $1/j!$.

For a half disk of radius $R$ take $J=[-2R-1,2R+1]$ and use the measure $\sum_{j\ge0}\lambda^j d\nu_{\ell j}(\lambda)$ restricted to $J$. The difference on $J$ is bounded and analytic by
$$\left|\frac{\zeta^j-\lambda^j}{\zeta-\lambda}\right|\le j(2R+1)^{j-1}\qquad(j\ge1).$$
The part outside $J$ is bounded and analytic by separation. Finally the change from $h_\omega$ to $h_{\omega+i\eta}$ in the transform costs a sum of integrals with kernels
$$\frac{(\omega+i\eta)^j-\omega^j}{\omega+i\eta-\lambda}.$$
For $\omega$ in the disk diameter and small $\eta$ these are bounded by $j(R+1)^{j-1}$ and tend to zero for $\lambda\ne\omega$. Exclude the countable set of atoms of the measures for this $\ell$ and apply dominated convergence.
\end{proof}

Let $G_1,G_2,G_3$ be the $3$ fixed bumps of the calibration, $2$ on the right and one on the left. Their profiles do not vary with frequency. Write $H_{E,P}$ for the regular outgoing acoustic solution read with $h_\zeta$. It is analytic for $\operatorname{Im}\zeta>0$ with boundary value $\mathcal A_E(P)$. Indeed the integral equation at $0$ uses $|t^{-i\zeta/G}|\le1$ for $0<t<1$. For the regular homogeneous column of Section \ref{sec:stress} on $X>0$,
$$\left(|R_-|^2-|R_+|^2\right)'=2\eta\left(\frac{|R_+|^2}{w}-\frac{|R_-|^2}{z}\right)\ge0.$$
The left side before differentiation starts at $1$. Thus the incoming coefficient used to impose the outgoing condition never vanishes, including at the boundary.

\begin{samepage}
\begin{thm}\label{speccompact}
Assume the hypotheses of Corollary \ref{specfamily} and bounded $V_\ell(G_m)$ for $1\le m\le3$. At each $\ell$ take finite density and current fluctuation norms on local tests, with the conservation laws of Section \ref{sec:source}. For these $3$ drives suppose
$$H_{\ell,G_m}(\zeta)\longrightarrow H_{E,G_m}(\zeta)
 \qquad(\operatorname{Im}\zeta>0).$$
If the $3$ families of real frequency readings $\mathcal A_\ell(G_m)$ are relatively compact in measure on $K$, then for each fixed $F\in C_c^\infty(I)$,
$$\mathcal A_\ell(F)\longrightarrow\mathcal A_E(F)\quad\text{in measure on }K$$
without a separate compactness assumption for $F$.
\end{thm}
\end{samepage}

\begin{proof}
From any sequence tending to infinity extract a subsequence on which the $3$ readings converge in measure. Proposition \ref{specdetector} and Lemma \ref{specanalytic} identify their limits with the acoustic readings. Uniqueness of the $3$ limits gives convergence in measure along the full family.

At each fixed $\ell$ the term proportional to $\eta$ in the conservation identity tends to zero almost everywhere. Indeed exclude the countable set of atoms and their reflections for all detector vectors in the expansion of Proposition \ref{specdetector} and their conjugate tests. Outside this set the spectral projections at $\pm\omega$ kill the vectors for $h_\omega,\bar h_\omega$ by norm convergence of the series. Now apply the last lemma of Section \ref{sec:source}. No uniform current bound is needed.

Off the finitely many exceptional frequencies the calibrated $F_j$, $j=R,L,0$, are smooth linear combinations of the $G_m$. On closed subintervals avoiding the exceptions all coefficients are bounded and $f_F$ is smooth in frequency with common compact support in $I$. Thus Corollary \ref{specfamily} and Section \ref{sec:drives} give existence of the reading for $F$ almost everywhere. The acoustic response satisfies the same local identity with zero stress defect. Subtraction gives
$$\mathcal A_\ell(F)-\mathcal A_E(F)
 =\sum_{j=R,L,0}L_j(F)\big(\mathcal A_\ell(F_j)-\mathcal A_E(F_j)\big)
       +\mathcal D_\ell'(f_F).$$
All terms on the right tend to zero in measure on each such subinterval. Neighborhoods of the exceptional points can be taken of arbitrarily small total length.
\end{proof}

The damped hypothesis follows, for instance, from the bounded time comparison of Section 5 of \cite{VII} for the $3$ drives and the variance bounds. At each fixed $\zeta$ the detector is a fixed test, and the part after time $T$ costs at most $C_\zeta e^{-\eta T}/\eta$. This uses comparison on the exterior out to the detector, beyond the local interval $I$. To identify the limiting transform it suffices to take large $\eta$ and use analytic continuation. Indeed the acoustic energy estimate of Section 12 of \cite{VII} gives at worst exponential growth for bounded $v'$ of either sign. For large $\eta$ the time transform is then square integrable in space. This excludes the singular solution at the crossing and the growing incoming solution on the right as in \cite{VII}. The microscopic transforms are locally uniformly bounded in the upper half plane by the variance estimates.

\subsection*{A test using neighboring frequencies}

There is a direct test of the compactness assumption. For each of the $3$ readings $u_\ell$ it suffices that
$$\lim_{d\downarrow0}\limsup_{\ell\to\infty}\sup_{|s|\le d}
 \int_{K\cap(K-s)}\min(1,|u_\ell(x+s)-u_\ell(x)|)\,dx=0.$$
Indeed Proposition \ref{specdetector} and the weak type estimate give $|\{|u_\ell|>M\}\cap K|\le C/M$. Project the values onto the closed disk of radius $M$. For fixed $M$ the displayed condition gives small translation differences in $L^1$ for the projections. Replacing them by their averages on equal subintervals of length at most $d$ costs at most twice the supremum of these differences, by integration over pairs in each cell. The averages range over a bounded finite dimensional set. Taking $M$ large and then $d$ small gives subsequential compactness in measure along every sequence $\ell\to\infty$.

One sufficient spectral condition for the translation test is local $L^1$ compactness of the densities of the measures $\tau_\ell$ in Lemma \ref{specanalytic} on a slightly larger band. Here we use the particular decomposition of Proposition \ref{specdetector}. Indeed take a subsequence converging in $L^1$ on that larger band. The Cauchy transforms of the differences there tend to zero in measure by the weak type estimate. The contribution from outside the larger band is equicontinuous by separation and the mass bound. The remainders in Proposition \ref{specdetector} are also equicontinuous on $K$, since the divided differences are polynomials with locally normally convergent derivative series and the far integral stays separated from its poles. This proves subsequential compactness, which implies the translation test by translation continuity for each fixed function in measure.

A pulse delayed by $T_\ell\to\infty$ illustrates the need for such a test. Starting with a smooth pulse supported in $(0,1)$ with transform $u$, the translated pulse gives $u_\ell(\omega)=e^{i\omega T_\ell}u(\omega)$. This tends to zero with any fixed positive damping. On the real band a shift of $\pi/T_\ell$ in frequency reverses the sign of the phase, so the integral in the test stays positive for a nonzero pulse. In fact there is no convergent subsequence in measure. These uniformly bounded functions tend weakly to zero by the Riemann-Lebesgue lemma while their moduli stay fixed.

The conclusion leaves open convergence at a prescribed frequency. For the $2$ traveling drives it applies at each fixed $k$. Where the limiting denominator is nonzero it also gives convergence in measure of the power ratio. The large $k$ limit of the acoustic ratio is $e^{-2\pi\omega/G}$.

\subsection*{Canceling the exterior response}

For a ratio there is a stronger conclusion. We can allow a delayed signal from the exterior with no compactness there. A nonzero damped response at one point prevents the undamped denominator from being too small on a large part of the band. We apply the classical two constants theorem after clearing a bounded analytic denominator.

\begin{samepage}
\begin{lem}
In the setting of Proposition \ref{specdetector} let $\zeta_0$ be one point in the upper half plane with
$$\liminf_{\ell\to\infty}|H_{\ell,P}(\zeta_0)|>0.$$
Then there is a constant $C$ such that for every $0<\delta<1$,
$$\limsup_{\ell\to\infty}
 |\{\omega\in K:|\mathcal A_\ell(P)|<\delta\}|
 \le\frac{C}{\log(1/\delta)}.$$
In particular the reciprocals are bounded in measure.
\end{lem}
\end{samepage}

\begin{proof}
Take a large upper half disk containing $\zeta_0$ and with $K$ strictly inside its diameter. Form the bounded analytic functions $a_\ell,b_\ell=a_\ell H_{\ell,P}$ of Lemma \ref{specanalytic}. For all large $\ell$ we have $|b_\ell(\zeta_0)|\ge c>0$ by the lower bound on $|a_\ell(\zeta_0)|$. Write $M\ge1$ for a uniform upper bound on $|b_\ell|$. Jensen's inequality for the logarithm of the modulus of an analytic function gives
$$\int_{\partial U}\log\frac{M}{|b_\ell^*|}\,d\Omega_{\zeta_0}
       \le\log\frac{M}{c},$$
where $\Omega_{\zeta_0}$ is harmonic measure. Indeed map $\zeta_0$ to the center of the disk, apply the circular mean inequality at radii less than one and use Fatou's lemma since $|b_\ell|\le M$. On $K$ the density of harmonic measure is bounded below by a positive constant, by conformal reflection across the open diameter. Since $|b_\ell^*|\le|\mathcal A_\ell(P)|$ almost everywhere, the asserted bound follows. For an arbitrary sequence of scales the uniform boundedness argument can be applied along that sequence. Equivalently a failure of a common bound for large scales would give a contradicting sequence.
\end{proof}

Now interchange the roles of the $2$ sides in the choice of the $3$ bumps. Take $2$ fixed interior bumps $P_1,P_2$ for which the restrictions of $L_L,L_0$ to their span are independent at one frequency. Take a single exterior bump $P$ with $L_R(P)\ne0$ at the same frequency. These conditions persist except at finitely many points of $K$.

\begin{samepage}
\begin{thm}\label{canceltest}
Assume the local stress and detector hypotheses of Corollary \ref{specfamily}, finite local density and current fluctuation norms at each scale and the conservation laws of Section \ref{sec:source}. Assume bounded density variances for $P_1,P_2,P$. Suppose the $2$ interior readings are relatively compact in measure on $K$ and
$$H_{\ell,P_1}(\zeta),H_{\ell,P_2}(\zeta)\longrightarrow0
                      \qquad({\rm Im}\,\zeta>0).$$
For $P$ assume only the nonvanishing hypothesis of the lemma in addition to the variance bound. For fixed profiles $F,H$ in $I$ with $L_R(H)\ne0$ almost everywhere on $K$,
$$\frac{\mathcal A_\ell(F)}{\mathcal A_\ell(H)}
      \longrightarrow\frac{L_R(F)}{L_R(H)}
                  \quad\text{in measure on }K.$$
In particular for the traveling drives the iterated power ratio is $e^{-2\pi\omega/G}$ in measure on $K$.
\end{thm}
\end{samepage}

\begin{proof}
The interior readings tend to zero in measure by analytic identification. For any fixed $F$ subtract $P L_R(F)/L_R(P)$. Its remainder has zero right coefficient. Subtract a combination of $P_1,P_2$ to kill the other $2$ coefficients. All multipliers are smooth and bounded on closed subintervals away from the finite exceptional set. As in Theorem \ref{speccompact}, the compact solution for this remainder gives an error tending to zero in measure. Thus
$$\mathcal A_\ell(F)=\frac{L_R(F)}{L_R(P)}\mathcal A_\ell(P)+o(1)$$
in measure. Dividing by $\mathcal A_\ell(P)$ preserves convergence of the error to zero by the lemma. Use this for $F,H$ and then divide the $2$ normalized limits. The frequencies where a denominator vanishes may be assigned arbitrary values on the microscopic side, since their measure tends to zero.

Take $H=F_+$ and $F=F_-$. The smooth endpoint estimate for $L_R$ is uniform on $K$. Indeed all smooth amplitudes and their derivatives of fixed order are bounded on the compact band by the regular integral equation, and the leading modulus is bounded away from zero. Thus $L_R(F_+)$ has no zero there for sufficiently large $k$, and the limiting squared ratio tends uniformly to the stated exponential.
\end{proof}

This uses only one complex frequency for the exterior drive. To see the distinction, a common factor $1+\exp(i\zeta T_\ell)$ with $T_\ell\to\infty$ can prevent compactness of the individual readings. On the real axis this factor has zeros, yet it cancels from the ratio except at those zeros. The lemma allows additive errors which tend to zero in measure. It gives no protection for a selected frequency that tracks the zeros.

\section{Removing the sonic point}\label{sec:sonic}

We now examine the tests which cross the origin. A distribution can vanish off a point and still have a mass there. Even in the positive spectral estimate this issue arises, because a test $f'$ of the stress need not be small at $0$. The exact continuity equation changes the problem. It permits us to remove a derivative from the term with coefficient $v$, which does not vanish at zero. The remaining derivative has coefficient $A$, which does vanish there.

All Sobolev norms below are on the line, with compact tests extended by zero. The norm $H^{1/2}$ can be taken to be the sum in quadrature of the $L^2$ norm and the square root of the integral of $|f(x)-f(y)|^2/|x-y|^2$. The following cutoff will be used in both the positive and the mixed estimates.

\begin{samepage}
\begin{lem}\label{cap}
There are smooth functions $u_m$, supported in an arbitrarily small fixed neighborhood of zero and equal to one on a smaller neighborhood depending on $m$, such that
$$\|u_m\|_{H^{1/2}}+\|X u_m'\|_{H^{1/2}}\le C m^{-1/2}.$$
Consequently for any fixed smooth test $f$ and $f_m=u_m f$ one has
$$\|f_m\|_{H^{1/2}}+\|A f_m'\|_{H^{1/2}}\le C_f m^{-1/2}$$
with a uniform constant for bounded smooth families on a common compact set.
\end{lem}
\end{samepage}

\begin{proof}
Take $u_m=m^{-1}\sum_{j=1}^m u(2^j X)$ for a smooth compact cutoff $u$ equal to one near zero, as in the capacity argument of \cite{VII}. The same average with $u$ replaced by $X u'$ gives $X u_m'$. For either profile $p$, the homogeneous scalar product of $p(2^j X)$ and $p(2^k X)$ for $j\le k$ is bounded in absolute value by
$$C 2^{j-k}\int |\xi|\,|\widehat p(\xi)|\,|\widehat p(2^{j-k}\xi)|\,d\xi
       \le C_p 2^{j-k}.$$
This follows by Fourier transformation of the difference integral. Summation gives a squared seminorm of order at most $1/m$, and the $L^2$ norms of the individual dilates are summable. Use smooth multiplication and smoothness of $A(X)/X$ at zero for the last assertion.
\end{proof}

We use centered observables on the stationary vector and write their norms as $\|N_\ell(f)\|,\|J_\ell(f)\|$. For complex tests it suffices to add the estimates for the real and imaginary parts. All upper limits in the fluctuation bounds are for a fixed test.

\begin{samepage}
\begin{thm}\label{removepositive}
Suppose that in a neighborhood of the sonic point the integrated fluctuations satisfy
$$\limsup_{\ell\to\infty}\big(\|N_\ell(b)\|+\|J_\ell(b)\|\big)
                     \le C\|b\|_{H^{1/2}}.$$
If $Q_\ell(f')\to0$ for every $f\in C_c^\infty(I\setminus\{0\})$, then $Q_\ell(f')\to0$ for every $f\in C_c^\infty(I)$. No rate of convergence as the support approaches the crossing is required.
\end{thm}
\end{samepage}

\begin{proof}
Let $\Lambda_\ell$ be the generator of scaled time translations with the stationary vector at energy zero. On spectral truncations the $2$ conservation laws read
$$i\Lambda_\ell N_\ell(b)=J_\ell(b'),\qquad
 B_\ell(f')=i\Lambda_\ell J_\ell(f)-2J_\ell(vf')
                          +N_\ell(V'f-Af').$$
Use the first identity on $vf$ before estimating the second. This gives
$$B_\ell(f')=i\Lambda_\ell\big(J_\ell(f)-2N_\ell(vf)\big)
                   +2J_\ell(v'f)+N_\ell(V'f-Af').$$
Both $(1+|\Lambda_\ell|)^{-1}$ and its product with $\Lambda_\ell$ are contractions. For $f_m$ of Lemma \ref{cap} the upper limit of $Q_\ell(f_m')^{1/2}$ is thus at most $C_f/\sqrt m$, by passing from the truncations to the full weighted norm. For each fixed $m$ the test $f-f_m$ vanishes near zero, so its contribution tends to zero by hypothesis. Take the upper limit first in $\ell$, then let $m$ tend to infinity.
\end{proof}

This proves a local implication for the microscopic gas without constructing a limiting Hilbert space of fluctuations. In particular it uses no representation of a current as a function of densities and no positivity of an acoustic energy on the supersonic side. It also explains why estimating $J_\ell(v f_m')$ by its unweighted norm would be too costly.

\subsection*{Eliminating the current}

There is a second way to pass through the crossing for a detector. In this argument only a density fluctuation bound will be needed. We allow all compact source tests on the line, including tests which meet the detector. Fix a real smooth test $\theta$ of integral one in the flat left lead and put
$$P g(X)=\int_{-\infty}^X\left(g(t)-\theta(t)\int g\right)dt,\qquad
 c_\zeta(f)=\int(2v'+i\zeta)f.$$
Then $P g$ is compactly supported, and $c_\zeta(\theta)=i\zeta$. As in Section \ref{sec:band} take $h_\zeta$ analytic, and write $H_{\ell,F}(\zeta)$ for the density reading. Set
$$\begin{aligned}
 g_\zeta(f)&=2vf'-i\zeta f,\qquad
 K_\zeta f=Af'-V'f+i\zeta P g_\zeta(f),\\
 W_{\ell,\zeta}(f)&=H_{\ell,K_\zeta f}(\zeta)-\int n_\ell h_\zeta'f,\\
 E_{\ell,\zeta}(f)&=W_{\ell,\zeta}(f)
             -\frac{c_\zeta(f)}{i\zeta}W_{\ell,\zeta}(\theta).
\end{aligned}$$
The last expression is formed from density measurements and the stationary mean. Its analytic continuation uses no information about the current at infinity.

\begin{samepage}
\begin{lem}\label{project}
At positive damping one has
$$E_{\ell,\zeta}(f)=\mathcal D_{\ell,\zeta}'(f)
           -\frac{c_\zeta(f)}{i\zeta}\mathcal D_{\ell,\zeta}'(\theta)$$
using detector $h_\zeta$ on both sides. For fixed $f$ the boundary value $E_{\ell,\omega+i0}(f)$ is given almost everywhere by the density formula with real frequency coefficients and detector $h_\omega$. In the local calibration of Section \ref{sec:drives},
$$E_{\ell,\omega+i0}(f_F)=\mathcal A_\ell(F)-\sum_i L_i(F)\mathcal A_\ell(F_i)$$
at frequencies where these density readings exist with the indicated tests.
\end{lem}
\end{samepage}

\begin{proof}
The continuity equation gives
$$\mathcal J(g)=i\zeta H_{\ell,Pg}(\zeta)+\mathcal J(\theta)\int g.$$
Since $\int g_\zeta(f)=-c_\zeta(f)$, momentum balance gives $\mathcal D'(f)=W_{\ell,\zeta}(f)-c_\zeta(f)\mathcal J(\theta)$. Eliminate the constant with the test $\theta$. For fixed $f$, $K_\zeta f$ is polynomial in $\zeta$ with fixed test coefficients. Proposition \ref{specdetector} gives the boundary statement by taking the finite sum. For the last formula $g_\omega(f_F)=-b_F'$, so $c_\omega(f_F)=0$ and $K_\omega f_F=F^\circ$. The detector contact vanishes. For varying frequency tests the real density formula means evaluation with the tests frozen at that frequency.
\end{proof}

In what follows write $E_\ell(f)$ for this real density formula. We use a compact band $K\subset(0,\infty)$ of positive length. For a measurable function $u$ there put
$$[u]_K=\sup_{t>0}t\,|\{\omega\in K:|u(\omega)|>t\}|.$$
The union bound gives $[u+v]_K\le2([u]_K+[v]_K)$. In particular smallness of this quantity implies convergence in measure.

\begin{samepage}
\begin{thm}\label{removedensity}
Suppose $n_\ell\to n$ in distributions and $V_\ell(b)$ stays bounded for each fixed smooth compact density test. Near zero assume only
$$\limsup_{\ell\to\infty}V_\ell(b)^{1/2}\le C\|b\|_{H^{1/2}}.$$
Suppose $E_\ell(f)\to0$ in measure on $K$ for each fixed smooth compact $f$ vanishing near zero. Then the conclusion holds for every smooth family $f(\omega)$ on a neighborhood of $K$ with common compact support, including tests across zero.
\end{thm}
\end{samepage}

\begin{proof}
Work along an arbitrary sequence $\ell\to\infty$ and a slightly larger closed interval $J$ inside the given neighborhood. On a fixed compact support the density fluctuation maps are equicontinuous in the smooth test topology by uniform boundedness. Thus the detector family and its first $3$ derivatives have bounded norms there. For a family of source tests $b(\omega)$ the commutator measure of the $2$ density tests has total variation at most $4 V_\ell(h_\omega)^{1/2} V_\ell(b(\omega))^{1/2}$. Differentiate this pairing by the product rule and apply Lemma \ref{specband}. It follows that
$$[\mathcal A_\ell(b(\omega))]_K
  \le C\max_{j\le3}\sup_{\omega\in J}
              V_\ell(\partial_\omega^j b(\omega))^{1/2}.$$
Here and in such maxima the order zero is included. This also establishes existence almost everywhere for the frozen tests. Finite sums of fixed spatial tests with smooth scalar coefficients approximate $f(\omega)$ in every smooth seminorm, by a cutoff and Fourier series in frequency. They can be taken to vanish near zero if the family does so on a common neighborhood. The displayed bound for $K_\omega f$, the boundedness in measure of $W_{\ell,\omega}(\theta)$ and the distributional mean bound thus extend the hypothesis to these families.

Take $f_m=u_m f$ with the cutoff supported away from $h_\omega$. Integration by parts gives
$$P g_\omega(f_m)=2v f_m-P((2v'+i\omega)f_m).$$
For tests on the fixed compact set $P$ maps $L^2$ boundedly into $H^1$ on a common larger compact set. More precisely, since the support of $f_m$ is near zero, the primitive in this formula is the sum of a term supported near zero of $H^1$ norm at most $C\|f_m\|_2$ and a fixed smooth function times $c_\omega(f_m)$. To see this replace $\theta$ in $P$ by a unit integral test near zero, then subtract the $2$ primitives. This localization matters since the half derivative bound is local.

By Lemma \ref{cap} the local part of $K_\omega f_m$ and its first $3$ frequency derivatives have $H^{1/2}$ norm at most $C/\sqrt m$. The remaining fixed profiles have coefficients of the same order, including $c_\omega(f_m)$. At fixed $m$ the upper limit bounds on fluctuation norms hold uniformly over each compact smooth family by a finite net and equicontinuity. Thus
$$\limsup_{\ell\to\infty}[E_\ell(f_m)]_K\le C/\sqrt m.$$
Apply the conclusion off zero to $f-f_m$ and let $m$ tend to infinity.
\end{proof}

The hypothesis on $E_\ell$ follows, for example, from $Q_\ell(f')\to0$ for fixed tests away from zero, including $\theta$. Indeed Lemma \ref{project} and Corollary \ref{specfamily} apply on each compact interval of source positions with the same spectral proof, even for overlapping supports of source and detector. In using the projected identity with the detector frozen at $\omega$, take the boundary value with $h_\omega$ on both sides before using Proposition \ref{specdetector}. The real projection can also be small when the $2$ individual stress measurements are not.

\subsection*{Determining the damped response}

A further consequence is that the damped hypotheses can themselves be proved from measurements on a real band. We require the projected stress comparison on both open sides all the way into the constant leads, including the detector region. We impose a mild growth condition in the leads. For each fixed compact test $p$ suppose
$$\limsup_{\ell\to\infty} V_\ell(p(\cdot-y))^{1/2}
                      \le C_p(1+|y|)^{m_p}$$
for some finite exponent $m_p$ and all $y$. For example, a global upper bound by the half derivative norm has this property. The order here is first the upper limit in $\ell$ and then translation in the limiting estimate.

\begin{samepage}
\begin{thm}\label{damped}
Under the hypotheses of Theorem \ref{removedensity} on the line and the growth condition above, assume the projected stress comparison on a compact positive band of nonzero length. Then for each $F\in C_c^\infty(I)$,
$$H_{\ell,F}(\zeta)\longrightarrow H_{E,F}(\zeta)
             \qquad({\rm Im}\,\zeta>0)$$
locally uniformly in the upper half plane. In particular every interior drive has zero damped limit and some exterior drive has nonzero damped limit.
\end{thm}
\end{samepage}

\begin{proof}
Take any sequence of scales tending to infinity. Spectral Cauchy-Schwarz bounds the density transforms on compact subsets of the upper half plane by a common finite order seminorm of the source on each fixed compact support. Extract a subsequence on a countable dense family of tests and exhaust the line by compact intervals. By equicontinuity and the normal family theorem the transforms converge locally uniformly for every test, to a distribution $\rho_\zeta$ analytic in $\zeta$ when tested. The translate bound passes to $\rho_\zeta$, up to constants depending on $\zeta$. It belongs locally to $H^{-1/2}$ near zero.

For every fixed $f$ the analytic functions $i\zeta E_{\ell,\zeta}(f)$ have locally uniform limits. They are finite sums of fixed density transforms times polynomials and a locally bounded analytic mean term. On any bounded upper half disk centered at zero these functions have the representation of Lemma \ref{specanalytic}. Indeed in Proposition \ref{specdetector} the measures were restricted to a fixed bounded interval. A polynomial multiplier can be evaluated at the spectral variable, with the divided difference contributing a bounded analytic remainder. The mean is uniformly bounded there by convergence of the density distributions on the compact detector support. By Theorem \ref{removedensity} the boundary limit in measure is zero on the band. In the Khinchin-Ostrowski argument of Lemma \ref{specanalytic} this makes $b^*$ zero on a set of positive measure, whence $b$ vanishes identically by boundary uniqueness. Thus the analytic limit of $E_{\ell,\zeta}(f)$ is zero everywhere.

Write $W_\zeta$ for the limiting functional in the density formula. Define a distribution
$$j_\zeta(g)=i\zeta\rho_\zeta(Pg)+\frac{W_\zeta(\theta)}{i\zeta}\int g.$$
Since $P b'=b$ and $W_\zeta(f)=c_\zeta(f)W_\zeta(\theta)/(i\zeta)$, substitution gives, omitting the subscripts,
$$j'+i\zeta\rho=0,\qquad
 (2vj+A\rho)'+V'\rho+i\zeta j=-n h_\zeta'.$$
This reconstructs a current for the limiting density. No compactness of the microscopic currents has been used.

It remains to select the solution. First take $0<{\rm Im}\,\zeta<G/2$. In either flat lead away from $h_\zeta$ the $2$ density waves are multiples of
$$e^{-i\zeta X/w},\qquad e^{-i\zeta X/z}.$$
On the far left both grow exponentially towards $-\infty$ at distinct rates. On the far right the first grows towards $+\infty$. The polynomial bound on translates excludes each growing wave, by using a bump with nonzero integral against its exponential and starting with the fastest growth. Thus both fields vanish on the open left half by ordinary uniqueness. The slow field vanishes on the far right beyond the detector.

Near zero $j\in H^{1/2}_{\rm loc}$ by the first equation. Form $U_\pm$ as in Section \ref{sec:stress} with $\omega$ replaced by $\zeta$. Initially $U_\pm$ are locally in $H^{-1/2}$. The unweighted equation for $U_-'$ shows that $U_-$ is locally in $H^{1/2}$ as well. Here we used that a distribution and its derivative locally in $H^{-1/2}$ give local $H^{1/2}$ regularity, by a cutoff and the Fourier norm. Since $U_+=U_-+j/q$, both are now locally in $L^2$. The same unweighted equation gives $U_-\in H^1_{\rm loc}$. Its continuous trace is zero because the field on the left vanishes.

On the right use the gauged equation of Section \ref{sec:drives}. Its coefficient is integrable near zero since the $2$ off diagonal factors are of size $O(X^{\pm{\rm Im}\,\zeta/G})$. Both gauged traces therefore exist. Up to the detector the solution must be
$$U_+=C_R E_s E_f R_-,\qquad U_-=C_R E_s E_f R_+,$$
where all factors are evaluated at $\zeta$. Indeed these functions have traces $(C_R,0)$ in the gauge and the regular column is unique by the integral equation. In the right lead $E_s E_f R_-=\beta(\zeta)e^{-i\zeta X/w_R}$ with $\beta(\zeta)\ne0$ by the increasing flux difference of Section \ref{sec:band}. Integrating the slow equation across the detector and using zero slow field beyond it gives
$$0=C_R\beta(\zeta)-\frac{q_R}{2}\int e^{i\zeta X/w_R}h_\zeta'(X)\,dX
       =C_R\beta(\zeta)+\frac{i\zeta}{2}.$$
Consequently $\rho_\zeta(F)=\int j F'/(i\zeta)$ is exactly the acoustic reading of Section \ref{sec:stress}. The same determinant proof applies since $|X^{-i\zeta/G}|=X^{{\rm Im}\,\zeta/G}$ on the right. Analytic continuation gives the result in the whole upper half plane. Every subsequence has the same limit, proving convergence. The nonzero right column has a nonzero density on some exterior cell, so an exterior drive can be chosen there.
\end{proof}

There is a useful local version of the argument. For $2$ drives supported in a left constant cell the zero damped limit follows by imposing the projected comparison only in the open lead from $-\infty$ to the right end of the cell. In fact $\theta$ can be placed there, the reconstruction uses only tests in this half line and the growth argument already kills both waves. The crossing and the right lead play no role in this assertion.

\begin{samepage}
\begin{cor}\label{twoleft}
Keep the assumptions of Theorem \ref{damped}. Take $2$ fixed smooth interior bumps with independent left and regular columns at one frequency. If their undamped readings are relatively compact in measure on $K$, then for each sufficiently large fixed $k$ the microscopic power ratio tends in measure on $K$ to the acoustic power ratio. Its subsequent limit is $e^{-2\pi\omega/G}$ in measure on $K$. In particular no damped comparison or separate lower bound for an exterior measurement need be assumed.
\end{cor}
\end{samepage}

\begin{proof}
Choose a right bump $P$ with $L_R(P)\ne0$ at the same frequency. Its acoustic reading is nonzero there, hence also at some nearby point in the upper half plane by continuity. Theorem \ref{damped} gives the required lower bound at this point. It also gives zero damped limits for the $2$ left bumps. Their compactness and Lemma \ref{specanalytic} imply convergence to zero in measure. For the proof of Theorem \ref{canceltest} the only stress errors needed are those of the compact solutions away from the finite exceptional set of frequencies. Lemma \ref{project} identifies them with $E_\ell(f_F)$, which tends to zero in measure by Theorem \ref{removedensity}. The cancellation and uniform large $k$ estimate therefore apply unchanged.
\end{proof}

The comparison in the damped theorem uses a boundary set of positive measure to identify an analytic function. It does not extrapolate undamped convergence from one band to another. In particular the corollary uses the projected comparison on the band where the ratio is being measured.

\section{The uniform gas at finite coupling}\label{sec:resonance}

How small can the damping be? Even on a uniform ring a line of vanishing weight can change the limiting answer at a fixed real frequency. We give an example with no adjustment of the coupling or density.

Take $N=nL$ atoms in the boosted Lieb-Liniger ground state with $n,g>0$ fixed and $v_L\in(2\pi/L)\mathbb Z$. Use scaled time $t$ in units of $L$. For a positive integer $r$ put $p=2\pi r$, $N_r=\sum_j e^{ipx_j/L}$. Write $y_a=L(E_a-E_0)$ and $b_a=|\langle a|N_r|0\rangle|^2$ in the rest frame. The retarded density transform in the normalization of Theorem 2.3 of \cite{VII} is
$$\chi_{L,r}(\zeta)=\sum_a b_a\left(\frac1{\zeta-pv_L-y_a}-\frac1{\zeta-pv_L+y_a}\right).$$
For $v_L\to v$ the acoustic prediction is $np^2/((\zeta-pv)^2-c^2p^2)$.

\begin{samepage}
\begin{prop}
For fixed $r,\omega$ with $|\omega-pv|\ne cp$ the transform at $\omega+i\eta_L$ tends to the acoustic prediction at $\omega$ whenever $\eta_L\to0$ and $L^2\eta_L\to\infty$.
\end{prop}
\end{samepage}
\begin{proof}
Only $|\omega-pv|=2\pi c(r+2m)$ with integer $m\ge1$ remains by Theorem 2.3 of \cite{VII}. In the window of radius $2\pi c$ about this energy Proposition 8.6 of \cite{VII} gives $\sum b_a=O(L^{-2})$. Its contribution is $O(L^{-2}/\eta_L)$. Outside the window the denominators stay separated from zero. The $r$ leading states give the acoustic answer and exhaust $\sum y_a b_a=np^2/2$ in the limit by Theorem 2.1 of \cite{VII}. The uniform gap in $y_a$ for excited states from the proof of Theorem 6.4 of \cite{VII} finishes the argument.
\end{proof}

To reach the real axis we need the displacement of each line through second order. Dress $1,\kappa_g(\cdot-y)$ on $[-Q,Q]$ by $(1-\kappa_g/(2\pi))^{-1}$ where $\kappa_g(x)=2g/(g^2+x^2)$ acts by truncated convolution. Denote the results by $Z,R(\cdot,y)$ with $\int Z/(2\pi)=n$. Put
$$A_*=R(Q,Q),\qquad b=R(Q,-Q),\qquad Z_*=Z(Q),\qquad
\mathcal E_g=1-g\partial_g$$
at fixed $n$. Write $u_2=\mathcal E_g(2\pi A_*/Z_*^2)$ and $u_3=\mathcal E_g(2\pi(A_*-b)/Z_*^2)$.

Fix $s=r+m$, $m\ge1$. Move finitely many ground Bethe numbers outwards by fixed amounts, totaling $s$ on the right and $m$ on the left. The final numbers must be distinct. For each move $j$ let $d_j$ be the signed displacement, $l_j=|d_j|$ and $h_j$ the fixed initial depth counted from $0$ at the corresponding end. Write $a_j=(l_j-1)/2-h_j$ and set
$$\Delta=\pi\left[u_2 r^2+u_3\left(2sm+\sum_j l_j\left(a_j^2+\frac{l_j^2-1}{12}\right)\right)\right].$$

\begin{samepage}
\begin{lem}
With $1/m_*=(1+nc_n/c)/(2Z_*)$ we have
$$y_a=2\pi c(r+2m)+\frac{4\pi^2}{Lm_*}\sum_j l_j a_j+\frac{\Delta}{L^2}+O(L^{-3})$$
where $u_2,u_3$ and hence $\Delta$ are strictly positive at every finite coupling.
\end{lem}
\end{samepage}
\begin{proof}
Set $a_0=n/2$, $\theta(x)=2\arctan(x/g)$ and solve
$$h(q)+\int\theta(h(q)-h(p))\,d\mu(p)=2\pi q$$
on a slightly enlarged interval. Use Lebesgue measure on $[-a_0,a_0]$ for $h$ and the measure $\mu_t=L^{-1}\sum_j\delta_{q_j(t)}$ for $h_t$, where
$$q_j(t)=\frac{j-(N+1)/2+td_j}{L}$$
with $d_j=0$ at unchanged labels. The linearization $M$ in $h$ is the identity plus the integral of $\kappa_g(h(q)-h(p))(f(q)-f(p))$ on a test $f$. The inverse has norm one in the supremum norm. Indeed after dividing by $1+\int \kappa_g\,d\mu$ the remaining integral operator has norm strictly below one, uniformly in $L,t$. The inverse is positive and preserves constants. The solutions are smooth by implicit differentiation. Crossing labels along $0\le t\le1$ causes no singularity. Since $g\partial_g\theta(x)=-x\kappa_g(x)$, we have $\mathcal E_g h=M^{-1}h$, also for the discrete equation. Differentiating the discrete energy $\sum_j h_t(q_j(t))^2/2$ and using symmetry of its Bethe Jacobian gives
$$y_a=2\pi\int_0^1\sum_j d_j(\mathcal E_g h_t)(q_j(t))\,dt.$$

Midpoint quadrature and the moved nodes give
$$\int f\,d\mu_t-\int_{-a_0}^{a_0} f
 =L^{-2}\big((st-1/24)f'(a_0)+(1/24-mt)f'(-a_0)\big)+O(L^{-3})$$
on bounded smooth families. Hence
$$h_t=h+L^{-2}\big((st-1/24)H_++(1/24-mt)H_-\big)+O(L^{-3}),\qquad
 H_\pm(q)=\frac{h'(a_0)R(h(q),\pm Q)}{Z(h(q))}.$$
Indeed $h(a_0)=Q$, $h'=2\pi/Z(h)$ and $M H_\pm=h'(a_0)\kappa_g(h\mp Q)$ by changing variables to rapidity. Substitution thus cancels the quadrature error through order $2$. The residual and its $g$ derivative are $O(L^{-3})$ uniformly. The inverse bound gives the same error in the solution and then in its derivative by differentiating the residual equation, since $M$ and the explicit $g$ derivative of the equation are uniformly Lipschitz in $h$.

Write $W=\mathcal E_g h$. By dressing, Corollary 8.5 of \cite{VII} and $2\pi Z'(Q)=Z_*(b-A_*)$,
$$W(a_0)=c,\qquad W'(a_0)=2\pi/m_*,\qquad W''(a_0)=\mathcal E_g h''(a_0)=u_3.$$
The nodes moved at the $2$ ends are $\pm(a_0+(a_j+l_j(t-1/2))/L)$. Taylor expansion of the odd function $W$ and $\int_0^1(t-1/2)^2dt=1/12$ give the claimed terms involving $a_j$, with $l_j^2/12$ in place of $(l_j^2-1)/12$. The correction from $H_\pm$, reflected into each other and with $\mathcal E_g H_\pm(a_0)=u_2,u_2-u_3$ respectively, adds to the coefficient of $\pi/L^2$ the amount
$$(s-1/12)(s u_2-m(u_2-u_3))+(1/12-m)(s(u_2-u_3)-m u_2)
 =u_2 r^2+u_3(2sm-(s+m)/12).$$
This gives $\Delta$ since $\sum_j l_j=s+m$.

For the sign, $A_*>b>0$ by the resolvent series, pairing opposite arguments on the positive half interval for the difference. Also $R_x(Q,-Q)<0$ by differentiating the integral equation. Differentiating in the endpoints gives
$$2\pi\partial_Q R(x,y)=\sum_{\pm}R(x,\pm Q)R(\pm Q,y).$$
Translating the interval gives $2\pi(\partial_x+\partial_y)R(x,y)=R(x,-Q)R(-Q,y)-R(x,Q)R(Q,y)$. Hence $dA_*/dQ=b^2/\pi$ and $db/dQ=A_* b/\pi+2R_x(Q,-Q)$. On quantities homogeneous of degree $-1$ in $n,g$ we have $\mathcal E_g=2+n\partial_n=2+c\partial_Q$ by Theorem 8.4 of \cite{VII}. Using $d\log Z_*/dQ=b/\pi$ and $2cb/\pi=1-\alpha$ with $\alpha=nc_n/c>0$, we get
$$\frac{Z_*^2}{2\pi}u_2=(1+\alpha)A_*+cb^2/\pi,\qquad
\frac{Z_*^2}{2\pi}u_3=\frac{1+3\alpha}2(A_*-b)-2cR_x(Q,-Q).$$
Both are strictly positive.
\end{proof}

Take $-c\le v\le0$ and choose allowed boosts with $L^2(v_L-v)\to d\ge0$ finite. Such subsequences exist by approximating $v/(2\pi n)$ from above with denominators $N$ and error $O(N^{-2})$, passing to a convergent subsequence of scaled errors. At rational values use multiples of the denominator.

\begin{samepage}
\begin{thm}
Set $\omega=pv+2\pi c(r+2m)$. For $\operatorname{Im} z>0$ or $z=0$ we have
$$\lim_{L\to\infty}\chi_{L,r}(\omega+z/L^2)
 =\frac{np^2}{(\omega-pv)^2-c^2p^2}
 +\frac{r^4 b^2}{s^2m^2}\sum_{x,y}\frac1{z-\Delta_{xy}-pd}$$
where $\Delta_{xy}$ uses a single move of length $s$ at depth $x$ on the right and one of length $m$ at depth $y$ on the left. Sum over integers $0\le x<s$, $0\le y<m$ satisfying
$$s(s-1-2x)+m(m-1-2y)=0.$$
In particular any such pair changes the undamped limit.
\end{thm}
\end{samepage}
\begin{proof}
Outside the window the first proof applies. Inside, the ordered displacements partition $s$ at the right and $m$ at the left by the gap argument of Theorem 2.3 of \cite{VII}. Thus there are boundedly many states. The lemma gives an inverse denominator of order at most $L^2$ for every one, including at $z=0$ by strict positivity of $\Delta$. By Proposition 8.6 of \cite{VII} and its proof, only the stated pairs have weight of order $L^{-2}$, namely $(r^4b^2/(s^2m^2)+o(1))/L^2$. All other weights are $o(L^{-2})$. For these pairs the first splitting vanishes precisely under the displayed condition. The first denominator is then $(z-\Delta_{xy}-pd+o(1))/L^2$, proving the formula.
\end{proof}

Thus $L^{-2}$ in scaled frequency, or $L^{-3}$ in laboratory frequency, is sharp in general. For $r=2$, $m=1$ the only surviving pair is $(1,0)$ and $\Delta_{10}=4\pi u_2+8\pi u_3$. With $v_L=v=0$ the discrepancy occurs along the entire sequence.

For the tight rubidium tube take $n=1$, $g=1.7254$ and $m=1$. For $r=2$ the sound frequency in the rest frame is $4\pi c\simeq14.68361$. The program \texttt{resonance.py} solves the Bethe equations and computes the density determinant of \cite{VII} with each hole as auxiliary rapidity. For the centered pairs we get the following shifts $L^2(y_a-2\pi c(r+2))$ and residues $L^2b_a$. The limits in the last row use independent Gauss-Legendre calculations of orders $32,64$.
$$\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{r=2}&\multicolumn{2}{c}{r=4}\\
 N&\text{shift}&\text{residue}&\text{shift}&\text{residue}\\[2pt]\hline\noalign{\vskip2pt}
 64&197.80407&0.5938184&610.20762&3.3179615\\
 128&198.07218&0.6026547&612.49296&3.4438754\\
 256&198.13953&0.6050012&613.07216&3.4776614\\
 512&198.15639&0.6056175&613.21746&3.4865088\\
 \infty&198.16201&0.6058356&613.26594&3.4896129
\end{array}$$

For $r=2$, $m=1$ and $d=0$ the correction $-0.0030573$ is $-1.25\%$ of the acoustic value $1/(3c^2)\simeq0.24414$. For $r=m=3$ the surviving pairs $(2,2),(3,0)$ are both off center. Their combined correction is $-0.00015844$ at $N=512$ against $-0.00015870$ in the limit.

At fixed $n,r,m$ the correction disappears as $g\to\infty$. Indeed the dressing equation gives $A_*,b\sim 2/g$, $Z_*\to1$ and $\alpha\to1$, so $u_2\sim8\pi/g$. The numerator is $O(g^{-2})$ and $\Delta_{xy}\ge\pi u_2 r^2$. At $v=-c$ the higher line has the same limiting frequency $\omega=4\pi cm$ for every $r$. Its contribution decays when the carrier increases after the large ring limit.

\begin{samepage}
\begin{cor}
At this sonic boost and fixed $m$, the difference between the undamped limit and the acoustic prediction is
$$-\frac{12b^2}{\pi u_3 m^2 r}+O_m(r^{-2})$$
for $m$ odd and $r$ even as $r\to\infty$, and is eventually zero for the other parities.
\end{cor}
\end{samepage}
\begin{proof}
For $s>m(m-1)$ the $2$ integer terms in the condition must vanish separately. This requires both $s,m$ odd. Then the only pair has both offsets $a_j=0$, so $\Delta_{xy}=\pi u_3 r^3/12+O_m(r^2)$. Substitution gives the formula.
\end{proof}

The ring thus distinguishes convergence at each fixed carrier from control of the error at large carrier. The calculation does not imply a pole in a transonic guide.

\subsection*{A cold reference}

The estimate $S(k)\le C|k|$ at small momentum is Onsager's inequality for the static structure factor. Wreszinski and da Silva \cite{Ons} proved such a bound for the impenetrable gas. We seek the exact coefficient at finite coupling with the size of the ring and the wavelength growing together.

Write $\Lambda_\ell$ for the generator of scaled time translations on fluctuation vectors, with the sign giving $\ell(E_a-E_0)$ in the ground state. Take $N=nL$ particles on a ring in the ground state at fixed $n,g>0$, with an allowed uniform boost tending to $v$. Periodize $f(x/\ell)$ for a Schwartz function $f$ on the line and write $N_\ell(f)$ for the centered density integral. Set $\widehat f(\xi)=\int e^{-i\xi X}f(X)\,dX$.

\begin{samepage}
\begin{prop}\label{coldstatic}
For momentum $k=2\pi r/L$ with $0<|k|\le k_0$ all rest excitation energies satisfy $E_a-E_0\ge c|k|-Ck^2$. The second moment of the particle count in any unit interval is bounded uniformly in $L$.
\end{prop}
\end{samepage}

\begin{proof}
Use the enumeration by Bethe states as in \cite{VII}. By reflection take $r>0$ and consider only energies $E_a-E_0\le ck$. Write the ordered Bethe numbers as $I_j^0+d_j$ with nondecreasing integer displacements summing to $r$. The gap estimate in the proof of Theorem 2.3 of \cite{VII} gives
$$S=\sum_{j=1}^{N-1}\min(j,N-j)(d_{j+1}-d_j)\le C L(E_a-E_0)\le C'r.$$
This is $\sum_j|d_j-d_*|$ for a middle entry $d_*$. Thus $|Nd_*-r|\le C'r$, forcing $d_*=0$ for small $k_0$. Every nonzero displacement is within $C'r$ places of an end.

Interpolate the displacements by $td_j$ for $0\le t\le1$. With $p$ the rapidities and $M$ the normalized Bethe Jacobian, $U=M^{-1}p$ differs from its ground value by $O(r/L)$ in supremum norm. Indeed $dp/dt=2\pi M^{-1}d/L$, the inverse has norm one and the change of $M$ in row sum norm is bounded by a constant times the change of $p$. At the moved places the ground value is $\pm c+O(r/L)$ by the ground quadrature in Proposition 1.3 and Theorem 7.1 of \cite{VII}, with the sign of the displacement. Therefore
$$L(E_a-E_0)=2\pi\int_0^1 d^\top U\,dt=2\pi c S+O(r^2/L),$$
giving the claim since $S\ge r$.

The Neumann energy of $m$ particles in an interval of length $a\le1$ is at least
$$\frac{c_0}a\big((1-a/2)m^2-m\big)$$
for some $c_0>0$ depending on $g$. If $ma\le4$, integrate the inequality
$|u(y)|^2\le2|u(x)|^2+2a\int|u'|^2$
in one particle coordinate $y$, taking $x$ to be another particle coordinate. Summation over ordered pairs gives $m(m-1)\le 4a\langle\sum_{i<j}\delta(x_i-x_j)\rangle+4a^2(m-1)\langle T\rangle$ for normalized states with kinetic energy $T$. If $ma>4$, split the interval in half with Neumann bracketing. The sum of the $2$ lower bounds is at least $c_0((1-a/4)m^2-2m)/a$, sufficient since $ma>4$. The subdivision terminates since particle counts never increase. Apply the bound at $a=1$ in each count sector. Translation invariance bounds the expected local energy by the ground energy per length, uniformly bounded by the constant trial function in the rest frame. This proves the count assertion.
\end{proof}

\subsection*{Many moves at the edges}

At fixed Fourier index the single moves exhaust the first moment by Theorem 2.1 of \cite{VII}. This can fail when $k=2\pi r/L$ tends to zero slowly. To recover the sound line we allow arbitrarily many additional moves. We give the summation argument first.

We use local notation for the counting problem. The box size $M$ is an integer, $D$ records the extra moves, and $P,H$ label the added particles and the holes, respectively. These letters have no connection with the earlier matrices and operators.

At each of $2$ ends take subsets $P,H$ of $\{1,\ldots,M\}$ of equal size, independently of the size at the other end. Call the resulting configuration $D$. An index $i$ costs $i$ in each of the $4$ sets. Write $d(D,D')$ for the total cost of the symmetric differences, and $B(D)=\sum_{i\in D}\sqrt{i/M}$, counting all occurrences. For real $t$ introduce
$$C_t(i,j)=\frac{\sin\pi t}{\pi(i+j-1)}
 \frac{\Gamma(i+t)\Gamma(j-t)}{\Gamma(i)\Gamma(j)},\qquad
 w_t(P,H)=(\det C_t[P,H])^2.$$
Use polynomial continuation at integers and weight one for empty sets. Use $w_{\bf t}(D)$ for the product with parameters $\mathbf t=(t_+,t_-)$.

\begin{samepage}
\begin{lem}\label{edgesum}
Let $M/L\to0$, $M\ge1$. Suppose $|\mathbf t(D)|=o(1)$ uniformly on $B(D)\le1$, with Lipschitz constant $C/L$ for $d$. Then
$$\liminf\sum_{B(D)\le1} M^{-|\mathbf t(D)|^2}w_{\mathbf t(D)}(D)\ge1.$$
In particular the parameters may depend on all occupied positions.
\end{lem}
\end{samepage}

\begin{proof}
At one end the sum $Z_M(t)$ over the box is $\det(1+C_t C_t^\top)$ by Cauchy-Binet. We claim
$$Z_M(t)\ge\prod_{j=1}^M(1+t^2/j)\ge M^{t^2}e^{-O(t^4)}.$$
Indeed the generating series over unrestricted finite sets, with exponent $\sum_{i\in P} i+\sum_{j\in H}(j-1)$, equals $(1-x)^{-t^2}$. This is the zero charge case of formula (3.14) of Kitanine, Kozlowski, Maillet, Slavnov and Terras \cite{KKMST}. They explain its relation to the $z$-measures on partitions and give an integer parameter proof in Appendix A. We include the short determinant argument to keep track of the cutoff. The further issue here is that the parameters in the sum vary from one configuration to the next.

Each coefficient is polynomial in $t$ by the gamma recurrence and reflection. At integer $t=a>0$ only $H\subset\{1,\ldots,a\}$ contributes. In $\{0,\ldots,a-1\}$ replace $a-j$ for $j\in H$ by $a+i-1$ for $i\in P$. The weight is the square of the new Vandermonde divided by the square of the old one. Indeed the Cauchy determinant supplies the mutual distances and the remaining factors are $(a+i-1)!/((i-1)!(a-j)!(j-1)!)$ per paired replacement before squaring. Sum the squared ratios with $x$ to the increase of the sum of indices. By Cauchy-Binet this is the limit as $u_i,v_i\to1$ of
$$\frac{\det[(1-xu_i v_j)^{-1}]_{i,j=1}^a}
 {x^{a(a-1)/2}\prod_{i<j}(u_j-u_i)(v_j-v_i)}
 =\prod_{i,j}(1-xu_i v_j)^{-1}.$$
Indeed expanding the alternants at one gives precisely the Vandermonde ratios. All terms through degree $M$ fit in the box. Summing these coefficients proves the claim.

Normalize the weights by the product of the $2$ box sums. We need an estimate uniform in $M$ for the marginal on positions $i\ge m$. For sufficiently small fixed $\rho>0$ its masses $p_{\bf t}(S)$ continue analytically to $|t_\pm|\le\rho$ and satisfy
$$\sum_S 2^{\# S}\sup_{|t_\pm|\le\rho/2}
 \left(|p_{\bf t}(S)|+|\nabla p_{\bf t}(S)|\right)
 \le C(M/m)^{1/4}.$$
For the masses themselves the sum over $S\ne\emptyset$ is at most $C\eta^2(M/m)^{1/4}$ on $|t_\pm|\le\eta\le\rho/2$.

To see this take the direct sum $A$ of the $2$ matrices with block rows $(0,C_t),(-C_t^\top,0)$. The weights are its principal minors, zero for unbalanced sets. Entrywise $|A|$ is bounded by the symmetric matrix $D_0$ obtained using the majorant
$$C\rho\,\frac{(i/j)^\rho+(j/i)^\rho}{i+j}$$
in both off diagonal blocks, by the gamma products. Its operator norm is $O(\rho)$ by the Schur test with weights $i^{-1/2}$, and the squared row norms are $O(\rho^2/i)$ by splitting at $j=i$. Thus $\det(1+A)\ne0$. The normalized mass of configurations containing a given subset is the corresponding principal minor of $A(1+A)^{-1}$, by expanding $\det(1+(1+Y)A)/\det(1+A)$ for diagonal variables $Y$. Its modulus is bounded by the permanent of the same submatrix of $D_1=\sum_{j\ge1}D_0^j$.

Restrict $D_1$ to the retained positions, obtaining $D_2$. Inclusion and exclusion, followed by expansion in permutation cycles, bounds the weighted sum of absolute masses by
$$\sum_S 3^{\#S}{\rm per}\,D_2[S,S]\le
 \exp\left(\sum_{j\ge1}\frac{3^j}{j}{\rm tr}\,D_2^j\right).$$
The exponential allows repeated vertices. Since $D_0$ has zero diagonal, $\operatorname{tr} D_2+\operatorname{tr} D_2^2\le C\rho^2(1+\log(M/m))$ by the row bounds. Higher traces are bounded in modulus by $\operatorname{tr}(D_2^2)\|D_2\|^{j-2}$. Choose $\rho$ small. Cauchy's formula on the $2$ circles gives the stated estimate with suprema and derivatives. Nonempty masses vanish to order at least $2$ at zero, giving the extra factor.

Extend each parameter to arbitrary subsets with the same coordinate Lipschitz bound by taking the infimum of its known values plus $Cd/L$ and clipping to the original range. Reveal the positions in successive blocks $m\le i<2m$ for decreasing powers of $2$, starting at the largest power at most $M$. For the revealed set $S$ sum
$$(1-B(S))_+\,p_{\mathbf t(S)}(S).$$
The initial sum before revealing any position is one. Within a block replace the parameter and the prefactor by their old values. Summation over the block then recovers the preceding sum exactly. The change of parameter costs at most $C(m/L)(M/m)^{1/4}$ by the derivative estimate since it is at most $2Cm\# S/L$ per set. The prefactor costs at most $C\eta^2\sqrt{m/M}(M/m)^{1/4}$ with $\eta=\sup |\mathbf t|$, by the nonempty estimate. Both series sum to $o(1)$. At the last step use positivity and the lower bound for $Z_M$.
\end{proof}

\subsection*{The density sum at growing index}

Take a primary move out of $h=N-s$, $0\le s<r$. For extra moves put $M=[Lk^3]$. Use $B(D)\le1$ if $M\ge1$ and only the empty configuration otherwise. On the right remove $N+1-j$ for $j\in H$ and insert $N+i$ for $i\in P$. Reflect these rules about $(N+1)/2$ on the left. Adjust the primary destination $a$ from $h+r$ by subtracting the net signed displacement of the extra moves, so the momentum is exactly $k$. The total absolute extra displacement is at most $M$ since $i/M\le\sqrt{i/M}$ for $i\le M$. For $D\ne\emptyset$ require $d_s=\min(s+1,r-s)\ge\delta r$ for fixed $0<\delta<1/2$. As $M/r=O(k^2)$ the primary hole and particle are then uniquely recognizable for small $k$.

\begin{samepage}
\begin{lem}\label{edgeshift}
Uniformly for these states as $k\downarrow0$, the rest energy difference is $ck+O(k^2)$. The squared integrated density matrix element is
$$b_{s,D}=Z_*^2\, N^{-|\mathbf t(D)|^2} w_{\mathbf t(D)}(D)\,
 \exp O_\delta\big(k(1+\log(r/d_s))\big),$$
where the parameters for fixed $s$ have Lipschitz constant $C/L$ for $d$ and satisfy
$$\mathbf t(D)=\frac{k}{2\pi Z_*}(A_*,-b)+O(k^2).$$
For $D=\emptyset$ the error constant is independent of $\delta$ and the estimate holds for every $0\le s<r$, including both endpoints. The exact parameters must be retained in the power of $N$.
\end{lem}
\end{samepage}

\begin{proof}
Use the ground and excited roots $\lambda_i,\mu_i$, paired at unchanged numbers and by the indicated moves elsewhere. Write $\Delta_i=\mu_i-\lambda_i$, $\theta(x)=2\arctan(x/g)$ and
$$\sigma(x)=\frac1{2\pi}\sum_i(\theta(x-\lambda_i)-\theta(x-\mu_i)),\qquad
 A_i=L+\sum_j\kappa_g(\lambda_i-\lambda_j).$$
The ground counting function $u$ has $u(\lambda_i)=i$ and $2\pi u'(x)=L+\sum_i\kappa_g(x-\lambda_i)$. The excited one is $u-\sigma$. Write
$$z_j=u((u-\sigma)^{-1}(j))=j+t_j,\qquad
 \mathbf t=(t_N,-t_1).$$
These are defined even at missing labels. The integrated Bethe Jacobian has positive inverse with row and column sums $1/L$, so $\sum|\Delta_i|\le k+4\pi M/L$. For $2$ configurations pair differing numbers at each end via the edge, including the change of primary destination. Their total distance is at most $C d(D,D')$. The same inverse bound gives the claimed Lipschitz estimate first for $\sigma$ and then for $\mathbf t$ by inversion.

We have $\sigma=O(k)$ on a fixed complex neighborhood of the root interval and $|\partial_j^m t_j|\le C_m k L^{-m}$ on the extended real index interval. By the ground quadrature in Proposition 1.3 of \cite{VII}, $A_i/L=Z(\lambda_i)+O(L^{-2})$. The primary shift is $k/Z_*+O(k^2)$ and the sum of absolute shifts at the extra moves is $O(M/L)$ by counting. At unchanged labels $\Delta_i=2\pi\sigma(\lambda_i)/A_i+O(k^2/L^2)$ by Taylor expansion. Thus for smooth $f$ with bounded first derivative,
$$\sum_i f(\lambda_i)\Delta_i=\frac{k}{Z_*}f(Q)+
 \int_{-Q}^Q f(x)\sigma(x)\,dx+O_f(k^2).$$
Indeed the omitted labels in the quadrature cost $O(k(1+M)/L)$. Apply this to $f(y)=\kappa_g(x-y)$ and expand the phases. Inverting the dressing equation gives
$$\sigma(x)=\frac{k}{2\pi Z_*}R(x,Q)+O(k^2)$$
also on a smaller complex neighborhood by substitution. This proves the parameter expansion, with $t_j$ bounded above and below by positive multiples of $k$ by positivity. Taking $f(x)=x$ gives the energy assertion since the dressed value of $x$ at $Q$ is $c Z_*$.

We detail the reduction of the density determinant, since estimates exponential in the number of moves would be insufficient. Write $G_\lambda,G_\mu$ for the Bethe Jacobians and put
$$P(x)=\prod_i\frac{x-\mu_i}{x-\lambda_i},\quad
 W(x)=(P(x-ig)P(x+ig))^{1/2},\quad D_*(x)=2W(x)\sin\pi\sigma(x).$$
Take the square root near one and put $V(x)=P(x-ig)$. On the real interval $V-\bar V=-iD_*$ by the phase formula. With $\mathcal B(x,y)=\kappa_g(x-y)-\kappa_g(\lambda_h-y)$ set
$$U_{ij}=\frac{{\rm Res}_{x=\lambda_i}P(x)}{D_*(\lambda_i)}\mathcal B(\lambda_i,\lambda_j).$$
The finite formula in the proof of Theorem 2.1 of \cite{VII}, with auxiliary root $\lambda_h$, gives the positive square root of $b_{s,D}$ as
$$\frac{Lk|\det(1+U)|\prod_{i\ne h}D_*(\lambda_i)}
 {\sqrt{\det G_\lambda\det G_\mu}}\,
 \prod_{i,j}\left|\frac{\lambda_i-\lambda_j+ig}{\mu_i-\mu_j+ig}\right|^{1/2}
 \left|\det\left[\frac1{\mu_i-\lambda_j}\right]\right|.$$
All mixed distances are nonzero since $0<t_j<1$.

For the numerator determinant take a fixed narrow contour enclosing the root interval where $D_*/k$ is bounded away from zero throughout the enclosed region, by the expansion of $\sigma$. In each variable of the principal minor expansion use the contour weight $(P-1)/D_*$ with differential $dx/(2\pi i)$. This gives exactly the residue sum since the analytic kernels have no poles there, and repeated roots give zero minors. On the contour
$$\frac{P(x)-1}{D_*(x)}
 =-\frac{1}{R(x,Q)}
 \left(\frac1{x-Q}+\int_{-Q}^Q\frac{R(y,Q)}{x-y}\,\frac{dy}{2\pi}\right)+O(k)$$
by the shift sum. The pole at $Q$ costs $O(k)$ since $\mathcal B(Q,y)=O(k)$. Cauchy's formula on the integral leaves the weight $-dy/(2\pi)$. Consequently
$$\det(1+U)=\det[\,\delta_{ij}-\mathcal B(\lambda_i,\lambda_j)/A_i\,]+O(k)
 =\frac{A_h}{L}\frac{\det G_\lambda}{\prod A_i}+O(k).$$
Indeed replacing one variable at a time by the limiting integral and then the ground quadrature costs at order $m$ at most $k m C^m m^{m/2}/m!$ by Hadamard's inequality and Cauchy estimates on nested contours. The last identity is the rank one formula of \cite{VII}, with the determinant bounded below there. The logarithms of the Gaudin determinants differ by $O(k)$ by the trace norm bound $CL\sum|\Delta_i|$ for their difference and the inverse bound $1/L$. The smooth double product times $\prod_{i\ne h} W(\lambda_i)$ has logarithm $O(k)$ by mixed differences of $\log|x+ig|$ costing $C(\sum|\Delta_i|)^2$ and omission of one row.

Let $I_0=\{1,\ldots,N\}$ and $I_1$ be the final labels. In the Cauchy determinant change to ground counting coordinates. This gives
$$\sqrt{b_{s,D}}=\frac{r Z_*}{t_h}\,e^{O(k)}\,\mathcal C(I_1),\qquad
 \mathcal C(I)=\prod_{i=1}^N\frac{\sin\pi t_i}{\pi}
 \left|\det\left[\frac1{z_j-i}\right]_{j\in I,\,i\in I_0}\right|.$$
Indeed the logarithm of the divided difference of $u^{-1}$ has first and mixed derivatives $O(1/L),O(1/L^2)$. In the Cauchy product the mixed differences cost $O(k^2)$ since $\sum |z_j-i|=O(Lk)$ in the chosen pairing. The $2$ half diagonal sums give $\prod A_i/(2\pi)^N$ up to $e^{O(k)}$. Also $t_i-\sigma(\lambda_i)=O(k^2/L)$ so changing all sines costs $O(k)$ in the logarithm.

For the unchanged set, retaining these same $t_i$, we claim
$$\log\mathcal C(I_0)=-\tfrac12(t_1^2+t_N^2)\log N+O(k^2).$$
After diagonal cancellation each pair $d=i-j>0$ contributes
$$\log\frac{1+(t_i-t_j)/d}{(1+t_i/d)(1-t_j/d)}
 =-\tfrac12\sum_{a=i,j}\log(1-t_a^2/d^2)
  +O\left(\frac{k^2}{L^2}+\frac{k^3}{Ld^2}\right).$$
Indeed with $x=t_i/d,y=t_j/d$ the error is $\log(1+x-y)-{\rm arctanh}\,x+{\rm arctanh}\,y$ and $|x-y|\le Ck/L$. The errors sum to $O(k^2)$. The full Euler products for $\sin(\pi t_i)/(\pi t_i)$ cancel the internal factors. The outside inverse square tails are $1/i+1/(N+1-i)$ up to summable errors. Freezing $t_i$ at the respective ends costs $O(k^2)$, proving the claim.

Finally let $P_0,H_0$ be all inserted and removed labels. The Cauchy formula gives $\mathcal C(I_1)/\mathcal C(I_0)$ exactly as
$$\left|\det\left[\frac1{z_x-z_y}\right]_{x\in P_0,y\in H_0}\right|
 \prod_{x\in P_0}\prod_{i\in I_0}\left|\frac{z_x-z_i}{z_x-i}\right|
 \prod_{y\in H_0}\left(t_y\prod_{i\in I_0\setminus\{y\}}
 \left|\frac{z_y-i}{z_y-z_i}\right|\right).$$
Replace differences $z_x-z_y$ by $x-y$ throughout, using the product formula for the determinant. Each logarithmic change is $O(k/L)$ so the determinant costs $O(k(1+M)/L)$ since $(\#H_0)^2\le C(1+M)$ by distinctness. In the other products pair each insertion with a removal. The sum over $i$ of $\log((z_x-z_i)/(x-i))$, extended at $i=x$, has derivative $O(k/L)$ in $x$ by the second derivative bound on $t$. Thus the total cost is $O(k)$ including the omitted diagonals.

The remaining products off the determinant at an insertion $x$ and removal $y$ are
$$\prod_i|1+t_x/(x-i)|^{-1},\qquad t_y\prod_{i\ne y}|1+t_y/(y-i)|.$$
For the primary move these give $t_h\exp O_\delta(k(1+\log(r/d_s)))$ together. Indeed their linear terms after extracting $t_h$ are
$$t_h(H_{h-1}-H_s)-t_a(H_{a-1}-H_{a-N-1}),\qquad H_j=\sum_{i=1}^j1/i,$$
with error $O(k^2)$. Use $|t_h-t_a|\le Ck^2$ and $k^2\log(N/r)=O(k)$. In the ordinary Cauchy determinant separating this pair contributes $r^{-1}e^{O_\delta(M/r)}$, since each extra pair of length $l$ changes the logarithm of the cross factors by $O_\delta(l/r)$. Separating the $2$ ends likewise costs $O(M/L)$.

For an extra position at depth $i$ counted from one, freeze its shift at the corresponding end. The error in the logarithm is at most
$$C\frac iL\left(1+k(1+\log(N/i))\right)$$
by the same harmonic differences and $|t'|\le Ck/L$, including the relative error in the hole factor. The sum is $O(k)$ by $B(D)\le1$, since $i\log(M/i)\le C\sqrt{iM}$. This is where control of the number of small moves matters. At the right end with $t=t_N$, the insertion and removal products for indices $i,j$ now give
$$\frac{\Gamma(i+t)}{\Gamma(i)}\frac{\Gamma(N+i)}{\Gamma(N+i+t)},\qquad
 \frac{\sin\pi t}{\pi}\frac{\Gamma(j-t)}{\Gamma(j)}
 \frac{\Gamma(N+1-j+t)}{\Gamma(N+1-j)}.$$
The far factors cancel up to logarithmic error $O(k(i+j)/N)$ by the gamma recurrence. Reflection gives the left factors in modulus with $t=-t_1$. Combining with the ordinary Cauchy determinants gives exactly $\sqrt{w_{\mathbf t}(D)}$ up to the stated errors. The primary factors cancel $r/t_h$, proving the lemma.
\end{proof}

The rectangular peak of nonlinear liquid theory is discussed by Imambekov, Schmidt and Glazman \cite{ISG}. We prove weak convergence to this peak from finite rings, leaving open the behavior in thinner windows at the edges.

\begin{samepage}
\begin{thm}\label{edgecold}
Let $k=2\pi r/L\downarrow0$ and $E$ denote the rest excitation energy. Under the probability weights $2E b_a/(nL k^2)$ we have $E/k\to c$ in probability. If $r\to\infty$, the law of $(E-ck)/k^2$ converges weakly to the uniform law on $[-1/(2m_*),1/(2m_*)]$. If $k^2\log N\to\tau\in[0,\infty]$, the fraction from single moves tends to
$$\exp\left(-\frac{A_*^2+b^2}{4\pi^2 Z_*^2}\tau\right).$$
In particular this fraction can tend to zero.
\end{thm}
\end{samepage}

\begin{proof}
The normalization is the first moment identity. Since $Z_*^2=\pi n/c$, each primary index has prefactor $(1+O(k))/r$ in these weights. For single moves the error factors in Lemma \ref{edgeshift} have mean tending to one by summing $(r/d_s)^{\pm Ck}$. The expansion of $\mathbf t$ gives the displayed fraction, including the case $\tau=\infty$ by its uniform lower bound.

For bounded $r$ the single moves suffice. Let $r\to\infty$. For each $d_s\ge\delta r$ the selected states have mass at least $(1-o(1))/r$ uniformly. Indeed if $M=0$ then $k^2\log N=o(1)$. Otherwise replace $N$ by $M$ in the power at relative cost $o(1)$ since $k^2\log(N/M)\to0$, and apply Lemma \ref{edgesum}.

The extra moves and adjustment cost $O(M/L)=O(k^3)$ in energy by the inverse Jacobian bound. For the primary move alone interpolate its displacement by $tr$. The moving rapidity is
$$p_h(t)=Q+\big(tk-2\pi(s+1/2)/L\big)/Z_*+O(k^2)$$
by midpoint quadrature and counting. The energy derivative is $k(M_t^{-1}p(t))_h$ for normalized Jacobian $M_t$. As in Proposition \ref{coldstatic}, the velocity here is $U(p_h(t))+O(k^2)$, with $U$ the dressed function $x$ divided by $Z$. Indeed substituting $U$ in the system costs $O(L^{-2}+k/L)$ by ground quadrature and total absolute rapidity change $O(k)$, with the evaluation point free. Since $U(Q)=c$ and $U'(Q)/Z_*=1/m_*$ by \cite{VII}, integration gives
$$\frac{E-ck}{k^2}=\frac1{m_*}\left(\frac12-\frac{s+1/2}{r}\right)+O(k).$$
The selected states are distinct. Their uniform lower masses give the uniform law by midpoint sums and $\delta\downarrow0$, since total mass is one.
\end{proof}

\subsection*{Who carries the sound line?}

De Nardis and Panfil \cite{DNP} treat particle-hole excitations directly in the thermodynamic limit. Their earlier calculation \cite{DNPstatic} gives the static small momentum coefficient in the ground state. At the end of their Section 7 they distinguish this agreement from saturation of the ground state correlation by one pair. This distinction can be seen quantitatively in Theorem \ref{edgecold}. On the ring a single move means that exactly one Bethe number changes. Even an extra move of negligible energy places the final state outside this class. Thus the sound line can have the expected coefficient and width while almost all its weight is in states with more than one move.

At $n=1$, $g=1.7254$ the decay coefficient is $0.02818$ and $1/(2m_*)\simeq0.23873$. As a check on the edge factors, take $s=[r/2]$, with extra indices $(i,j)=(2,1)$ on the right and $(1,3)$ on the left. For $(N,r)=(128,23),(256,32),(512,45),(1024,64)$ the exact weight divided by the prediction of Lemma \ref{edgeshift} without its error factor is $0.713,0.785,0.855,0.893$ by \texttt{edges.py}. At the last size interchanging the left indices gives a ratio of the original to the interchanged weights of $1.138$, compared with $1.130$ predicted. This tests individual transitions.

To test the sum, keep $k=\pi/4$ fixed and put $r=N/8$. Let $F_N$ be the fraction of the first moment in all $r$ single moves and put $C=(A_*^2+b^2)/(4\pi^2 Z_*^2)$. The program \texttt{decay.py} gives
$$\begin{array}{c|rrrr}
 N&128&256&512&1024\\[2pt]\hline\noalign{\vskip2pt}
 F_N&0.983276&0.975129&0.965810&0.955771\\
 \log(F_{N/2}/F_N)/(C k^2\log 2)& &0.691&0.797&0.867
\end{array}$$
The normalized slopes move towards one. At fixed $k$ the higher terms in the shifts still enter the exponent, so the last row is a numerical comparison with the leading small momentum coefficient.

For a sense of scale take $10^4$ atoms on a uniform ring with the local density $n_h=2.219$ per micrometer and $W=100$ micrometers per unit of $X$. The scaled carrier $16$ corresponds in density units to $k=16/(W n_h)\simeq0.0721$. The logarithmic term alone gives $1-\exp(-C k^2\log N)\simeq0.00135$. The other finite momentum corrections are uncontrolled at this precision. This is a ring comparison, and $N$ here counts all atoms on the ring, independently of the flux through a tube.

\subsection*{The macroscopic fluctuation limit}

Return to scaled time in units of $\ell$. Write $J_\ell$ for the centered current with the same periodization as the density.

\begin{samepage}
\begin{cor}\label{coldlimit}
For the rings of Proposition \ref{coldstatic}, as $\ell,L/\ell\to\infty$ at arbitrary relative rates, $Q_\ell(f')\to0$ and
$$\begin{aligned}
 &\lim\|m(\Lambda_\ell)(N_\ell(f)+J_\ell(h))\|^2\\
 &=\frac n{2c}\int|\xi|\,|m(v\xi+c|\xi|)|^2
 |\widehat f(\xi)+(v+c\,{\rm sign}\,\xi)\widehat h(\xi)|^2\,\frac{d\xi}{2\pi}
\end{aligned}$$
for Schwartz tests and any bounded continuous $m$. The estimate also applies with the thermodynamic limit taken first when the inner limits exist.
\end{cor}
\end{samepage}

\begin{proof}
Put $u=E/|k|$ for either momentum sign. By reflection, the gap and Theorem \ref{edgecold}, $\sum b_a\sim nL|k|/(2c)$. Lemma 6.2 of \cite{VII} gives $\sum E^3 b_a\le CLk^4(1+k^2)$, so $\sum u^2 b_a\le CL|k|(1+|k|)$ by Cauchy-Schwarz. Off any neighborhood of $c$ the latter sum is $o(L|k|)$ as $k\to0$ by the same argument with the restricted first moment. By conservation the current and excess stress multipliers on density at boost $v_L$ are $v_L+u\,{\rm sign}\,k$ and $u^2-c^2$, respectively. For $\xi=\ell k$ one has
$$\frac{\xi^2(u^2-c^2)^2}{(1+\ell|E+v_L k|)^2}\le C(\xi^2+u^2)$$
by splitting at $u=2(1+|v_L|)$. Thus the weighted stress vanishes after summation (also for subtraction at $v$ by the current and density bounds), and the density and current give the stated Riemann integral. Use Fourier coefficients $(\ell/L)\widehat f(\xi)$ and momentum orthogonality. The mode estimates are uniform on compact $\xi$ sets away from zero by the sequential limits, and the small momentum bounds give an integrable majorant after multiplication by the rapidly decreasing test factors. For $|k|\ge k_0$ use the global second moment bound for $u$ and the count bound of Proposition \ref{coldstatic} for the density tails of $f,f',h$. Indeed after smooth cutoff away from $k=0$ the remaining tests in scaled coordinates have all Schwartz seminorms $O_j(\ell^{-j})$ for every $j$. Summing their suprema over physical unit intervals on the covering line costs only $O(\ell)$ times a fixed weighted supremum norm. The centered current at zero momentum vanishes.
\end{proof}

Consider in particular the order of limits with the thermodynamic limit first. For fixed $\ell$, a nonzero scaled momentum $\xi$ corresponds to $k$ tending to $|\xi|/\ell$ as $L\to\infty$, with Fourier index growing proportionally to $L$. Thus $k^2\log N\to\infty$. There is a small point here, since Theorem \ref{edgecold} itself assumes $k\to0$. For $0<k\le k_0$ with $k_0$ sufficiently small, Lemma \ref{edgeshift} gives
$$F_N\le C_1 N^{-c_0 k^2}\frac1r\sum_{s=0}^{r-1}(r/d_s)^{C_2 k}
       \le C_3 N^{-c_0 k^2}$$
with $c_0>0$, by the lower bound on $|\mathbf t|$ and $C_2 k_0<1$. For each fixed $\xi\ne0$, once $\ell$ is large enough, the inner limit therefore loses every single move in the sum. This is why the summation over extra moves is needed even for the ordinary thermodynamic order of the acoustic limit.

Polarization gives the uniform response at positive damping. Even at resolution $k^2$, for $r\to\infty$, $k\downarrow0$, $\operatorname{Im} z>0$ and zero boost,
$$\frac kL\sum_a b_a\left(\frac1{ck+k^2z-E}-\frac1{ck+k^2z+E}\right)
 \longrightarrow\frac{nm_*}{2c}\int_{-1/(2m_*)}^{1/(2m_*)}\frac{ds}{z-s}.$$
Indeed $k/E$ is bounded and tends to $1/c$ in probability. This leaves real boundary values open.

\section{Testing the interior from the right}\label{sec:exterior}

Can one test the interior contribution with both probes in the subsonic gas? We give $2$ sufficient conditions. The first uses one density variance at the sonic point. The second uses a completeness property of the equal time fluctuations. In both cases the remaining compactness test can be made on an undriven density spectrum in a single exterior cell.

We work in the following equal time setting. Write
$$T_\ell(x)=N_\ell(x_1-vx_2/n)+J_\ell(x_2/n),\qquad x=(x_1,x_2)^t,$$
for centered fluctuation vectors. Assume convergence of their Gram matrices on smooth compact tests on the line to those of $T(x)$ in their closed complex span $\mathcal K$. Use scalar products linear in the first variable. Assume convergence of the density and current means to $n,nv$, the microscopic conservation laws, and
$$\|T(x)\|\le C\|x\|_{H^{1/2}},\qquad
 Q_\ell(f')\longrightarrow0\quad(f\in C_c^\infty(\mathbb R\setminus\{0\})).$$
Theorem \ref{removepositive} extends the stress conclusion across the crossing. These assumptions imply those of Theorem \ref{damped}. They do not specify the covariance of the outgoing waves.

Put
$$H=\begin{pmatrix}c^2/n&v\\ v&n\end{pmatrix},\qquad
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 D=-iR\partial_X,\qquad \mathcal G=iHD.$$
Use $S_t$ for the evolution of test columns by $\partial_t x=\mathcal G x$. In the coordinates
$$x=\left(\frac{a+b}{\sqrt2 q},\frac{q(a-b)}{\sqrt2}\right)^t,\qquad
 T(x)=T_+(a)+T_-(b)$$
the equations are
$$\partial_t a=w(a'-lb),\qquad \partial_t b=z(b'-la).$$
Write $T_{\pm,\ell}$ for the corresponding microscopic maps. The evolution preserves smooth compact tests for bounded times by integration along the $2$ smooth characteristic flows. The equal time commutator calculation of \cite{VII} gives
$$\langle T(y),T(x)\rangle-\langle T(\bar x),T(\bar y)\rangle
       =\langle Dy,x\rangle_{L^2}.$$
Indeed the density and current commutator supplies the cross terms and the current commutator cancels the velocity terms. In particular
$$\|T_\pm(a)\|^2-\|T_\pm(\bar a)\|^2
       =\pm\int\bar a(-i\partial_X)a.$$

For clarity we record the passage to the generator in this setting. On every fixed time interval
$$\|e^{it\Lambda_\ell}T_\ell(x)-T_\ell(S_t x)\|\longrightarrow0.$$
Differentiate $e^{-is\Lambda_\ell}T_\ell(S_sx)$ on bounded spectral intervals. Up to sign the integrand is $e^{-is\Lambda_\ell}B_\ell(((S_sx)_2/n)')$. Write the stress as $(1+|\Lambda_\ell|)$ times its weighted vector. Both this vector and its first time derivative tend uniformly to zero on bounded time intervals by uniform boundedness on smooth tests. For the factor $|\Lambda_\ell|$ integrate by parts in $s$ using the bounded sign operator as in \cite{VII}. The estimates permit removal of the spectral cutoff. Thus $U_t T(x)=T(S_t x)$ defines a strongly continuous unitary group on $\mathcal K$. Write $U_t=e^{it\Lambda}$ with spectral resolution $E$. Microscopic spectral measures for pairs of fixed vectors converge weakly to the corresponding measures for $E$, by the convergence of time correlations and polarization.

\subsection*{One density variance}

For $a_d(X)=a(X/d)$ put
$$V_\pm(a)=\int_{\pm\xi>0}|\xi|\,|\widehat a(\xi)|^2\,\frac{d\xi}{2\pi},
 \qquad N(f)=T((f,0)^t),\qquad \varphi(X)=\frac1{1+iX}.$$
Tests in $H^{1/2}$ are understood by approximation after the macroscopic limit. Since the densities commute, the variance for $\varphi_d$ is the sum of those for its real and imaginary parts. The cold value follows from Corollary \ref{coldlimit} by approximation, since $\widehat\varphi(\xi)=2\pi e^\xi\mathbf1_{\xi<0}$ and $V_-(\varphi)=\pi/2$.

\begin{samepage}
\begin{thm}\label{sharpdensity}
The limits $Wa=\lim_{t\to\infty}U_{-t}T_+(a_{e^{-Gt}})$ exist in norm for $a\in H^{1/2}$. We have
$$\liminf_{d\downarrow0}\|N(\varphi_d)\|^2\ge\pi q_h^2/4.$$
Equality implies $\|Wa\|^2=V_+(a)$ for every $a$. If the variance tends to this value then also $\|T_-(a_d)\|^2\to V_-(a)$ and $\|N(a_d)\|^2\to q_h^2(V_+(a)+V_-(a))/2$.
\end{thm}
\end{samepage}

\begin{proof}
First take $a=A'$ with $A$ smooth of compact support. Put $d=e^{-Gt}$ and add a small fast component $b=d l A_d$. The error in the evolution is
$$(\partial_t-\mathcal G)(a_d,b)=
 ((GX-w)a_d'+wl b,\ \partial_t b-zd l'A_d).$$
Both entries and $b$ are $O(d)$ in $H^{1/2}$ by rescaling on the fixed support. Thus $U_{-t}(T_+(a_d)+T_-(b))$ has integrable norm derivative. Such derivatives $A'$ are dense in $H^{1/2}$ by cutting off low frequencies and approximating the primitive. Dilation by $d\le1$ is bounded there, so the limit exists with $\|Wa\|\le C\|a\|_{\dot H^{1/2}}$. Shifting $t$ gives $W(a_{e^{-Gs}})=U_s Wa$.

The $2$ compressed components are asymptotically orthogonal. For smooth compact $a$, $\|\Lambda T_+(a_d)\|=O(1)$ since $w(0)=0$. For $b=B'$ with $B$ smooth compact, the column $(0,d B_d/z)$ in branch coordinates has norm $O(d)$ in $H^{1/2}$ and its image under $\mathcal G$ is $(0,b_d)+O(d)$. Moving the generator across the scalar product gives $\langle T_+(a_d),T_-(b_d)\rangle=O(d)$. Convergence to zero extends by density to all pairs. We may freeze $q$ at zero by scaling and approximation. Hence the fast commutator gives
$$\frac2{q_h^2}\|N(\varphi_d)\|^2-\frac\pi2
 =\|W\varphi\|^2+\|T_-(\bar \varphi_d)\|^2+o(1).$$
Equality forces $W$ to vanish on $\varphi$ and its dilates. Their Fourier profiles $2\pi s e^{s\xi}$ on $\xi<0$, $s>0$, are total in $L^2(|\xi|\,d\xi)$ there by uniqueness of the Laplace transform. The slow commutator then gives $\|Wa\|^2=V_+(a)$ by splitting in Fourier space. For equality in the full limit the conjugate fast term tends to zero also for every fixed dilation. Approximation by finite linear combinations, using $\limsup_{d\downarrow0}\|T_-(a_d)\|\le C\|a\|_{\dot H^{1/2}}$, proves the fast assertion in the same way. Orthogonality gives the density limit.
\end{proof}

\subsection*{A pair of relations between fluctuation vectors}

Take a compact positive frequency interval $J$ and a closed interval $K$ inside its interior. On $J$ choose smooth calibrated drives $P_R,P_L,P_0$ with $L_i(P_j)=\delta_{ij}$. Use $2$ fixed bumps on each side so that $P_R,P_0$ are supported on the right and $P_L$ on the left. We can work locally in frequency, avoiding the finite exceptional sets of Section \ref{sec:drives}. In particular these drives are real analytic in frequency, with complex coefficients allowed. If $I$ extends into the right lead, the $2$ right bumps can be in a constant cell just before the detector.

Use the spectral resolution of the generator of scaled time translations. Write $X_\ell^+(F,H)$ for the centered vector of $N_\ell(F)+J_\ell(H)$ restricted to spectral values $\lambda\in J$. Write $X_\ell^-(F,H)$ for the conjugate of the corresponding vector for $\bar F,\bar H$ at $-\lambda$, in the conjugate Hilbert space with the frequency reflected onto $J$. Both maps are linear. Omit $H$ when zero. A coefficient depending on $\lambda$ acts by spectral multiplication. Smooth families of tests on $J$ are interpreted in the same way, by a smooth extension and a Fourier series as in Section \ref{sec:spectrum}.

\begin{samepage}
\begin{lem}\label{pairlemma}
Set $X_{\ell,j}^\pm=X_\ell^\pm(P_j)$ for $j=R,L,0$. For a smooth family of pairs $F,H$ of common compact support in $I$,
$$X_\ell^\pm(F,H)=\sum_i\left(L_i(F)+\int_I j_i H\right)X_{\ell,i}^\pm+o(1)$$
in norm, where $j_i$ is the current of the corresponding column of Section \ref{sec:drives}.
\end{lem}
\end{samepage}

\begin{proof}
For either sign the spectral equations give
$$X_\ell^\pm(\mathcal P_\lambda(b,f))=-B_\ell^\pm(f'),$$
with the same convention for the projected stress vector. Indeed the time derivative acts by $i\lambda$ also after reflection and conjugation. On $J$ the right side tends to zero in norm for fixed $f$. This holds for smooth frequency dependent tests as well. After a cutoff on a slightly larger interval the Fourier coefficients of the weighted stress vectors are bounded by $C/(1+m^2)$, by the uniform boundedness argument of Section \ref{sec:spectrum} and $2$ integrations by parts. Each fixed coefficient tends to zero. The weight can be removed on $J$.

The compact solution argument of Section \ref{sec:drives} works for a second component $H$. In the equations for $u_\pm$ one adds $qH$ to both right sides, since $b'=H-2vf'+i\lambda f$. The same endpoint count gives the $3$ obstructions displayed in the lemma. Subtract the corresponding combination of $(P_j,0)$ and apply the spectral equations to the compact solution. The calibrated density vectors stay bounded by the variance hypothesis.
\end{proof}

\subsection*{The limiting spectral matrix}

Omit $\ell$ on the projected vectors for the limiting evolution. Use $y'=1/w$ on each side with $y-G^{-1}\log|X|\to0$ and $u'=-1/z$, $u(0)=0$. Put
$$Z_R^\pm=X_R^\pm,\qquad Z_L^\pm=-X_L^\pm,\qquad
 Z_B^\pm=\beta_R X_R^\pm+\beta_0 X_0^\pm,$$
where $\beta_j$ is the constant value of $e^{-i\lambda u}U_-$ in the right lead for column $j$. Flux conservation gives $|\beta_0|\ge1$. Write $W_\pm$ for the Gram measures of these $3$ vectors, with the column index in the first entry of the scalar product.

\begin{samepage}
\begin{prop}\label{signed}
Under the equal time assumptions alone, both matrices have locally bounded densities on the positive band and
$$W_+-W_-=\frac{\lambda}{4\pi}\,{\rm diag}(1,-1,1)\,d\lambda.$$
The local density bound holds for every fixed test.
\end{prop}
\end{samepage}

\begin{proof}
Use $g\in C_c^\infty(\mathbb R)$ and consider the $3$ packets at large $t$. On either ray alone use the slow component $g(t+G^{-1}\log|X|)$, and in the right lead use the fast component $g(t-u)$. After applying $U_{-t}$ each has a strong limit $Y_j(g)$ by Theorem \ref{sharpdensity} and exact translation in the lead. They intertwine translation of $g$ with $U_s$. The limits have norm bounded by $C\|g\|_{H^1}$. Indeed on the ray use the homogeneous half derivative norm. Its squared difference integral, after the logarithmic change of variables, has kernel $G^2/(4\sinh^2(G(s-s')/2))$ on the same ray, and the other ray costs $C\|g\|_2^2$. Apply $\|g(\cdot+h)-g\|_2\le |h|\|g'\|_2$ near zero.

Lemma \ref{pairlemma} holds exactly for the limiting vectors by the generator identity. The branch coefficients are $\sqrt2 U_+/w,-\sqrt2 U_-/z$ by the formulas for $\rho,j$. Thus projection of $Y_j(g)$ on $J$, or of its conjugate ordering reflected to $J$, gives $\sqrt2\widehat g(\lambda) Z_j^\pm$ respectively. Indeed the common phase $e^{it\lambda}$ cancels, and on the rays $U_+=|X|^{-i\lambda/G}(C_j+O(|X|))$ with the sign from $1/w$ reversed on the left. The norm bound extends this formula to Schwartz $g$ and gives $W_\pm\le C_J I\,d\lambda$ by taking $\widehat g$ supported in the band. Lemma \ref{pairlemma} extends the bound to all tests by choosing the calibration locally.

For the difference apply the equal time commutator to the packets before passing to the limit. The supports are disjoint between packets, and on the diagonal the result is $\pm\int\bar g(-i\partial_s)g\,ds$ with signs $+,-,+$ by orientation. Take $\widehat g$ supported inside $J$ by approximation. The corresponding limiting vectors are spectrally localized there by translation intertwining, as follows also by convolution in time. Plancherel and the factor $2$ in the squared projections give the identity.
\end{proof}

Set $D_\varphi=2q_h^{-2}\liminf_{d\downarrow0}\|N(\varphi_d)\|^2-\pi/2$. This excess controls both errors in the pairing of the slow waves.

\begin{samepage}
\begin{thm}\label{wardpair}
With $r(\lambda)=e^{-\pi\lambda/G}$ one has
$$\lim_\ell\big(\|X_{\ell,L}^+-rX_{\ell,R}^+\|^2+
 \|X_{\ell,R}^- -rX_{\ell,L}^-\|^2\big)\le C_J\|W\varphi\|^2\le C_J D_\varphi.$$
In particular both errors tend to zero when $W\varphi=0$.
\end{thm}
\end{samepage}

\begin{proof}
Choose $b>1$ with $(\max J)\log b<2\pi G$ and take $a=\varphi-\varphi(b\,\cdot)$. Then $\|Wa\|\le2\|W\varphi\|$. On the rays $g_{R,L}(s)=a(\pm e^{Gs})$ are Schwartz with $g_L=\bar g_R$. The beta integral gives
$$\widehat g_{R,L}(\lambda)=\frac{\pi(1-b^{i\lambda/G})e^{\mp\pi\lambda/(2G)}}
 {G\sin(-i\pi\lambda/G)}.$$
Indeed substitute $x=e^{Gs}$ and integrate $x^{z-1}/(1\pm ix)$ first for $0<{\rm Re}\,z<1$, then continue the difference to $z=-i\lambda/G$. Thus $\widehat g_R=r\widehat g_L$ and $|\widehat g_L|$ is bounded below on $J$. By the proof of Proposition \ref{signed} the projections of $Wa$ onto $J,-J$, conjugating the latter, are
$$\sqrt2\widehat g_L(r X_R^+-X_L^+),\qquad
 \sqrt2\widehat g_L(X_R^- -r X_L^-).$$
Approximation in the logarithmic variable is justified by the same $H^1$ estimate on the rays. The squared norms in the statement converge to their limiting counterparts by weak convergence and absence of endpoint atoms. Take $C_J=2/\min_J|\widehat g_L|^2$ and apply the variance identity of Theorem \ref{sharpdensity}.
\end{proof}

Assume now $W\varphi=0$, or just vanishing of the $2$ errors. The bound $\|Wa\|^2\le C V_+(a)$ on smooth tests compactly supported off zero also gives this vanishing. Indeed it applies by approximation to the difference above, with $V_+(a)=0$. In the original $X$ coordinates the limiting $R,L$ blocks are the outer products of $(1,r)$ and $(r,1)$ with themselves, respectively, times $\lambda\,d\lambda/(4\pi(1-r^2))$ by the signed matrix. Cross terms with $Z_B$ vanish in both orderings since they agree between orderings and the $2$ directions are independent.

\subsection*{A single exterior spectrum}

Let $\gamma_{\ell,j}^\pm$ be the spectral pairing of $X_{\ell,j}^\pm$ with $X_\ell^\pm(\bar h_\lambda)$ on $J$, in this order. The commutator uses the difference of the $2$ measures. Form
$$\Delta_\ell=r\gamma_{\ell,R}^+-r^{-1}\gamma_{\ell,R}^-.$$
Theorem \ref{wardpair} and spectral Cauchy-Schwarz give
$$\|\gamma_{\ell,L}^+-\gamma_{\ell,L}^- -\Delta_\ell\|_{\rm TV}\longrightarrow0.$$
Indeed the total variation of a spectral pairing is at most the product of the vector norms. For the detector the bound follows by the series of Proposition \ref{specdetector}.

Write $\mathcal C\Delta(\omega)=\int_J(\omega+i0-\lambda)^{-1}\,d\Delta(\lambda)$ and $A_{\ell,j}(\omega)=\mathcal A_\ell(P_j(\omega))$. In all real readings both tests are held at $\omega$ when taking the boundary value.

\begin{samepage}
\begin{prop}
On $K$ there are uniformly bounded equicontinuous functions $e_\ell$ such that
$$A_{\ell,L}=\mathcal C\Delta_\ell+e_\ell+o(1)$$
in measure. Thus relative compactness in measure of either family is equivalent to that of the other.
\end{prop}
\end{samepage}

\begin{proof}
Expand the commutator measure with both tests depending on $\omega$ as a Fourier series in that parameter as in Lemma \ref{specband}, using a cutoff equal to one on $J$. In this case $4$ derivatives are bounded in total variation by the density variance bounds, giving $\sum_m(1+m^2)\|\sigma_m\|_{\rm TV}\le C$. On $J$ the substitution of $\lambda$ for $\omega$ gives precisely $\gamma_{\ell,L}^+-\gamma_{\ell,L}^-$. The difference at the boundary uses the divided differences of the exponentials, with first derivatives bounded by $C m^2$. The values at atoms on the diagonal can be ignored almost everywhere. The part outside $J$ has the same equicontinuity by separation from $K$. Finally the small total variation error gives $o(1)$ in measure by the weak type estimate of Section \ref{sec:spectrum}.
\end{proof}

For instance $L^1(J)$ compactness of the densities of $\Delta_\ell$ up to vanishing total variation suffices. Theorem \ref{damped} identifies the damped readings on both sides.

\begin{samepage}
\begin{thm}\label{wardratio}
Keep the equal time assumptions of this section and $W\varphi=0$. Suppose $\mathcal C\Delta_\ell$ is relatively compact in measure on $K$. Then $A_{\ell,L}\to0$ in measure, and for every $\delta>0$,
$$\lim_{k\to\infty}\limsup_{\ell\to\infty}
 \left|\left\{\omega\in K:
 \left|\frac{\mathcal A_\ell(F_-)}{\mathcal A_\ell(F_+)}
          -e^{-\pi\omega/G}\right|>\delta\right\}\right|=0.$$
Zeros of the denominator may be counted as exceptions. If in addition $A_{\ell,0}$ is relatively compact in measure, the fixed profile ratio conclusion of Section \ref{sec:band} holds.
\end{thm}
\end{samepage}

\begin{proof}
The preceding proposition gives compactness of $A_{\ell,L}$. Its limit in measure must be zero by the damped limit and analytic identification. To see the latter for calibrated drives, cover $K$ by finitely many smaller intervals where the calibration coefficients extend analytically and boundedly to upper half disks. Multiply the bounded analytic denominators of Lemma \ref{specanalytic} for the fixed bumps. The calibrated numerator after multiplication is still bounded, and the denominator stays bounded below at interior points. The proof of that lemma applies unchanged.

The same argument and the logarithmic lower bound of Section \ref{sec:band} show that $1/A_{\ell,R}$ is bounded in measure. Indeed the damped analytic continuation of the calibrated reading tends to the analytic continuation of $-i\omega/(2\beta)$ near the real interval. Choose a point of nonvanishing in each half disk. Also $A_{\ell,0}$ is bounded in measure by the weak type estimate. 

At each fixed $k$ use Section \ref{sec:drives} and Corollary \ref{specfamily} to get
$$\mathcal A_\ell(F_\pm)=A_{\ell,R}L_R(F_\pm)+A_{\ell,0}L_0(F_\pm)+o(1)$$
in measure. The omitted $L_L$ term tends to zero at fixed $k$. On $K$ the regular terms $L_0(F_\pm)$ tend uniformly to zero as $k$ increases, while $|L_R(F_+)|$ stays bounded below and $L_R(F_-)/L_R(F_+)\to e^{-\pi\omega/G}$ uniformly. The bounds just obtained give the asserted order of limits. With the additional compactness, analytic identification gives $A_{\ell,0}\to0$ since $L_R(P_0)=0$. This removes the regular term already at fixed profiles.
\end{proof}

The estimate allows failure of a fixed carrier limit. The regularity of the exterior spectrum remains a hypothesis on the scattering state.

\subsection*{A pair of undriven density tests}

We can dispense with a mixed measurement involving the detector. For the $2$ fixed real right bumps $G_1,G_2$ form the positive matrix measure
$$M_{\ell,ij}(S)=\langle\mathbf1_S(\Lambda_\ell)N_\ell(G_j),N_\ell(G_i)\rangle,\qquad
 i,j=1,2,$$
with the vectors centered. Use $M_\ell^+$ on $J$ and $M_\ell^-(S)=\overline{M_\ell(-S)}$ there. Polarization uses just the $4$ tests $G_1,G_2,G_1+G_2,G_1+iG_2$.

\begin{samepage}
\begin{cor}\label{twocell}
Keep the assumptions of Theorem \ref{wardratio} except the compactness of $\mathcal C\Delta_\ell$. If the boundary Cauchy transforms of the entries of $M_\ell^\pm$ restricted to $J$ are relatively compact in measure on $K$, then $\mathcal A_\ell(F)\to\mathcal A_E(F)$ in measure on $K$ for every fixed $F\in C_c^\infty(I)$.
\end{cor}
\end{samepage}

\begin{proof}
Lemma \ref{pairlemma} applies on the larger interval, since its identities are for vectors before taking the detector commutator. The column of coefficients of $\bar h_\lambda$ in the basis $G_1,G_2$ is determined by $L_R,L_0$, as $L_L(\bar h_\lambda)=0$. Write this column as $u$ and the corresponding ones for $P_R,P_0$ as $v_R,v_0$. Thus for $j=R,0$,
$$d\gamma_{\ell,j}^\pm=u^*dM_\ell^\pm v_j+o(1)$$
in total variation. All coefficients are smooth on $J$. Multiplying a measure by any such coefficient and taking its Cauchy transform is equivalent, up to a bounded equicontinuous remainder, to multiplying its transform by the coefficient at the reading frequency. This follows by the divided difference estimate above. Thus $\mathcal C\Delta_\ell$ and $\mathcal C(\gamma_{\ell,j}^+-\gamma_{\ell,j}^-)$ for $j=R,0$ are relatively compact in measure. Applying the same argument for the change from spectral to reading frequency gives compactness of $A_{\ell,R},A_{\ell,0}$. Analytic identification gives the acoustic limit for these $2$ readings, and Theorem \ref{wardratio} gives zero for $A_{\ell,L}$. The formula of Section \ref{sec:drives} finishes the proof.
\end{proof}

For the large carrier estimate alone only one combination of the entries is required. Namely, one can test the Cauchy transform of the single measure
$$u^*(r\,dM_\ell^+-r^{-1}dM_\ell^-)v_R.$$
The coefficients here can be computed from the target profile before making any spectral measurement.

\subsection*{One frequency in the band}

We give a version of the interior test for prescribed $\omega$ in the interior of $J$. A small total variation error alone would be insufficient. Define the residual measure on $J$ by
$$\Xi_\ell=\gamma_{\ell,L}^+-\gamma_{\ell,L}^- -\Delta_\ell,\qquad
 \varepsilon_\ell=\|\Xi_\ell\|_{\rm TV}.$$
Under $W\varphi=0$, Theorem \ref{wardpair} gives $\varepsilon_\ell\to0$. By Proposition \ref{signed} and weak convergence, the detector mass $\mu_{\ell,h_\omega}([\omega-d,\omega+d])$ of Section \ref{sec:interior} is $O(d)$ in upper limit as $\ell\to\infty$.

\begin{samepage}
\begin{prop}\label{onepoint}
Keep the equal time assumptions and $W\varphi=0$. On a fixed neighborhood of $\omega$ assume that $\Delta_\ell$ has uniformly bounded, uniformly H\"older continuous densities. Suppose the density of $\Xi_\ell$ there has H\"older cost $M_\ell$ relative to $\omega$ as in Proposition \ref{specpoint}, with $\varepsilon_\ell^\alpha M_\ell\to0$. Then $A_{\ell,L}(\omega)\to0$.
\end{prop}
\end{samepage}

\begin{proof}
On $J$ the measure of the commutator with detector and drive frozen at $\omega$ has the form
$$d\Delta_\ell(\lambda)+d\Xi_\ell(\lambda)+(\omega-\lambda)\,d\kappa_\ell(\lambda)$$
in differential notation. The last measure $\kappa_\ell$ is a sum of the $2$ orderings with one test replaced by a divided difference. Expand by first changing the detector, keeping the drive at $P_L(\lambda)$, and then changing the drive with detector $h_\omega$. All difference vectors have bounded norms on $J$ by the smooth series argument. On $[\omega-d,\omega+d]$ the first terms cost $O(\sqrt d)$ in limiting total variation by the local mass bound on $X_{\ell,L}^\pm$ and spectral Cauchy-Schwarz. The second terms cost at most $C\mu_{\ell,h_\omega}([\omega-d,\omega+d])^{1/2}$. Consequently the contribution of $\kappa_\ell$ changes by $o(1)$ as the damping decreases to zero after the upper limit in $\ell$. Indeed its multiplier is bounded by one and converges uniformly off any such interval.

The boundary contribution of $\Xi_\ell$ tends to zero by Proposition \ref{specpoint}, as does its integral at each fixed positive damping. For $\Delta_\ell$ subtract the central value on the small interval and apply the uniform H\"older estimate as in Section \ref{sec:spectrum}. The part outside $J$ is harmless by separation. The frozen reading at fixed damping tends to zero by propagation on the left. This proves the assertion.
\end{proof}

If in addition the real stress gradient tends to zero on fixed tests in $I$, $\liminf_\ell|A_{\ell,R}(\omega)|>0$ and $A_{\ell,0}(\omega)$ stays bounded, then
$$\lim_{k\to\infty}\limsup_{\ell\to\infty}
 \left|\frac{\mathcal A_\ell(F_-)}{\mathcal A_\ell(F_+)}
             -e^{-\pi\omega/G}\right|=0$$
provided the boundary conservation identity holds there. This follows directly by dividing the $3$ term formula by $A_{\ell,R}$ and using Section \ref{sec:phase}. The only interior spectral regularity in the proposition is on the residual. Its allowed H\"older cost can grow as $o(\varepsilon_\ell^{-\alpha})$.

For the actual iterated limit it suffices, in addition to the stress and interior conclusions, that the $2$ right bump readings converge to their real acoustic values. For example apply the density hypotheses of Corollary \ref{pointtest} just to these $2$ bumps and use the damped comparison. Then $A_{\ell,0}\to0$ and $A_{\ell,R}\to-i\omega/(2\beta)$, while the proposition supplies $A_{\ell,L}\to0$. This gives the acoustic limit at each fixed $k$ before taking the large carrier limit.

\subsection*{An alternative using completeness}

We give a second sufficient condition on the exterior pair $G_1,G_2$. Keep the equal time setting of this section but drop the condition $W\varphi=0$. Instead assume
$$\overline{\operatorname{span}_{\mathbb C}\{T((h,0)^t):h\in C_c^\infty(\mathbb R)\}}=\mathcal K.$$
In particular a current can be approximated in norm by complex density tests, possibly using both sides of the crossing. This is the completeness hypothesis on the limiting fluctuations of Section 11 of \cite{VII}. Purity of an individual microscopic state by itself supplies no such approximation.

\begin{samepage}
\begin{thm}\label{outsidecompact}
Under these hypotheses let $K$ be a compact positive frequency interval. Suppose $M_\ell$ is relatively compact in total variation on a neighborhood of $K\cup(-K)$. For every fixed smooth local drive $F$ the readings $\mathcal A_\ell(F)$ converge in measure on $K$ to $\mathcal A_E(F)$. In particular both interior readings in the ratio test of Section \ref{sec:band} tend to zero in measure.
\end{thm}
\end{samepage}

\begin{proof}
We first prove that the ranks of the spectral matrices $W_\pm$ in Proposition \ref{signed} are $2,1$ almost everywhere.

The closed real span of $T(x)$ for real columns contains the spectral space off zero, regarded as a real Hilbert space. Indeed the real density span $\mathcal L$ is orthogonal to $i\mathcal L$ for the real scalar product by commutativity, and the $2$ spaces exhaust $\mathcal K$ by completeness. A vector real orthogonal to every real column is therefore $iY$, with $Y=\lim_j T(h_j,0)$ for real $h_j$. By the commutator and the upper bound,
$$\|(h_j-h_k)'\|_{H^{-1/2}}\le C\|T(h_j-h_k,0)\|.$$
The derivatives tend to zero in distributions by the orthogonality against all $T(0,b)$, hence in $H^{-1/2}$. Above spatial frequency one this controls $h_j$ in $H^{1/2}$. Below frequency one it controls $\mathcal G(h_j,0)$ in $H^{1/2}$ after first cutting $h_j$ to low frequencies. Since $S_t$ is bounded on $H^{1/2}$ at bounded times, integration of the low frequency evolution gives $(S_t-1)(h_j,0)\to0$ in that norm. The boundedness follows by the $L^2$ and $H^1$ energy estimates for the $2$ scalar transport equations with smooth bounded coupling, then interpolation. Thus $U_tY=Y$, as required.

On a closed interval $J$ avoiding the exceptional points, take the pair
$$\mathcal V(x)=\big(E(J)T(x),\ \overline{E(-J)T(\bar x)}\big)$$
in $E(J)\mathcal K\oplus\overline{E(-J)\mathcal K}$. The bar on the last space denotes the conjugate Hilbert space. The pairs span densely by the real assertion, since the projections of a vector off zero on $J,-J$ can be prescribed independently. By Lemma \ref{pairlemma} in the limit, every pair is the same spectral combination in both entries of the $3$ calibrated pairs, hence also of the pairs in the $Z$ coordinates. Use a larger spatial interval to include any given compact test. Write $W_\pm$ now for the matrix densities.

By density of the span, approximate the first entries alone of the $3$ pairs, with second entries set to zero, by such spectral combinations. For their coefficient matrices $C_j$ this gives
$$W_+^{1/2}C_j\longrightarrow W_+^{1/2},\qquad
 W_-^{1/2}C_j\longrightarrow0$$
in squared integral norm and hence along a subsequence almost everywhere. Thus the row spaces intersect trivially. The ranks add to at most $3$. Proposition \ref{signed} forces rank at least $2$ in the positive ordering, already on the exterior pair since these generate $Z_R,Z_B$, and at least one in the negative ordering.

Work on a closed band $J$ in the stated neighborhood avoiding the exceptional points. Write $W_{\ell,\pm}$ for the microscopic measures defined like $W_\pm$. Their restrictions to $J$ converge weakly on every pair since the limiting measures have no endpoint atoms. On the first $2$ bumps this convergence is in total variation by the compactness assumption. It follows for every exterior density pair. Indeed exterior density tests have zero left functional, so Lemma \ref{pairlemma} involves only the first $2$ bumps there. The squared error of the resulting continuous spectral combination converges to zero microscopically by weak convergence. Apply spectral Cauchy-Schwarz for total variation.

Fix either sign, a general source $x$ and an exterior density detector $y$. In the limiting spectral space on $J$, let $p$ indicate the set where the first $2$ bumps span the space at that frequency. For the plus sign this holds almost everywhere. For the minus sign the exceptional set is where both bumps vanish, so in either case $py=y$ in this representation. Also $px$ can be approximated in norm by continuous spectral combinations of the $2$ bumps. To see this in matrix terms, use the orthogonal projection onto the span at each frequency, formed by regularizing the Gram matrix of the $2$ vectors with $\varepsilon$ times the identity and letting $\varepsilon\downarrow0$. Multiply by $p$, truncate the coefficients and use density of continuous functions for the finite trace measure.

Choose a continuous $0\le h\le1$ approximating $p$ for the sum of the $2$ scalar spectral measures of $x,y$. The norm errors of $hx$ against the chosen combination and of $(1-h)y$ against zero are arbitrarily small. By weak convergence the same holds in upper limit in the microscopic spaces. In the mixed measure move $1-h$ from the source to the detector. Spectral Cauchy-Schwarz now gives convergence in total variation on $J$ for the mixed measure from that on exterior pairs.

Subtract the limiting commutator measure. On $J$ the difference tends to zero in total variation, so the boundary Cauchy transforms converge in measure on interior intervals by the weak type estimate. Use a smooth cutoff and weak convergence for the separated part. For $h_\omega$ first take a finite Taylor polynomial in $\omega$ as in Proposition \ref{specdetector}. The tails tend uniformly to zero in the estimate of Lemma \ref{specband} by summability in smooth test norms and uniform boundedness of the density vectors. Thus the boundary readings converge in measure. Lemma \ref{specanalytic} identifies their limit as the acoustic one, by Theorem \ref{damped}. Remove arbitrarily small neighborhoods of the finite exceptional set to finish.
\end{proof}

\section{The rubidium tube}\label{sec:signal}

We return to the undriven density fluctuations. A stationary state with cold incident waves might seem to justify using a cold uniform gas far out on the left. At finite coupling there is an interval of frequencies in which this substitution would miss a strictly positive signal. The argument does not require the compactness of any real frequency reading.

\subsection*{An outgoing packet}

Use the equal time setting at the beginning of Section \ref{sec:exterior}, without assuming $W\varphi=0$ or completeness. In particular $N(f)=T_+(qf/\sqrt2)+T_-(qf/\sqrt2)$. The symbols $P_j,S_j$ in the following transfer matrices denote scalar coefficients.

On each open side take $y'=1/w$ with $y-G^{-1}\log|X|\to0$ at zero. Put $u'=-1/z$, $u(0)=0$ on the whole line. Let $\chi_R,\chi_L$ be smooth cutoffs supported in the corresponding constant leads and equal to one sufficiently far out. The only cold input is
$$\lim_{t\to+\infty}\|T_-(\chi_R g_0(t-u))\|=0$$
when $\widehat g_0$ is smooth of compact support in negative frequencies.

For real $\lambda$ transfer from zero separately to each lead by
$$p'=l e^{-i\lambda(y+u)}s,\qquad s'=l e^{i\lambda(y+u)}p.$$
Write the resulting matrices as
$$M_j(\lambda)=\begin{pmatrix}P_j&\bar S_j\\S_j&\bar P_j\end{pmatrix},
 \qquad |P_j|^2-|S_j|^2=1,\qquad j=L,R.$$
These identities follow by conjugation and conservation of $|p|^2-|s|^2$. The entries are analytic in a strip about the real axis by iteration, since $l$ has compact support and the singular phases grow at most as $C|X|^{-|{\rm Im}\,\lambda|/G}$ near zero.

\begin{samepage}
\begin{thm}
Let $\widehat f$ be smooth with support in a compact interval $J\subset(-\infty,0)$ so narrow that $w_LJ$ and $z_LJ$ are disjoint. Let $f_d(X)=\rho(X/d)f(X+d)$ with $\rho$ smooth of compact support on the negative axis and one near $-1$. Choose $0\le m\le1$ smooth, supported in $(0,\min z_LJ)$ and one on $w_LJ$. Put
$$\mathcal W(\lambda)=|S_L(\lambda)/P_R(\lambda)|^2.$$
Then
$$\liminf_{d\to\infty}\lim_{\ell\to\infty}\|m(\Lambda_\ell)N_\ell(f_d)\|^2\ge
 \frac{n_L}{2c_L}\int |\xi|\,\mathcal W(w_L\xi)|\widehat f(\xi)|^2\,\frac{d\xi}{2\pi}.$$
For the full variance replace $\mathcal W$ by $1+\mathcal W$. Both bounds strictly exceed the cold values at finite coupling for every nonzero such packet.
\end{thm}
\end{samepage}

\begin{proof}
The filtered cold limit is zero by Corollary \ref{coldlimit} since $v_L\xi+c_L|\xi|=z_L\xi$ on $J$. The cutoff error tends to zero in $H^{1/2}$.

Use the $Z$ coordinates of Proposition \ref{signed} on a band containing the support of $m$, working locally with calibrated drives. We can vary the bumps on finitely many subintervals to avoid exceptional frequencies. Coldness gives $Z_B^-=0$. Indeed the translated fast packet of that proposition for Schwartz $g_0$, cut off in the right lead, gives the same limiting map by approximation since the cutoff translates are bounded uniformly from $H^1$ to $H^{1/2}$. Apply the cold condition to conjugates of packets supported in positive Fourier frequencies. Thus $Z_B^+$ has squared spectral density $\lambda/(4\pi)$ and is orthogonal on every subinterval to both other positive coordinates by the signed matrix.

For the density columns of Section \ref{sec:drives} the transfer after removal of phases is $\bar M_j$, by conjugating the differential equations. In the $X$ coordinates the incoming fast coefficient and the left slow coefficient are therefore
$$Z_B^+=\bar S_R X_R^++P_R X_0^+,\qquad
 C_L^+=\bar P_L X_L^++S_L X_0^+
 =\frac{S_L}{P_R} Z_B^++\bar P_L X_L^+-\frac{S_L\bar S_R}{P_R} X_R^+.$$
In particular $C_L^+$ has squared spectral density at least $\lambda\mathcal W(\lambda)/(4\pi)$.

In the left lead $y=X/w_L+y_0$, $u=-X/z_L+u_0$. The density coefficient is $q_L(U_+/w_L-U_-/z_L)$. Integrating against $f_d$, the slow multiplier of $C_L^+$ is
$$\frac{q_L}{w_L}e^{i\lambda(d/w_L-y_0)}\widehat f(\lambda/w_L)+o(1)$$
uniformly on the band by the $L^1$ tail bound. The fast multiplier contains $\widehat f(\lambda/z_L)$ and hence vanishes on the filter support up to $o(1)$. This calculation uses the limiting version of Lemma \ref{pairlemma} on an interval containing both the bumps and the packet, for each fixed $d$. Weak spectral convergence gives the inner limit. Squaring, using the lower bound and changing variables gives the filtered assertion. A second disjoint smooth filter between zero and one, equal to one on $z_LJ$, keeps only the fast component. Its limiting squared norm is at least $q_L^2 V_-(f)/2$ by the fast commutator. Indeed for the test $T_-(f_d)$ all but $o(1)$ of its norm is retained. For bounded times the test translates freely by $z_Lt$ at large $d$, so Fourier inversion of the filter gives this assertion by the multiplier identity and the integrable time tail, using unitarity. Add the bounds by orthogonality.

Finally $S_L(0)=\sinh(\log(q_L/q_h))$. At fixed current $n_L<n(0)$ since $nc$ increases in $n$. Also $q$ increases strictly with $n$ since $0<nc_n/c<1$ at finite coupling by Theorem 8.4 of \cite{VII}. Thus $S_L$ has only isolated real zeros, proving strictness.
\end{proof}

The comparison concerns the undriven density variance. Even far from the barrier, substituting a cold uniform gas for the full outgoing gas in an interior test would miss an entire frequency window.

\subsection*{The partner spectrum}

Recati, Pavloff and Carusotto \cite{RPC} studied the partner mode of negative norm in Bogoliubov theory. Finazzi and Parentani \cite{FP} examined the effect of the velocity profile and dispersion on the spectrum. Assume also $W\varphi=0$ as in Theorem \ref{wardpair}. In particular equality in the lower limit of Theorem \ref{sharpdensity} suffices.

\begin{samepage}
\begin{cor}
The filtered variance in the theorem has a limit given by equality with $\mathcal W$ replaced by
$$\mathcal W_*(\lambda)=
 \left|\frac{S_L}{P_R}\right|^2+
 \frac{\left|\bar S_R S_L/P_R-r\bar P_L\right|^2}{1-r^2},
 \qquad r=e^{-\pi\lambda/G},\quad\lambda>0.$$
The second term includes the interference between the $2$ sides.
\end{cor}
\end{samepage}

\begin{proof}
By Theorem \ref{wardpair}, $X_L^+=rX_R^+$ and $X_R^+$ has squared spectral density $\lambda/(4\pi(1-r^2))$. Substitution in $C_L^+$ gives the equality by orthogonality to $Z_B^+$.
\end{proof}

For the tight rubidium tube take $g=1.7254$ and continue the profile to constant densities $n_L=0.8$, $n_R=1.2$ with $n(0)=1$. At zero frequency the transfers use only endpoint values, since $P_j(0)=\cosh(\log(q_j/q_h))$. The program \texttt{endpoints.py} uses dressing orders $48,80$. It gives $q_L,q_h,q_R$ equal to $0.881830,0.925100,0.962772$ respectively. Hence
$$\mathcal W(0)\simeq0.002293,\qquad
 \lim_{\lambda\downarrow0}\frac{\lambda}{G}\mathcal W_*(\lambda)
 =\frac{\cosh^2(\log(q_L/q_R))}{2\pi\cosh^2(\log(q_R/q_h))}\simeq0.160130.$$
The first number uses no short distance law. The second uses the covariance of packets meeting both sides.

At positive frequencies the shape of the guide matters. Take $n=1+0.2\tanh X$, $v=-c_h/n$ up to $|X|=10$, joining smoothly to the constant leads by $|X|=11$ as in \texttt{spectrum.py}. The last row gives the Planck factor for comparison.
$$\begin{array}{c|ccccc}
\lambda/G&0.1&0.25&0.5&1&2\\[2pt]\hline\noalign{\vskip2pt}
\mathcal W&0.0022645&0.0021252&0.0017239&0.0008861&0.0001596\\
\mathcal W_*&1.1543257&0.2671055&0.0475280&0.0028017&0.0001633\\
(e^{2\pi\lambda/G}-1)^{-1}&1.1435680&0.2624343&0.0451657&0.0018709&0.0000035
\end{array}$$
At $\lambda=G/2$ the lower bound accounts for only $3.6\%$ of the prediction with the short distance law. At $2G$ it accounts for $97.8\%$. Moving the transition to $13<|X|<14$ or refining the integration changes the entries by less than $10^{-9}$. Moving it to $2<|X|<3$ changes $\mathcal W_*(G/2)$ to $0.0475422$.

\subsection*{Calibration in a rubidium tube}

Take the proposed tight tube of \cite{VII,VI} with the density at the crossing as unit. Its transverse confinement is motivated by the trapped array of Fabbri, Fort, Modugno, Rosi and Inguscio \cite{Fab}. On $I=(-2,2)$ the same flowing tube has
$$g=1.7254,\qquad n=1+0.2\tanh X,\qquad v=-c_h/n,\qquad \omega=G/2.$$
Set $V=-v^2/2-\mu(n)$. We only use the profile on $I$. At each density we solve
$$Z(x)=1+\int_{-Q}^Q\frac{2g}{g^2+(x-y)^2}Z(y)\frac{dy}{2\pi},\qquad
 n=\int_{-Q}^Q Z(y)\frac{dy}{2\pi},\qquad c=\frac{\pi n}{Z(Q)^2}.$$
Writing $\alpha_h=(n\partial_nc/c)_h$ at fixed $g$, this gives
$$c_h=1.168485,\qquad \alpha_h=0.565748,\qquad G=0.2c_h(1+\alpha_h)=0.365911$$
to the indicated accuracy. Here $\alpha_h$ can be computed without numerical differentiation. For $R(x,-Q)$ solve the same integral equation as for $Z(x)$ with $1$ replaced by $2g/(g^2+(x+Q)^2)$. At the crossing $\alpha_h=1-2c_hR(Q,-Q)/\pi$ by \cite{VII}. We also differentiate the interpolated sound speed to check $G$.

For $|X|<1$ put $\chi(X)=\exp(-X^2/(1-X^2))$ and extend by zero. Center $3$ bumps of integral one at $a_1=0.35$, $a_2=1.5$, $a_3=-0.75$, with half width $\delta=0.2$. Thus
$$G_i(X)=\frac{\chi((X-a_i)/\delta)}{\delta\int\chi},\qquad M_{ji}=L_j(G_i),\qquad j=R,L,0.$$
The transposed matrix computed on the $2$ sides of the crossing is
$$M^t\simeq\begin{pmatrix}
 7.19474+4.22445i & 0 & 0.49490-0.03591i\\
 2.90421-1.51357i & 0 & 0.48548-0.02263i\\
 0 & -3.49274-0.57143i & 0.44978-0.06855i
 \end{pmatrix}.$$
Its singular values are $8.9814,3.5685,0.3885$. The condition number is $23.12$ and the absolute error in the $3$ readings is amplified by at most $2.58$ in Euclidean norm when applying the computed inverse. The drives $F_j=\sum_i(M^{-1})_{ij}G_i$ satisfy $L_s(F_j)=\delta_{sj}$. In this case
$$\begin{aligned}
 F_R&\simeq(0.08148-0.11154i)G_1+(-0.08022+0.11599i)G_2,\\
 F_L&\simeq(0.01389+0.11884i)G_1+(0.23783-0.19067i)G_2\\
    &\hspace{12mm}+(-0.27884+0.04562i)G_3,\\
 F_0&\simeq(-0.18225+0.91276i)G_1+(2.21726-0.84057i)G_2.
\end{aligned}$$
The phase of each coefficient specifies the phase of the drive at the corresponding bump. Only $F_L$ requires a potential on the left. The $2$ exterior bumps suffice to calibrate the regular and right singular terms. Their driven readings alone give no information on the coefficient of $L_L$ since $L_L(G_1)=L_L(G_2)=0$.

We compare $2$ possible local responses
$$\mathcal A_b=L_R+bL_L,\qquad b=0,\ u,\qquad
 u=\frac{2r}{1+r^2}\simeq0.398537,\qquad r=e^{-\pi/2}.$$
To check the calibration we compute $M$ by the density formula away from zero and the $3$ readings $\mathcal A_u(G_i)$ independently by integrating the current against $G_i'/(i\omega)$. Applying $(M^t)^{-1}$ recovers $(1,u,0)$ with maximum error below $10^{-11}$. This tests the local equations. Which combination occurs for a microscopic detector depends on the state and the boundary conditions.

Now drive across the crossing with $F_\pm=\chi e^{\pm ikX}$. Write
$$a_b(k)=\frac{\mathcal A_b(F_-)}{\mathcal A_b(F_+)},\qquad
 D_k=k\frac{r-a_0(k)}{r+a_0(k)}.$$
The even orders in the normalized amplitudes agree and the odd orders have opposite signs. Thus $D_k=D+O(k^{-2})$. Since $\chi'(0)=0$ the inferred value of $\alpha_h$ is
$$l_k=\frac{\operatorname{Re}D_k}{\nu}+\frac{\operatorname{Im}D_k}{\nu^2},\qquad
 \alpha_k=\frac{G-2c_hl_k}{G+2c_hl_k}.$$
Here are the results. The last row uses the sound law directly.
$$\begin{array}{c|rr|cc|r}
 k&\operatorname{Re}a_0&\operatorname{Re}a_u&|a_0|^2&|a_u|^2&\alpha_k\\[2pt]\hline\noalign{\vskip2pt}
 16&0.205574&-0.205018&0.04226696&0.04204951&-0.568055\\
 32&0.206421&-0.206913&0.04260985&0.04281312&0.537917\\
 64&0.207249&-0.207278&0.04295224&0.04296422&0.453330\\
128&0.207572&-0.207572&0.04308631&0.04308598&0.566927\\
256&0.207726&-0.207726&0.04314999&0.04314999&0.565813\\
512&0.207803&-0.207803&0.04318194&0.04318194&0.565755\\[2pt]\hline\noalign{\vskip2pt}
\infty&0.207880&-0.207880&0.04321392&0.04321392&0.565748
\end{array}$$
\par\medskip\noindent\begin{minipage}{\linewidth}
\centering
\definecolor{rbblue}{RGB}{14,72,129}
\definecolor{rbteal}{RGB}{0,112,106}
\definecolor{rbochre}{RGB}{167,75,10}
\begin{tikzpicture}[font=\footnotesize,>=stealth,line join=round,line cap=round,
  axis/.style={draw=black!70,line width=.45pt},guide/.style={draw=black!25,line width=.35pt}]
\begin{scope}[xshift=82pt,x=68pt,y=71pt]
\node[anchor=west,inner sep=0pt] at (-1.13,1.43) {\textbf{(a)}\quad $G_i(X)/\max G_i$};
\draw[guide,dashed] (-1.09,1) -- (-.15,1) (0,1) -- (1.80,1);
\draw[axis] (0,-.035) -- (0,1.12);
\node[left] at (0,1) {$1$};
\node[below] at (0,-.025) {$0$};
\foreach \a/\j/\col in {-.75/3/rbochre,.35/1/rbblue,1.5/2/rbteal}{
  \path[draw=\col,fill=\col!10,line width=1.2pt] plot[domain=-.97:.97,samples=65,variable=\s] ({\a+.2*\s},{exp(-\s*\s/(1-\s*\s))});
  \draw[axis] (\a,0) -- (\a,-.035);
  \node[below] at (\a,-.025) {$\pgfmathprintnumber{\a}$};
  \node[above,text=\col] at (\a,1.015) {$G_{\j}$};
}
\draw[axis,->] (-1.09,0) -- (1.88,0) node[right] {$X$};
\end{scope}
\begin{scope}[xshift=261pt,yshift=36.96pt,x=30.5pt,y=56pt]
\node[anchor=west,inner sep=0pt] at (-.93,1.15) {\textbf{(b)}\quad $\alpha_k$};
\draw[axis] (-.25,-.66) -- (-.25,.78);
\draw[axis,->] (-.25,-.66) -- (5.42,-.66) node[right] {$k$};
\foreach \a in {-.5,0,.5}{
  \draw[guide] (-.25,\a) -- (5.3,\a);
  \node[left] at (-.25,\a) {$\pgfmathprintnumber{\a}$};
}
\draw[rbochre,dashed,line width=.9pt] (-.25,.565748) -- (5.3,.565748);
\node[above,text=rbochre] at (3.85,.61) {$\alpha_h=0.565748$};
\foreach \i/\k/\a in {0/16/-.568055,1/32/.537917,2/64/.453330,3/128/.566927,4/256/.565813,5/512/.565755}{
  \coordinate (sample\i) at (\i,\a);
  \draw[axis] (\i,-.66) -- (\i,-.705);
  \node[below] at (\i,-.69) {$\k$};
}
\draw[rbblue,line width=1pt] (sample0) -- (sample1) -- (sample2) -- (sample3) -- (sample4) -- (sample5);
\foreach \i in {0,...,5}{\fill[rbblue] (sample\i) circle[radius=2pt];}
\end{scope}
\end{tikzpicture}
\par\smallskip Figure 1. The $3$ potentials before mixing and the sound exponent inferred from phase. In (b) the dashed line gives the value from the equation of state.
\end{minipage}\par\medskip

The phase already separates the $2$ responses at $k=16$, where the inverse estimate of $\alpha_h$ even has the wrong sign. At $k=512$ we find
$$D_{512}\simeq 0.0947495-0.0365187i,\qquad D\simeq 0.0947488-0.0365181i.$$
Using $a_u$ and $-r$ in place of $a_0$ and $r$ gives the same estimate of $\alpha_h$ to 6 decimals at $k=512$. The near equality of the power ratios concerns the reversal of a drive, without any assertion of equal absolute powers for the $2$ responses.

For a second check use the $2$ envelopes $\chi$ and $(1+X)\chi$ in the positive direction with the mixed response $\mathcal A_u$. We obtain
$$512\, T_+(512)\simeq 0.500074+0.000184i.$$
Here the derivative of the first power curve was evaluated by differentiating the integral. The result agrees with polarization using the moment drive $XF_+$ to within $10^{-10}$. This tests the phase reconstruction with a common gain. Estimating a derivative from noisy samples would introduce a separate error.

The program \texttt{calibrate.py} uses Gauss-Legendre quadrature of orders $48,80$ for the dressing and Chebyshev interpolation of degrees $14,18$ in $\tanh X$. We remove $|X|^{-i\nu}$ from the singular solution and start both columns with their linear expansions at distances $10^{-7},10^{-8}$. We integrate by an eighth order Runge-Kutta method with relative tolerances $10^{-12},10^{-13}$. For the oscillating drives we integrate the current, using panels of length $1/32$ and halving them towards zero down to $2^{-65}$. With orders $32,48$ on each panel, the $2$ runs differ by less than $10^{-10}$ in every entry of $M$, $M^{-1}$ and $L_j(F_\pm)$ at the tested wave numbers. This comparison checks numerical resolution and gives no error bound for the acoustic approximation.

What does the last line at finite $k$ cost in a tube? At $42$ kHz, Table 3 of~\cite{VI} gives a density of $2.219$ atoms per micrometer and a speed of $1.894$ mm/s at the crossing. With $W=100$ micrometers per unit of $X$, the drive has frequency $0.472$ Hz and about $8900$ atoms cross in one period. The wave number $k/W$ in units of $mc_h/\hbar$ is then $0.062$ at $k=16$ and $1.97$ at $k=512$. The latter lies outside the long wavelength regime. In fact, if $N_{\rm per}$ atoms cross per period, then
$$N_{\rm per}\frac{\hbar k}{mc_h W}=\frac{2\pi k}{\omega}$$
with $c_h$ in physical units and $\omega$ in the density units used here. Indeed the physical angular frequency is $\omega\hbar n_h/(mW)$ and the atom flux is $n_hc_h$. Requiring the wave number ratio to be at most $0.1$ at $k=512$ would therefore require about $176000$ atoms per period in one tube. This illustrates the cost of taking the limits in the prescribed order.

\section{The impenetrable gas}\label{sec:infinite}

We now specify the incoming state exactly. At $g=\infty$ the density observables are those of free fermions by the correspondence of Girardeau \cite{Girardeau}. Giovanazzi \cite{Giovanazzi} studied the undriven radiation. Tettamanti, Cacciatori and Parola \cite{Tettamanti} studied a quench with the same barrier up to scaling and an additive constant, and computed density correlations between the 2 sides. We use its known transmission probability for the driven experiment of Question~12.4~of~\cite{VI}, now with asymptotically constant ends. Put
$$\varepsilon=1/\ell,\qquad H=-\tfrac12\varepsilon^2\partial_X^2-\tfrac12\tanh^2 X.$$
Fill the states incident from the right for $-1/2<E<2$, leaving the left incident channel empty. Conservation of energy and reflection below the top give the classical occupied interval with edges $z=-\sqrt{4+\tanh^2 X}$ and $w=\tanh X$. Thus $G=1$, $c=\pi n$ and $l=0$.

For example, the incident particle in Figure 2 with energy $-0.32$ has $p^2=\tanh^2 X-0.64$. It returns to the right, filling part of the interval with positive momenta there. At energy $0.75$ the same particle would cross the top and continue to the left. The limiting orbit between these 2 behaviors takes infinite time to reach zero. The interval width gives the density and its midpoint gives the velocity,
$$n=\frac{w-z}{2\pi},\qquad v=\frac{w+z}2,\qquad nv=-\frac1\pi.$$
At the top the occupied interval is $[-2,0]$, so that $c=1$ and $v=-1$. To the left both edges are negative. To the right only the upper edge carries a signal back to the reservoir.

Fix $\omega>0$ and set $\delta=\varepsilon\omega$. Take smooth $F,h$ supported in $[-0.8,0.8]$ and $[3.6,6]$, respectively. These intervals include the source and detector of our numerical test.

\par\medskip\noindent\begin{minipage}{\linewidth}
\centering
\definecolor{rbblue}{RGB}{14,72,129}
\definecolor{rbteal}{RGB}{0,112,106}
\definecolor{rbochre}{RGB}{167,75,10}
\begin{tikzpicture}[x=50pt,y=45pt,font=\footnotesize,>=stealth,line join=round,line cap=round,
  edge/.style={draw=rbteal,line width=1.2pt},
  axis/.style={draw=black!70,line width=.45pt},
  orbit/.style={draw=#1,line width=.95pt},
  declare function={upper(\x)=tanh(\x); lower(\x)=-sqrt(4+upper(\x)^2);
   transmitted(\x)=-sqrt(1.5+upper(\x)^2); reflected(\x)=sqrt(max(0,upper(\x)^2-.64));}]
\fill[rbteal!10] plot[domain=-4:4,samples=101] (\x,{upper(\x)})
  -- plot[domain=4:-4,samples=101] (\x,{lower(\x)}) -- cycle;
\draw[axis,->] (-4.08,0) -- (4.2,0) node[right] {$X$};
\draw[axis,->] (0,-2.36) -- (0,1.32) node[above] {$p$};
\foreach \x in {-4,-2,2,4}{\draw[axis] (\x,.04) -- (\x,-.04) node[below] {$\x$};}
\foreach \p in {-1,1}{\draw[axis] (.035,\p) -- (-.035,\p) node[left] {$\p$};}
\draw[edge] plot[domain=-4:4,samples=101] (\x,{upper(\x)});
\draw[edge] plot[domain=-4:4,samples=101] (\x,{lower(\x)});
\node[above,text=rbteal] at (2.31,1.01) {$w=\tanh X$};
\node[below,text=rbteal] at (-2.32,-2.24) {$z=-\sqrt{4+\tanh^2 X}$};
\draw[axis] (.035,-2) -- (-.035,-2) node[below left] {$-2$};
\fill[rbteal] (0,0) circle[radius=2pt];
\node[above left] at (0,0) {$0$};
\draw[orbit=rbochre] plot[domain=0:1,samples=59,variable=\s] ({ln(3)+(4-ln(3))*\s^2},{reflected(ln(3)+(4-ln(3))*\s^2)});
\draw[orbit=rbochre] plot[domain=0:1,samples=59,variable=\s] ({ln(3)+(4-ln(3))*\s^2},{-reflected(ln(3)+(4-ln(3))*\s^2)});
\draw[orbit=rbochre,->] plot[domain=2.2:2.55,samples=6] (\x,{reflected(\x)});
\draw[orbit=rbochre,->] plot[domain=2.65:2.3,samples=6] (\x,{-reflected(\x)});
\node[text=rbochre] at (3.26,.295) {$E=-0.32$};
\draw[orbit=rbblue] plot[domain=-4:4,samples=101] (\x,{transmitted(\x)});
\foreach \xstart in {-2.15,2.65}{\draw[orbit=rbblue,->] plot[domain=\xstart:\xstart-.4,samples=7] (\x,{transmitted(\x)});}
\node[text=rbblue] at (-3.22,-1.28) {$E=0.75$};
\end{tikzpicture}
\par\smallskip Figure 2. The shaded region is occupied in the classical limit. Both trajectories enter from the right. The one at $E=-0.32$ turns back at $X=\log 3$.
\end{minipage}\par\medskip

\subsection*{The driven response at a prescribed frequency}

\begin{samepage}
\begin{thm}\label{tanh}
With zero damping taken at each $\varepsilon$, the density reading satisfies
$$\lim_{\ell\to\infty}\mathcal A_\ell(F)=
-\frac1{2\pi}\int_{3.6}^{6}\frac{h(X)(\sinh X)^{i\omega}}{\tanh X}\,dX
\int_0^{0.8} F'(Y)(\sinh Y)^{-i\omega}\,dY.$$
If the detector factor is nonzero, $\chi$ is real and smooth with the same support restriction as $F$, and $\chi(0)\ne0$, the iterated amplitude ratio for $F_\pm=\chi e^{\pm ikX}$ is $e^{-\pi\omega}$. In particular the power ratio tends to $e^{-2\pi\omega}$ at this prescribed frequency.
\end{thm}
\end{samepage}

\begin{proof}
Write $p=\sqrt{1+2E}$, and let $\phi_E$ be outgoing to the right with asymptotic $p^{-1/2}e^{ipX/\varepsilon}$. The wave incident from the right has the global representations
$$u_E=\bar\phi_E+R_E\phi_E=T_E\phi_E(-X),\qquad
 |T_E|^2+|R_E|^2=1.$$
Write $\tau_E=|T_E|^2$. With $\beta=\sqrt{\varepsilon^{-2}-1/4}$ for $\varepsilon<1$,
$$\tau_E=\frac{\sinh^2(\pi p/\varepsilon)}
{\sinh^2(\pi p/\varepsilon)+\cosh^2(\pi\beta)}.$$
Indeed after removing the outgoing exponential, $s=(1-\tanh X)/2$ gives the hypergeometric equation with parameters $a,b=1/2\pm i\beta$, $c=1-ip/\varepsilon$. The solution equal to one at $s=0$ has constant coefficient $\Gamma(c)\Gamma(c-a-b)/(\Gamma(c-a)\Gamma(c-b))$ at $s=1$, by the connection formula in Olver et al. \cite[15.10.21]{NIST}. This is $1/T_E$, by reflection. The formula follows by the gamma reflection identity.

Let $G_e^\pm=(e-H\pm i0)^{-1}$. On $X>Y$ the outgoing kernel is $(i\varepsilon)^{-1}\phi_e(X)u_e(Y)$ for $e>-1/2$, by the Wronskian at the right end. The incoming kernel is its conjugate. Substitution of the scattering representations gives
$$\frac{G_E^-(X,Y)-G_E^+(X,Y)}{2\pi i}
 =\frac{u_E(X)\overline{u_E(Y)}+u_E(-X)\overline{u_E(-Y)}}{2\pi\varepsilon}.$$
Thus by Stone's formula integrating the first channel over the occupied energies gives a positive contraction commuting with $H$. This defines the stationary quasifree state. All boundary values can be taken at fixed $\varepsilon$ under the energy integral
$$\mathcal A_\ell(F)=\int_{-1/2}^2\frac{dE}{2\pi}
\int\bar u_E\big(hG_{E+\delta}^+(Fu_E)+F G_{E-\delta}^-(hu_E)\big)\,dX.$$
The 2 orders of the density commutator integrated in scaled time give these resolvents with a factor $\varepsilon$ canceling that in the spectral normalization. To justify the boundary limit, remove the plane wave in the Volterra integral from infinity for the outgoing solution with unit amplitude. Its kernel is bounded by $C_\varepsilon |X-Y|\operatorname{sech}^2Y$ on the appropriate half line for $\operatorname{Im}p\ge0$. Thus the solutions extend continuously to $p=0$ by iteration. There the Wronskian cannot vanish, since a bounded solution of $-\varepsilon^2f''+\operatorname{sech}^2 X f=0$ has zero energy by integration by parts. The derivatives tend to zero by boundedness and integrability of the potential. At positive momentum use flux, and below threshold positivity. Thus the resolvent kernels on compact sets have locally bounded boundary limits including the threshold. On compact sets $u_E=O_\varepsilon(p^{1/2})$ near threshold by the transmission formula. Hence the local integral of $|u_E|^2$ is finite, and a compact smooth multiplier times the square root of the occupation is Hilbert-Schmidt. This justifies the traces at positive damping and then the boundary limit by dominated convergence.

\smallskip
\noindent{\em Low energies.} We first discard the occupied energies below $-0.42$. Uniformly for $-1/2<E<-0.40$ one has on the source
$$|u_E|\le C\sqrt p\,e^{-0.09/\varepsilon}.$$
In fact the derivative of $|\varepsilon u_E'|^2+(2E+\tanh^2 X)|u_E|^2$ is $(\tanh^2 X)'|u_E|^2$. Its limits at the $2$ ends lie between zero and $4p$, so on the allowed parts of the 2 half lines monotonicity gives $|\varepsilon u_E'|\le2\sqrt p$. It extends across the forbidden interval with an absolute constant, since for either real component $v$ a positive interior maximum of $|v'|$ would require $v=0$ there, giving a minimum. The turning points satisfy $|X|\ge\operatorname{arctanh}\sqrt{0.8}>1.4$. On $[-1.3,1.3]$ the equation $v''=\varepsilon^{-2}(-2E-\tanh^2X)v$ with coefficient bounded below by $0.05/\varepsilon^2$ gives $|v|\le C\sqrt p$ on $[-1.2,1.2]$. Indeed if $|v(X)|$ is large, move out from $X$ in the direction in which $|v|$ increases and integrate the equation for length $0.1$, using the derivative bound. On $[-1.2,1.2]$ we have $-2E-\tanh^2X>0.10$. Compare $\pm v$ with $C\sqrt p\cosh(0.3X/\varepsilon)/\cosh(0.36/\varepsilon)$ by the maximum principle.

At the detector the Volterra equation from the right gives
$$|\phi_E(X)|\le p^{-1/2}\sum_{j\ge0}\frac{(e^{-X}/\varepsilon)^{2j}}{(j!)^2}
\le p^{-1/2}e^{2e^{-X}/\varepsilon}.$$
Indeed iterate with majorant $4(Y-X)e^{-2Y}/\varepsilon^2$ for $Y>X$. The same bound with factor $2$ holds for $u_E$. When both energies exceed the threshold the factors $\sqrt p$ and $1/\sqrt p$ cancel at each energy. The net exponent for the kernel product is at most $(-0.18+4e^{-3.6})/\varepsilon<-0.07/\varepsilon$. If $E-\delta<-1/2$ use instead $H-(E-\delta)\ge\operatorname{sech}^2 X/2$, giving a uniform resolvent bound between compact supports by the quadratic form inequality. The single source decay then suffices since $0.09>2e^{-3.6}$. The same argument discards intervals of length $\delta$ adjoining $-0.42$.

\smallskip
\noindent{\em Allowed region.} We give the wave estimates used in the remaining range. Set $p_E(X)=\sqrt{2E+\tanh^2 X}$ wherever positive, and
$$S_E(X)=pX-\int_X^\infty(p_E(Y)-p)\,dY.$$
On the right $X\ge d$ where $0<d\le1$ and $|E|\le d^2/10$, write
$$\phi_E=p_E^{-1/2}e^{iS_E/\varepsilon}m_E,\qquad
 |m_E-1|+\varepsilon|\partial_{S_E}m_E|\le C\varepsilon d^{-2}$$
provided $\varepsilon/d^2\le1$. In fact $p_E^{1/2}\phi_E$ solves
$$f_{ss}+\varepsilon^{-2}f=L f,\qquad s=S_E,\qquad
 L=p_E''/(2p_E^3)-3(p_E')^2/(4p_E^4).$$
The integral of $|L|\,ds$ is $O(d^{-2})$ by $p_E\asymp X$ below one and exponential decay of the derivatives at infinity. Iterate the outgoing equation with kernel $\varepsilon\sin((y-s)/\varepsilon)$ for $y>s$ and differentiate once. On $X\ge3.6$ the same argument works uniformly for the entire energy range $[-0.43,2.1]$ with $O(\varepsilon)$ error. Here $m_E$ also has $2$ bounded derivatives. In fact $m_{E,s}$ is an integral of $e^{2i(y-s)/\varepsilon}L(y)m_E(y)$ up to sign, initially bounded by iteration. One integration by parts gives $m_{E,s}=O(\varepsilon)$ and the equation bounds the second derivative. Consequently, writing $\widetilde E=E+\delta$,
$$\int h\phi_{\widetilde E}\phi_E=O(\varepsilon^2),\qquad
 D_E=\int h\phi_{\widetilde E}\bar\phi_E=O(1).$$
The first estimate also holds for $2$ conjugate waves, by $2$ integrations by parts in the sum phase.

We need a crude bound on source products for $-0.43<E<2.1$. The estimate $|\varepsilon u_E'|\le C$ follows as above also in the absence of a forbidden interval. In the forbidden case follow each real component from zero towards its turning point in the direction of increasing modulus. If $|E|\ge\varepsilon$, integration over length $\sqrt{|E|}$ gives $|v(0)|\le C\varepsilon/|E|^{3/2}\le C/\sqrt{|E|}$. For $|E|\le\varepsilon$ apply the wave estimate at $d=4\sqrt\varepsilon$ and then the derivative bound to get $|u_E(0)|\le C/\sqrt\varepsilon$. Thus the energy expression at zero is bounded below uniformly. Integrating its derivative on each side gives $\int_{-1}^1 |X||u_E|^2\,dX\le C$. Since the derivative is bounded by $C/\varepsilon$, on $|X|\le\sqrt\varepsilon$ one has $|u_E|\le C/\sqrt\varepsilon$ by this integral and comparison with a point at distance between $\sqrt\varepsilon$ and $2\sqrt\varepsilon$ (use the same integral on $[-2,2]$). For absolute estimates one may therefore use
$$\int_{-0.8}^{0.8}|u_E|^2\le C\varepsilon^{-1/2}.$$

\smallskip
\noindent{\em Cancellation.} Shift the second energy integral to pair $E$ and $\widetilde E$. The unpaired upper endpoint gives $o(1)$ by the rapid detector estimate and exponentially small reflection. Dropping the rapid detector terms everywhere else costs $O(\sqrt\varepsilon)$. The result is
$$\mathcal A_\ell(F)=\frac{1}{2\pi i\varepsilon}
 \int_{-0.42}^{2-\delta}D_E\int F\big(\bar R_E u_E u_{\widetilde E}
              -R_{\widetilde E}\bar u_E\bar u_{\widetilde E}\big)\,dX\,dE+o(1).$$
The energy integral may be restricted to $|E|\le M\varepsilon$ with $M=C_0\log(1/\varepsilon)$ and sufficiently large $C_0$. For $E>M\varepsilon$ this follows from small reflection. For $E<-M\varepsilon$ use the exact identity
$$\bar R_E u_E u_{\widetilde E}-R_{\widetilde E}\bar u_E\bar u_{\widetilde E}
 =T_{\widetilde E}\bar u_E\bar u_{\widetilde E}(-X)-\bar T_E u_E(-X)u_{\widetilde E}.$$
Indeed $\bar u_E-\bar R_Eu_E=\bar T_Eu_E(-X)$ by the $2$ representations. In the 2 tails the estimates are $O(\varepsilon^{-3/2}e^{-c_0 M})$ for some $c_0>0$, by the transmission formula and the bound on source products.

\smallskip
\noindent{\em The crossing.} In this window replace the inner integral by
$$\frac{\varepsilon}{2\omega}\int F'
 \big(\bar R_E W(u_E,u_{\widetilde E})-R_{\widetilde E}W(\bar u_E,\bar u_{\widetilde E})\big),\qquad W(f,g)=fg'-f'g.$$
This follows by integrating by parts since $W(u_E,u_{\widetilde E})'=-2\omega u_E u_{\widetilde E}/\varepsilon$. To control the origin put $d=4\sqrt{(M+1)\varepsilon}$, $b=\varepsilon^{1/4}$. For $d\le |X|\le b$ the outgoing wave estimates applied at $|X|$ give $|u|\le C |X|^{-1/2}$ and $|\varepsilon u'|\le C |X|^{1/2}$, by reflection on the left. On $[-d,d]$ the derivative is bounded by $C\sqrt d/\varepsilon$, by the monotone energy and forbidden interval arguments starting at $\pm d$. Hence $|u|\le C(1+M)/\sqrt d$ there. Thus the contribution from $|X|<b$ to the inner integral is $O(b+d(1+M))$, still negligible after multiplication by $M$.

For $|X|\ge b$ and $2$ waves of the same direction the estimates give $\varepsilon W=O((M+1)\varepsilon/b^2)$, since $p_{\widetilde E}/p_E=1+O(\varepsilon/b^2)$. Reflection disposes of the left half. On the right expand both solutions in $\phi,\bar\phi$. The coefficient of $W(\bar\phi_E,\phi_{\widetilde E})$ vanishes and that of $W(\phi_E,\bar\phi_{\widetilde E})$ is $|R_E|^2-|R_{\widetilde E}|^2=\tau_{\widetilde E}-\tau_E$. Moreover
$$\varepsilon W(\phi_E,\bar\phi_{\widetilde E})
=-2i e^{-i\omega L(X)}+O((M+1)\varepsilon/b^2),\qquad
 L(X)=\left.\partial_E S_E(X)\right|_{E=0}=\log(2\sinh X).$$
Indeed $|\partial_E^2 S_E|\le C/b^2$ on the relevant compact interval. Similarly $D_E=\int h e^{i\omega L}/\tanh X+O((M+1)\varepsilon)$. All errors tend to zero even with the extra factor $M$. Finally
$$\int_{-M\varepsilon}^{M\varepsilon}(\tau_{E+\delta}-\tau_E)\,dE
   =\delta(1+o(1))$$
by subtracting endpoint intervals. The constants $2^{\pm i\omega}$ cancel, giving the formula. The ratio follows from the endpoint expansion of $\int_0^\infty F_\pm'(Y)(\sinh Y)^{-i\omega}\,dY$ as in Section \ref{sec:phase}, with leading term $-\chi(0)\Gamma(1-i\omega)k^{i\omega}e^{\pm\pi\omega/2}$.
\end{proof}

The numerical endpoints in this theorem are convenient for the estimates. The source lies well inside the forbidden region for the lowest energies. The detector lies to its right, in an allowed region for the retained energies, and sufficiently far out that $4e^{-3.6}<0.18$. The upper endpoint $6$ only bounds the support. One can change the intervals while keeping these strict inequalities and separation of the supports.

A single nondegenerate maximum suggests the same power ratio for other smooth barriers. Indeed on a smooth outgoing separatrix $w(X)=GX+O(X^2)$ the travel time has singular part $G^{-1}\log X$. For the driven limit the integral of the transmission difference uses only the transition from zero to one. The proof here also uses the symmetry of the barrier to pair the waves, the decay at the ends, and uniform wave estimates down to the top. For a general barrier these steps would need justification. The undriven calculation uses the shape of the transmission curve itself.

\subsection*{Numerical test of the limits}

Use $b(t)=\exp(-t^2/(1-t^2))$ on $|t|<1$ and zero elsewhere. Take $\omega=1/2$, $F_\pm=b(X/0.8)e^{\pm ikX}$ and $h=\sqrt\pi\,\psi e^{-i\omega X}$ with $\psi$ proportional to $b((X-4.8)/1.2)$ of integral one. We list the power ratios and, in the last column, the absolute reading for $F=b((X+0.4)/0.4)$. The detector integral is nonzero since the phase $\omega\log(\sinh X)-\omega X$ varies by less than $0.001$ across its support. The acoustic ratios use $\int_0^\infty F_\pm'(\sinh X)^{-i\omega}\,dX$ since the detector factor cancels.
$$\begin{array}{c|ccc|c}
\ell&k=4&k=8&k=16&\text{interior}\\[2pt]\hline\noalign{\vskip2pt}
60&0.039037&0.044360&0.043455&0.00761\\
120&0.039017&0.044287&0.043169&0.00435\\
240&0.039012&0.044269&0.043103&0.00283\\
480&0.039011&0.044264&0.043086&0.00133\\[2pt]\hline\noalign{\vskip2pt}
\text{acoustic}&0.039010&0.044263&0.043081&0
\end{array}$$
In \texttt{tonks.py} we use Numerov integration with outgoing conditions for $G_e^+$ and conjugation for $G_e^-$ at zero damping. Refining both grids, extending the ends from $\pm7.5$ to $\pm8$ and lowering the energy cutoff from $-0.40$ to $-0.44$ changes the ratios by less than $2\cdot10^{-7}$. This checks resolution without certifying the tail. The largest absolute error against the acoustic amplitudes for the 6 traveling drives falls from $0.0992$ to $0.00165$ over the 4 rows.

At $\ell=480$, $k=16$ the complex ratio is $0.20750+0.00535i$. The acoustic power ratio at $k=128$ is $0.043214$, close to $e^{-\pi}$. The rows at fixed $k$ test the inner limit of Theorem \ref{tanh}.

\subsection*{The undriven gas on both sides of the barrier}

Does this scattering state have the variance required in Theorem \ref{sharpdensity}? There are 2 places where a particle can be moved at small energy cost. At the upper end of the incident sea the final wave can be incident from the same side. Near the barrier top the final wave can be incident from the other side. The latter possibility couples the 2 halves of the guide. The 2 final channels contribute separately to the variance. Within a single transition to the opposite channel we must add the amplitudes from the right and left halves before squaring.

For a condensate, Balbinot et al. \cite{BFFRC} neglect backscattering and obtain in formula (8) of their preprint an inverse squared hyperbolic cosine of the difference of the outgoing travel times, with a prefactor depending on the gas. They choose the outgoing vacuum in a signed exponential coordinate. Here the primitive of $1/w$ on either side is $\log|\sinh X|$, so the signed exponential gives $\sinh X$ at time zero. For the impenetrable gas Tettamanti et al. \cite{Tettamanti} obtain the equal time density correlation in the distant opposite leads in formula (36) of their preprint. Our calculation includes the current, allows the tests to meet the top and gives convergence of the full frequency measures in total variation.

Use the 2 increasing coordinates
$$S(X)=\sinh X,\qquad U(X)=\frac1{\sqrt5}\operatorname{arsinh}\left(\frac{\sqrt5}2\sinh X\right).$$
Thus $w S'=S$ and $z U'=-1$. The slow motion is dilation in $S$, including at zero, and the fast motion is translation in $U$. For complex $f,\zeta\in C_c^\infty(\mathbb R)$ set
$$a=(f+w\zeta)\circ S^{-1},\qquad b=(f+z\zeta)\circ U^{-1}.$$
Here $\zeta$ tests the current. There are no restrictions on where the tests are placed. Write
$$D_R(\lambda)=\int_0^\infty (f+w\zeta)'(X)|\sinh X|^{-i\lambda}\,dX,\qquad
 D_L(\lambda)=\int_{-\infty}^0 (f+w\zeta)'(X)|\sinh X|^{-i\lambda}\,dX.$$
Both integrals run in the direction of increasing $X$. Since $w(0)=0$ and $wS'=S$, we may replace $(f+w\zeta)'$ by $f'+i\lambda \zeta$ in each integral.

\begin{samepage}
\begin{thm}\label{topcov}
In the scattering state of Theorem \ref{tanh} the spectral measure of $N_\ell(f)+J_\ell(\zeta)$ for $\Lambda_\ell$ converges in total variation on the line to
$$\frac{d\lambda}{4\pi^2}\left(
 \frac{|D_R(\lambda)+e^{-\pi\lambda}D_L(\lambda)|^2}
 {\lambda(1-e^{-2\pi\lambda})}
 +\mathbf1_{\lambda>0}\lambda|\widehat b(-\lambda)|^2\right).$$
The singularity at zero is removable. In particular
$$\lim_{\ell\to\infty}\|N_\ell(f)+J_\ell(\zeta)\|^2
  =\frac1{2\pi}\big(V_+(a)+V_-(b)\big).$$
The convergence of measures holds also for the mixed spectra by polarization.
\end{thm}
\end{samepage}

\begin{proof}
We give estimates for the total mass throughout. Pointwise asymptotics at nonzero frequency would leave open a possible concentration at the origin.

\smallskip
\noindent{\em The transition integral.} Let $\Gamma_\varepsilon$ be the occupation operator defined by the right incident waves in the proof of Theorem \ref{tanh}. The resolvent jump there gives the full resolution by both incident channels. Indeed it gives a continuous density on each compact subinterval above $-1/2$ on compact tests. There is no spectrum below $-1/2$ and no eigenvector at the threshold by positivity of the shifted quadratic form. Thus $1-\Gamma_\varepsilon$ is given by the remaining waves. Write
$$P=-i\varepsilon\partial_X,\qquad A_{f,\zeta}=f+(P\zeta+\zeta P)/2.$$
These are the one particle operators in the scaled coordinate. The current has this form since multiplication by the Girardeau sign commutes with the density and preserves the current form on functions vanishing at collisions.

For $-1/2<E<2$ let $v_1=u_{E'}$ if the final channel is incident from the right, with $E'>2$, and $v_1=u_{E'}(-X)$ in the left channel, with $E'>-1/2$. By the quasifree contraction rule the measure is the sum over these channels of the images under $\lambda=(E'-E)/\varepsilon$ of
$$\frac{dE\,dE'}{(2\pi\varepsilon)^2}\,|I(E,E')|^2,\qquad
 I(E,E')=\int\left(f u_E\bar v_1+\frac{i\varepsilon}2 \zeta W(u_E,\bar v_1)\right)dX.$$
Indeed centering removes the product of means, leaving the contraction with $\Gamma_\varepsilon$ at the initial energy and $1-\Gamma_\varepsilon$ at the final energy. Equivalently the squared norm is the Hilbert-Schmidt norm squared of $(1-\Gamma_\varepsilon)^{1/2}A_{f,\zeta}\Gamma_\varepsilon^{1/2}$, with time evolution given by conjugation. One may first truncate both energies. The bounds below justify removal of the truncations. When $\lambda\ne0$, integration by parts gives a second formula
$$I(E,E')=\frac{\varepsilon}{2\lambda}\int (f'+i\lambda \zeta)W(u_E,\bar v_1)\,dX.$$

\smallskip
\noindent{\em Large frequencies.} Take
$$M=\varepsilon^{-1/50},\qquad B=\sqrt M.$$
For any integer $m\ge0$ the squared Hilbert-Schmidt norm of
$$(\operatorname{ad}H)^m(A_{f,\zeta})\mathbf1_{H\le2}$$
is $O_m(\varepsilon^{2m-1})$. In fact each commutation supplies a factor $\varepsilon$ in a differential operator with smooth bounded coefficients of fixed compact support, written in powers of $P$. The operators $P^j\mathbf1_{H\le2}$ are uniformly bounded on $L^2$ for every fixed $j$, by induction using $P^2=2(H-V)$ and bounded derivatives of $V$. Point evaluation after each of them has norm $O_j(\varepsilon^{-1/2})$ by the rescaled one dimensional Sobolev estimate. Integrate the squared evaluation bound on the support. Since commutation multiplies the matrix element by $E'-E$, the mass on $|\lambda|>B$ is at most $C_m\varepsilon^{-1} B^{-2m}=o(1)$ for $m=100$.

\smallskip
\noindent{\em The fast edge.} In the right final channel put $E=2+\varepsilon t$. We have $0<\lambda\le B$ and $-\lambda<t<0$. The entire line is allowed and reflection is exponentially small. The wave estimate of Theorem \ref{tanh} holds on our compact supports with $O(\varepsilon)$ error also for the scaled derivative, since $p_E$ stays away from zero. Use $u_E=\bar\phi_E+R_E\phi_E$ on the whole support. The leading incident wave has momentum $-p_E$, tending to $z$. In the product of waves the phase is $(S_{E'}-S_E)/\varepsilon$, and $\partial_E S_E|_{E=2}$ equals $U$ up to an additive constant. Consequently, up to a common phase of modulus one,
$$I(E,E')=\int(f+z\zeta)e^{i\lambda U}U'\,dX+O(\varepsilon(1+B^2))
       =\widehat b(-\lambda)+O(\varepsilon(1+B^2)).$$
The error tends to zero in $L^2(dt\,d\lambda)$ on the triangle of area $B^2/2$. Integrating in $t$ gives the fast term in the statement, with an integrable tail by smoothness.

\smallskip
\noindent{\em Opposite incident channels away from the top.} We keep $|\lambda|\le B$. First suppose $E<-\varepsilon M$. Then $E'<0$ and $|E'|$ is comparable to $|E|$. We record the estimates for a wave incident from the right, with $p=\sqrt{1+2E}$,
$$|u_E|+|\varepsilon u_E'|\le C\varepsilon^{-C}p^{-1/2}
 \begin{cases}
 1& (X\ge0),\\
 e^{-c_0|E|/\varepsilon}&(X\le0)
 \end{cases}$$
for some $c_0>0$. To see this, one unit beyond a turning point on the allowed side we have $p_E\ge c_1p$, since $\operatorname{sech}^2 X$ equals $p^2$ at the turn and decreases by a fixed factor. The monotone energy estimate bounds the wave there and farther out by $C/\sqrt p$, and the scaled derivative throughout the allowed side by $C\sqrt p$. On the transmitted side both bounds carry $|T_E|\le C e^{-c_1|E|/\varepsilon}$, decreasing $c_1$ if necessary. Integration up to the turns costs at most an additional factor $C/\varepsilon$.

In the forbidden interval the modulus of each real component is convex. On $|X|\le\sqrt{|E|}$ the coefficient in the equation for the second derivative is at least $|E|/\varepsilon^2$. Comparison with a hyperbolic cosine as in Theorem \ref{tanh} gives exponential smallness at zero. Convexity now gives it from zero to the transmitted turn. For the derivative at zero use a difference over $[-\varepsilon,0]$ and the equation. The derivative bound extends up to that turn by the same extremum argument as for the low energies. This proves the estimates. On either half line one of the waves in $I$ therefore has exponential decay. As $dE/p=dp$ and likewise for $E'$, the total cost is bounded by a fixed power of $\varepsilon^{-1}$ times $e^{-c_2 M}$.

For $E>\varepsilon M$ the energies are positive and comparable. The change to $S_E$ in Theorem \ref{tanh} gives $\int |L|\,ds\le C/E$ on the whole line. Indeed near zero $p_E\asymp\sqrt E+|X|$, $|p_E'|\le C$ and $|p_E''|\le C/p_E$. Outside a fixed interval the derivatives decay exponentially. Thus the leading waves $p_E^{-1/2}e^{\pm iS_E/\varepsilon}$ and their leading scaled derivatives $\pm i p_E^{1/2}e^{\pm iS_E/\varepsilon}$ have relative errors $O(\varepsilon/E)$, up to constant phases. This includes the reflected part by the transmission formula.

Use $\bar v_1=\bar T_{E'}\bar\phi_{E'}$ throughout the support. The leading product in the first formula for $I$ has phase derivative of modulus $p_E+p_{E'}$ before division by $\varepsilon$. Its density amplitude is $(p_E p_{E'})^{-1/2}$ times $f$, and its current amplitude has the additional factor $(p_{E'}-p_E)/2$ with $\zeta$ in place of $f$. After division by the phase derivative the total variations are $O(1/E)$, by the product rule and monotonicity of each $p_E$ on the half lines. Integration by parts costs $O(\varepsilon/E)$. The wave errors cost at most $C(\varepsilon/E)(1+|\log\varepsilon|)$ by integration of $1/p_E$ on the support. Squaring and integrating with $dE\,d\lambda/\varepsilon$ gives $O(B(1+|\log\varepsilon|)^2/M)=o(1)$.

\smallskip
\noindent{\em The slow edge.} Put $t=E/\varepsilon$. It remains to consider the rectangle $|t|\le M$, $|\lambda|\le B$, with measure $dt\,d\lambda/(4\pi^2)$. Put
$$d=4\sqrt{(2M+1)\varepsilon},\qquad \rho=\varepsilon^{1/4}.$$
The crossing estimates of Theorem \ref{tanh} apply with $2M$ in place of $M$. Indeed the wave bounds there only require the inner scale $d$ to be much smaller than $\rho$, and here $d/\rho=O(\varepsilon^{6/25})$ even with this power choice of $M$. On a fixed compact set the integral of $|u|^2+|\varepsilon u'|^2$ for either wave is $O(M^2+|\log\varepsilon|)$, using $C(1+M)/\sqrt d$ up to $d$ and $C/\sqrt{|X|}$ beyond $d$ near zero. Hence the strip $|\lambda|<\varepsilon^{1/6}$ costs $O(\varepsilon^{1/6}M^5)=o(1)$ by the first formula for $I$.

On the rest of the rectangle use the Wronskian formula. On the right the product with opposite phases has coefficient $R_E\bar T_{E'}$. On the left it has coefficient $T_E\bar R_{E'}$, with an extra minus sign from reflection of the derivative in the Wronskian. With both half line integrals in increasing order we obtain
$$I(E,E')=-\frac{i\,2^{-i\lambda}}\lambda
 \left(R_E\bar T_{E'} D_R(\lambda)-T_E\bar R_{E'} D_L(\lambda)\right)+\mathcal E.$$
In detail the bound is
$$|\mathcal E|\le C(1+|\lambda|^{-1})
 \left(\rho+d(1+M)+\frac{\varepsilon(1+M)^2}{\rho^2}\right).$$
The first 2 terms cover $|X|<\rho$ in both expressions by the crossing estimates. On $|X|\ge\rho$ equal phase directions in $\varepsilon W$ cost $O(\varepsilon(1+M)/\rho^2)$. For opposite directions the second derivative bound on $S_E$ gives a phase error at most $C\varepsilon(1+M)^2/\rho^2$. The linear part uses $\log(2|\sinh X|)$ on both sides. The displayed bound tends to zero in $L^2(dt\,d\lambda)$ since the squared frequency factor integrates to $O(B+\varepsilon^{-1/6})$.

The relative sign is important. By flux orthogonality for the 2 incident waves $R_E/T_E$ is purely imaginary. It never vanishes for this barrier and so has fixed imaginary sign. Thus the 2 terms inside the parentheses, including the minus sign, have coefficients of the same phase. Removing a common phase leaves the positive factors
$$\sqrt{(1-\tau_E)\tau_{E'}},\qquad \sqrt{\tau_E(1-\tau_{E'})}.$$
Write $\tau(t)=(1+e^{-2\pi t})^{-1}$. On this rectangle
$$\log|R_E/T_E|=-\pi t+O(\varepsilon(1+M)^2)$$
by the exact transmission probability, and similarly with $t+\lambda$. Both square root amplitudes are Lipschitz functions of this logarithm. Replacing $\tau_E,\tau_{E'}$ by $\tau(t),\tau(t+\lambda)$ therefore has vanishing $L^2$ cost by the preceding estimate. The ratio of the second factor to the first is now $e^{-\pi\lambda}$.

\smallskip
\noindent{\em Summing the transitions.} Subtraction of 2 translates gives
$$\int_{\mathbb R}(1-\tau(t))\tau(t+\lambda)\,dt
 =\int_{\mathbb R}\frac{\tau(t+\lambda)-\tau(t)}{1-e^{-2\pi\lambda}}\,dt
 =\frac{\lambda}{1-e^{-2\pi\lambda}}.$$
Thus the square of the proposed limiting amplitude integrated in $t$ gives exactly the slow term. At zero $D_R(0)+D_L(0)=0$, which removes the apparent pole.

To compute its total mass, take the Mellin transform on positive Fourier frequencies. Since $D_R,D_L$ integrate $a'$ in the $S$ coordinate, we have
$$\int_0^\infty \xi^{i\lambda-1}\widehat{a'}(\xi)\,d\xi
 =\Gamma(i\lambda)\left(e^{\pi\lambda/2}D_R(\lambda)+e^{-\pi\lambda/2}D_L(\lambda)\right).$$
Indeed first use an exponent $s-1$ with $0<\operatorname{Re}s<1$ and a damping factor $e^{-\eta\xi}$. Integrate in $\xi$, then let $\eta\downarrow0$, using local integrability of $|S|^{-\operatorname{Re}s}$. Pass to $s=i\lambda$ by $\widehat{a'}(0)=0$. Plancherel in $\log\xi$ and $|\Gamma(i\lambda)|^2=\pi/(\lambda\sinh\pi\lambda)$ give
$$\int_{\mathbb R}\frac{|D_R+e^{-\pi\lambda}D_L|^2}{\lambda(1-e^{-2\pi\lambda})}\,d\lambda
   =\int_0^\infty \xi|\widehat a(\xi)|^2\,d\xi.$$
In particular the limiting amplitude is square integrable on the plane. We can restore the deleted strip and exhaust the plane by the rectangles. Convergence of the amplitudes up to phase in $L^2$ gives convergence of their squared moduli in $L^1$, which persists under projection to $\lambda$. This proves both assertions.
\end{proof}

\subsection*{The stress and the sharp variance}

For a test on the right, $D_L=0$ leaves the factor $(1-e^{-2\pi\lambda})^{-1}$ in the slow spectrum at $\lambda>0$. At equal time the same factor has disappeared from the formula in the $S$ coordinate. The distinction comes from measuring frequencies for dilation in this coordinate.

\begin{samepage}
\begin{cor}\label{topstress}
For this transonic sea the density and current means converge in distributions to $n=(w-z)/(2\pi)$ and $nv$, with $v=(w+z)/2$. The equal time bound of Section \ref{sec:exterior} holds and $Q_\ell(f')\to0$ for every $f\in C_c^\infty(\mathbb R)$, including tests through zero. The undriven spectra of any fixed pair of exterior bumps converge in total variation.
\end{cor}
\end{samepage}

\begin{proof}
The current is constant by flux and tends to
$$-\lim_{\varepsilon\downarrow0}\int_{-1/2}^2\tau_E\,\frac{dE}{2\pi}=-1/\pi=nv.$$
For the density we give a way to avoid uniform approximations at the turning points. The macroscopic mean is $\int_{-1/2}^2|u_E(X)|^2\,dE/(2\pi)$. Test against a smooth function $\psi\ge0$ of compact support. At each fixed $E>0$ the allowed wave estimate yields the limit $\int\psi/p_E$ for the integral in $X$. For $-1/2<E<0$ restrict first to compact subintervals of the right allowed region $X>\operatorname{arctanh}\sqrt{-2E}$. There the same outgoing construction works with constants depending on the interval and $E$. The interference term tends to zero against smooth cutoffs by integration by parts in $X$, and $|R_E|\to1$. We obtain a lower bound with $2/p_E$ on this region by exhaustion. Fatou's lemma in $E$ now gives the lower limit at least $\int\psi n$, by the substitution $dE=p_E\,dp_E$.

To see equality, add the reflected channel. The total density is the diagonal of $\varepsilon\mathbf1_{H\le2}$ and converges weakly on compact sets to $\sqrt{4+\tanh^2 X}/\pi=n(X)+n(-X)$. Here is a direct verification. For $s>0$ the heat kernel satisfies
$$\varepsilon e^{-sH}(X,X)\longrightarrow (2\pi s)^{-1/2}e^{-sV(X)}
        =\int_{\mathbb R}e^{-s(p^2/2+V(X))}\,\frac{dp}{2\pi}.$$
Indeed expand in the bounded potential about the free heat kernel. After removal of the free diagonal, the term of order $j$ is bounded by $(s\|V\|_\infty)^j/j!$ by Gaussian convolution. For fixed intermediate times rescaling all intermediate positions about $X$ by $\varepsilon$ replaces every potential by $V(X)$ in the limit. Dominated convergence gives the formula. Integrate against $\psi$, weight the spectral measures by $e^{-E}$ and use polynomial approximation in $e^{-E}$ on $[0,e^{1/2}]$. The limiting measure has no atom at $2$, giving the asserted cutoff. Since the lower bounds for the 2 channels add to the total limit, each is exact.

For the fluctuation bound, the map $U$ is bi-Lipschitz. For $S$ use
$$\frac{S'(X)S'(Y)}{(S(X)-S(Y))^2}
 =\frac1{4\sinh^2((X-Y)/2)}+\frac1{4\cosh^2((X+Y)/2)}.$$
The first term is at most $(X-Y)^{-2}$ and the second has integral one in $Y$. Thus the half derivative seminorm after either change of variable is bounded by the original $H^{1/2}$ norm, using the difference integral. Multiplication by $w,z$ and the smooth bounded coefficients in $T$ preserves this bound since their derivatives are bounded and $n$ stays away from zero.

For the stress use the conservation law from the proof of Theorem \ref{removepositive},
$$B_\ell(f')=i\Lambda_\ell J_\ell(f)-2J_\ell(vf')
                  +N_\ell(V'f-(c^2-v^2)f').$$
After division by $1+|\Lambda_\ell|$ every spectral multiplier on the right is bounded. Thus Theorem \ref{topcov} gives the limit of the squared norm, including the cross terms. In either summand of the limiting measure let $L_r(F)$ denote the linear density amplitude, with $r=w$ for the slow and $r=z$ for the fast one. The current amplitude on $\zeta$ is $L_r(r\zeta)$. Integration by parts gives $L_r(rF')=i\lambda L_r(F)$, using $w(0)=0$ on the slow side and $zU'=-1$ on the fast side. The numerator becomes
$$L_r\big((rr'+V')f+(r^2-2vr-c^2+v^2)f'\big)=0$$
by the energy equations of the 2 edges. This proves the stress assertion. The last statement follows directly by polarization in Theorem \ref{topcov}.
\end{proof}

We can now evaluate precisely the test of Theorem \ref{sharpdensity}. The order is to pass first to the macroscopic covariance on compact tests, then extend the limiting form by continuity and finally compress the test.

\begin{samepage}
\begin{cor}\label{topvar}
For $f\in H^{1/2}(\mathbb R)$ the limiting density variance is
$$\|N(f)\|^2=\frac1{8\pi^2}\sum_{Y=S,U}
 \iint_{\mathbb R^2}|f(x)-f(y)|^2
       \frac{Y'(x)Y'(y)}{(Y(x)-Y(y))^2}\,dx\,dy.$$
In particular for $\varphi(X)=1/(1+iX)$,
$$\lim_{d\downarrow0}\|N(\varphi_d)\|^2=\frac14=\frac{\pi q_h^2}4.$$
The slow map satisfies $\|Wa\|^2=V_+(a)$ on $H^{1/2}$ and $W\varphi=0$.
\end{cor}
\end{samepage}

\begin{proof}
Since densities commute, the norms on $f$ and $\bar f$ are equal. Average the 2 formulas of Theorem \ref{topcov} with $\zeta=0$ and use
$$\iint\frac{|F(x)-F(y)|^2}{(x-y)^2}\,dx\,dy
 =\int |\xi|\,|\widehat F(\xi)|^2\,d\xi.$$
The kernel bounds in Corollary \ref{topstress} allow passage to $H^{1/2}$. For $f_d$ rescale both arguments by $d$. For $U$ and for the first term of the $S$ kernel, dominated convergence gives one flat integral each. The second term costs $O(d\|f\|_2^2)$. The limit is therefore $(V_+(f)+V_-(f))/(2\pi)$. Use $V_+(\varphi)=0$, $V_-(\varphi)=\pi/2$ and $q_h^2=1/\pi$.

For a direct description of $W$, substitute the branch coordinates of Section \ref{sec:exterior} in Theorem \ref{topcov}. For $T_+(a)$ the fast test vanishes and the slow test is $\sqrt{2}\,a/q$ before changing coordinate. Thus $T_+(a)$ identifies isometrically with $a\circ S^{-1}$ in the seminorm $V_+^{1/2}$. Time evolution acts by dilation of the argument by $e^t$ since $wS'=S$ and $l=0$. Hence $U_{-t}T_+(a_{e^{-t}})$ corresponds to
$$y\longmapsto a\left(e^t\operatorname{arsinh}(e^{-t}y)\right).$$
For smooth compact $a$ this converges smoothly on a common compact support to $a$. The uniform half derivative bound and density give the assertion for all $a$. This argument also applies with the asymptotically constant ends here.
\end{proof}

\subsection*{The correlation in the opposite leads}

One can see the precise relation with the earlier density calculation by polarizing Corollary \ref{topvar} on disjoint real tests. The slow part of the covariance kernel off the diagonal is
$$-\frac1{4\pi^2}\frac{S'(X)S'(Y)}{(S(X)-S(Y))^2}
 =-\frac1{16\pi^2\cosh^2((X+Y)/2)}+o(1)$$
as $X\to+\infty$ and $Y\to-\infty$ with $X+Y$ fixed. Indeed the term involving $\sinh((X-Y)/2)$ tends to zero, and the fast kernel is $O((X-Y)^{-2})$. The negative sign and the factor $2$ relative to the variance formula come from expanding the squared difference.

In terms of measurements, take real smooth compact tests $f,g$ and move their centers by equal amounts in opposite directions. We obtain
$$\begin{aligned}
 &\lim_{a\to\infty}\lim_{\ell\to\infty}
 \left\langle N_\ell(f(\cdot-a)),N_\ell(g(\cdot+a))\right\rangle\\
 &\hspace{35mm}=-\frac1{16\pi^2}\iint
 \frac{f(s)g(t)}{\cosh^2((s+t)/2)}\,ds\,dt.
\end{aligned}$$
Indeed $X=a+s$ and $Y=-a+t$ leave $X+Y=s+t$ unchanged. The other terms tend uniformly to zero on the fixed supports, with error $O(a^{-2})$ after the inner limit. Thus the correlation persists for probes whose separation tends to infinity.

The asymptotic densities satisfy $2\pi n_R=\sqrt5+1$ and $2\pi n_L=\sqrt5-1$. Returning to laboratory coordinates $x=\ell X$, $y=\ell Y$ supplies $\varepsilon^2$ in the kernel. Dividing by $n_R n_L=1/\pi^2$ gives the leading normalized correlation
$$-\frac{\varepsilon^2}{16\cosh^2(\varepsilon(x+y)/2)}.$$
This agrees with formula (36) of the preprint \cite{Tettamanti} in the smooth limit. In their notation $\alpha=\varepsilon$, $k_+=\sqrt5$, $k_-=0$ and $Q^2=1-\varepsilon^2/4$, since adding $1/2$ to our potential gives their barrier of height $Q^2/2+\alpha^2/8$. This compares the kernel of the limiting covariance. Theorem \ref{topcov} gives microscopic convergence on tests and makes no pointwise assertion about pairs of atoms.

\subsection*{Numerical checks of the variance and the spectrum}

For a comparison with the full microscopic variance take $f_d(X)=\chi_0(X/4)/(1+iX/d)$, where $\chi_0(t)=\exp(1-1/(1-t^2))$ for $|t|<1$ and zero otherwise. The smooth envelope makes this a compact test at each $d$. Compute the occupation kernel from the incident waves. The contraction formula at equal time gives
$$\int |f_d(x)|^2\Gamma_\varepsilon(x,x)\,dx
   -\iint\bar f_d(x) f_d(y)|\Gamma_\varepsilon(x,y)|^2\,dx\,dy.$$
Both terms use only the kernel on the support. In the difference integral of Corollary \ref{topvar}, however, pairs with one point outside the support contribute. For $|x|<4$ the integral of each kernel in $|y|>4$ is
$$Y'(x)\left(\frac1{Y(4)-Y(x)}+\frac1{Y(x)-Y(-4)}\right).$$
Including this term in both orders gives the last row below. The other rows use the microscopic trace in \texttt{variance.py}.
$$\begin{array}{c|ccc}
 \ell&d=1&d=1/2&d=1/4\\[2pt]\hline\noalign{\vskip2pt}
 15&0.238155429&0.246534548&0.249098776\\
 30&0.238155251&0.246534436&0.249098804\\
 60&0.238155206&0.246534408&0.249098792\\[2pt]\hline\noalign{\vskip2pt}
 \infty&0.238155192&0.246534398&0.249098787
\end{array}$$
We integrate in $p=\sqrt{1+2E}$ with a break at $p=1$. Changing the lower cutoff from $0.0008$ to $0.0002$, extending the ends from $\pm12$ to $\pm14$ and refining both grids changes the first 3 rows by less than $1.2\cdot10^{-9}$. This checks numerical resolution. The last row is a prediction for each fixed test, with no extrapolation in $\ell$.

For a separate check at individual frequencies, take the density and current tests suggested by Claude,
$$f(X)=(1+0.6X)\chi_0\left(\frac{X-0.25}{1.1}\right),\qquad
 \zeta(X)=(0.7+0.4i)\chi_0\left(\frac{X+0.3}{0.9}\right).$$
Both tests cross the barrier. In the opposite incident channel put $E=\varepsilon t$, $E'=\varepsilon(t+\lambda)$. The program \texttt{undriven.py} integrates $|I(E,E')|^2/(4\pi^2)$ in $t$ on $[-6,6]$ using the scattering waves. The last row gives the slow spectral density in Theorem \ref{topcov}.
\begin{samepage}
$$\begin{array}{c|ccccc}
 \ell\ \backslash\ \lambda&-0.6&-0.2&0.2&0.7&1.5\\[2pt]\hline\noalign{\vskip2pt}
 20&0.045027&0.067602&0.078945&0.062474&0.027242\\
 40&0.045002&0.067540&0.078878&0.062455&0.027191\\
 80&0.044998&0.067527&0.078861&0.062447&0.027181\\
 160&0.044997&0.067524&0.078857&0.062445&0.027178\\[2pt]\hline\noalign{\vskip2pt}
 \infty&0.044996&0.067522&0.078856&0.062444&0.027177
\end{array}$$
\end{samepage}
At $\lambda=0.2$ changing the plus sign between $D_R$ and $e^{-\pi\lambda}D_L$ to a minus sign would give $0.368784$ instead of $0.078856$. The test is therefore sensitive to the relative phase of the 2 contributions.

We enlarge the integration window from $|t|\le4$ to $|t|\le6$ and refine the spatial and energy grids. In the fast channel we use the whole interval $2-\varepsilon\lambda<E<2$ for $\lambda>0$. The changes in both densities are less than $2\cdot10^{-7}$, and the fast values on the finer grid differ from their limits by less than $10^{-7}$. These comparisons at 5 frequencies test the signs and normalizations. They give no bound on the total variation error.

\subsection*{Return to finite coupling}

For the impenetrable gas we have thus obtained the stress estimate, the sharp compressed variance and even total variation convergence of the exterior spectra. Convergence of measures alone need not control a retarded boundary value at one point. The direct calculation with the 2 orders of the commutator was needed for that step.

At finite coupling the cancellation in Theorem \ref{tanh} has no known analogue here. We return to Question~12.4~of~\cite{VI}.

\Needspace{8\baselineskip}
\begin{samepage}
\begin{openproblem}
For a stationary scattering state with cold incoming data at finite coupling, can we prove the following estimates?
\par\nopagebreak[4] (1) The stress estimate on each open side and equality in the lower limit of Theorem \ref{sharpdensity} for the single profile $\varphi(X)=1/(1+iX)$.
\par\nopagebreak[4] (2) Compactness in total variation of the undriven spectra of $2$ exterior bumps and control of the residual measure $\Xi_\ell$ near the prescribed frequency.
\end{openproblem}
\end{samepage}

There is a quantitative link between the $2$ tests. Even without equality in (1), Theorem \ref{wardpair} and spectral Cauchy-Schwarz give $\limsup_\ell\|\Xi_\ell\|_{\rm TV}\le C_J\sqrt{D_\varphi}$ under the equal time assumptions. Indeed the detector norms and $r^{-1}$ are bounded on $J$. Hence for $a>0$ the weak type estimate gives
$$\limsup_\ell\left|\{\omega\in J:|\mathcal C\Xi_\ell(\omega)|>a\}\right|
 \le C_J\sqrt{D_\varphi}/a.$$
A small excess variance thus controls the size of the exceptional set. It still allows that set to contain the chosen frequency at every scale.

\Needspace{10\baselineskip}
\phantomsection
\end{document}